\documentclass[11pt,a4paper]{article}
\usepackage[hmargin=25mm,vmargin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,needspace,enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage[expansion=false]{microtype}
\usepackage[titles]{tocloft}
\usepackage{tikz}
\definecolor{glowblue}{HTML}{24576C}
\definecolor{glowgold}{HTML}{BE771E}
\definecolor{sea}{HTML}{14847F}
\definecolor{violetink}{HTML}{674588}

\usepackage{hyperref}

\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\hypersetup{
    colorlinks=true,
    citecolor=citeblue,
    linkcolor=black,
    urlcolor=urlgreen,
    pdftitle={Hadamard magnetism I: Transfer matrices and Yang-Baxter rigidity},
    pdfauthor={T. Banica and S. Pineda Montoya}
}

\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{theoremC}{Theorem C}
\newtheorem*{theoremD}{Theorem D}
\newtheorem*{theoremE}{Theorem E}
\newtheorem*{theoremF}{Theorem F}
\newtheorem*{theoremG}{Theorem G}

\newtheorem*{theoremH}{Theorem H}
\newtheorem*{theoremI}{Theorem I}
\newtheorem*{theoremJ}{Theorem J}

\newtheorem*{theoremK}{Theorem K}
\newtheorem*{theoremL}{Theorem L}
\newtheorem*{theoremM}{Theorem M}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{definition}[theorem]{Definition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\begin{document}
\predisplaypenalty=10000
\postdisplaypenalty=10000

\begin{center}
{\LARGE Hadamard magnetism\\
I: Transfer matrices and Yang-Baxter rigidity\par}
\bigskip
{\large T. Banica and S. Pineda Montoya\par}
\end{center}

\setlength{\skip\footins}{18pt plus 2pt minus 1pt}
\insert\footins{\hsize=\textwidth\footnotesize
\kern 3pt
\noindent\textit{2020 Mathematics Subject Classification.} Primary 05B20. Secondary 16T25, 81P50, 81R50, 60J10.\par
\par}

\begin{abstract}
We study magnets in which a Hadamard matrix prescribes the couplings between $2$ layers of spins. At order $20$ the $3$ inequivalent Ising arrays have the same specific heat at every temperature. Any $3$ spins in one layer are independent fair signs at every temperature. At a single finite positive temperature, four-spin correlations on this layer recover the matrix up to signed permutations of the opposite wires. For Ising spins and planar rotators, the high-temperature expansion of four-spin correlations determines the Jones pair transfer. We recover its power traces by coupling several copies of the array and compute the rate at which repeated measurements in Hadamard bases lose information. A switch on $4$ blocks can change this rate without changing the limiting reconstruction. Using the transfer as a quantum spin interaction, we prove that the total energy current is conserved precisely for a common Fourier table. We characterize the same rigidity by the Yang-Baxter equation, extend it to higher transfers and study its stability under permutations and deletion of a site.
\end{abstract}

\begingroup
\hypersetup{linkcolor=linkred}
\color{linkred}
\setlength{\cftbeforesecskip}{0pt}
\addtolength{\baselineskip}{1pt}
\tableofcontents
\endgroup

\linespread{1.0}\selectfont
\setlength{\parskip}{0.85pt plus 2.5pt}
\setlength{\abovedisplayskip}{8.5pt plus 7pt minus 4pt}
\setlength{\belowdisplayskip}{8.5pt plus 7pt minus 4pt}
\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

What happens when the couplings between spins are the entries of a Hadamard matrix? Conversely, how much of the matrix can we recover by making measurements on the magnet?

Think of $20$ horizontal wires crossing $20$ vertical wires, with one Ising spin on each wire. At each of the $400$ crossings we can favor equal or opposite spins. There are $3$ inequivalent ways of doing this with a Hadamard matrix. Cool the $3$ arrays down, in zero field, and measure their specific heats. The $3$ curves agree at every temperature \cite{Ising}. How can we tell the arrays apart?

\Needspace{6\baselineskip}Let us describe the model. Take a real Hadamard matrix $H$ of order $N$, with entries $\pm1$ and $HH^t=NI$. Denote the spins on the $2$ layers by $a_i,b_j=\pm1$. Choosing the coupling scale and the Boltzmann constant to be one, put
$$\Omega=a^tHb,\qquad \mathcal H_H(a,b)=-\frac{\Omega}{\sqrt N},\qquad Z_H(\beta)=\sum_{a,b}e^{\beta\Omega/\sqrt N}$$
where $\beta$ is the inverse temperature. We write $E_\beta$ for the Gibbs average and $E$ for the average at $\beta=0$. The law of $\Omega$ at infinite temperature is called the glow of $H$. It gives the entire density of states, since $Z_H(\beta)=2^{2N}E(e^{\beta\Omega/\sqrt N})$.

At order $20$ even the glows coincide \cite{Unification,Ising}. Instead of adding up the energies of all the junctions, let us record the signs of a few wires in the same layer. Number the wires starting at $0$ and keep their labels and spin orientations fixed.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small

\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 1.}} Probabilities of the $41$ values of $\Omega$ for $40$ spins. The energy spacing is $4/\sqrt{20}$. On cooling, the mass shifts to the right in exactly the same way for all $3$ arrays.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremA}[One layer at one temperature]
In zero field, for a real Hadamard matrix of order $20$, any $3$ spins of one layer are independent fair signs at every temperature. At any one finite positive temperature the $\binom{19}{3}$ four-spin means through one fixed row determine $H$ up to signed permutations of its columns, even if the temperature is unknown.

\smallskip
There are representatives $P,Q,R$ of the $3$ real Hadamard classes of order $20$ for which the zero-field average
$$E_\beta\big(a_0a_1(a_3a_{17}-a_{10}a_{18})\big)$$
has values $-f(\beta),0,f(\beta)$, respectively, with $f(\beta)>0$ for every $\beta>0$. Moreover $f(\beta)\sim\beta^4/25$ at high temperature and $f(\beta)\to20/627$ at zero temperature.
\end{theoremA}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

Only $6$ of the $40$ spins are used in the last measurement. The labeling matters here. For an unknown wiring we use the four-spin means through one fixed row, with calibrated row spins. The answer depends on how many spins we can observe together and on which layer we can reach.

In statistical learning this magnet is a restricted Boltzmann machine. The horizontal spins are visible and the vertical spins are hidden. Summing over the latter gives a product of hyperbolic cosines, one for each hidden spin. Bresler, Koehler and Moitra \cite{BKM} study recovery from visible samples for ferromagnetic machines of bounded degree. Here all $400$ couplings are present, with both signs, and we ask what can be recovered from exact moments of the visible spins.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small

\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 2.}} The $6$ horizontal wires used in the signed test. Read both products on each configuration and subtract before averaging.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

There are several reasons for working with Hadamard couplings. For an arbitrary real orthogonal coupling $U$, the calculation in \cite{Designs} gives
$$E((a^tUb)^2)=N,\qquad E((a^tUb)^4)=3N^2-6N+4\sum_{ij}U_{ij}^4$$
so the fourth moment is smallest precisely when all the couplings have the same absolute value. This brings us to $U=H/\sqrt N$. At the other end of the temperature scale the energy reaches its lower bound $-N$ precisely when $Ub=a$. For the orthogonal couplings coming from block designs this equation has a geometric meaning. For instance, one of the couplings from the projective plane of order $4$ has ground states given by sets of $6$ points meeting each line in $0$ or $2$ points \cite{Designs}. To see this, let $D$ be the incidence matrix, $J$ the all-one matrix and $U=(D-J/3)/2$. We have $DD^t=4I+J$ and each line has $5$ points, so $U$ is orthogonal. Reverse the $6$ selected spins in a positive vector $b$. Then $\sum b_j=9$ and the line sums are $5$ or $1$. Thus $Ub$ has entries $1$ or $-1$.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small

\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 3.}} A $21$-point design. Count clockwise from $0$ at the top. Each translate of $\{0,1,6,8,18\}$ modulo $21$ meets the blue set in $2$ or $0$ points.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

We can also let the spins turn in the plane. In the Josephson array of \cite{Rotators} each wire carries a phase, the junctions carry phases $H_{ij}$ and the energy is $-\operatorname{Re}(a^*Hb)/\sqrt N$. At infinite temperature the wire phases are independent and uniform on the circle. The product
$$H_{ij}\overline{H_{kj}}H_{kl}\overline{H_{il}}$$
records the magnetic flux through a rectangle. For Ising spins a product of $-1$ means that at least one of the $4$ junctions must be unsatisfied. For rotators even the cyclic Fourier matrix and the Walsh matrix of order $4$ give quite different magnetic fields.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small

\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 4.}} $2$ arrays of $8$ planar rotators. The circles give the junction phases and the shaded cells give the flux in units of a flux quantum. Each cell of the Fourier array carries a quarter quantum. The Walsh array has a field-free central cell and half a quantum in each of the other $8$ cells.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

For any $2$ different horizontal wires, summing the flux phases over all ordered pairs of vertical wires gives
$$\sum_{j,l} H_{ij}\overline{H_{kj}}H_{kl}\overline{H_{il}}=\left|\sum_j H_{ij}\overline{H_{kj}}\right|^2=0$$
including the degenerate rectangles. The inner sum is the cancellation of $2$ successive weights in the spin model of Jones \cite{Jones}. In the real case each pair of rows has $N/2$ agreements and $N/2$ disagreements. Thus the number of frustrated rectangles on these rows is $N^2/4$, the largest possible \cite{Ising}.

The connection with Jones' model goes further \cite{Unification}. On one edge let the $2$ endpoint labels range from $1$ to $N$, with weight $H_{ij}$. Change the row and column phases by $\bar a_i,b_j$ and sum over the labels. The resulting sum is exactly $a^*Hb$. In the magnetic array the phases used for this change of gauge are themselves the spins. Averaging products of such sums joins the edges at their common labels. This gives a way of looking for the partition sums of the Jones model in the thermodynamics of the array.

Here is the first transfer matrix that enters the calculation. For a complex Hadamard matrix, with $|H_{ij}|=1$ and $HH^*=NI$, put
$$S_{xc,yd}=\sum_jH_{xj}\overline{H_{cj}}\overline{H_{yj}}H_{dj},\qquad (T_2)_{xc,yd}=\frac{|S_{xc,yd}|^2}{N^3}$$
where each index of $T_2$ is a pair of wires. For the Ising array all moments of $\Omega$ through order $14$ depend only on $N$ \cite{Ising}. At order $16$ the first dependence on the wiring is through $Tr(T_2^2)$ \cite{Unification}. For planar rotators the eighth absolute moment already sees $Tr(T_2F)$, where $F$ interchanges the $2$ tensor factors \cite{Unification,Rotators}.

What changes if we keep the wire labels in the measurement? We can then reach the entries of the transfer at fourth order in the inverse temperature.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremB}[Four spins on one layer]
For the Ising array and $4$ distinct rows we have
$$\lim_{\beta\to0}\frac{E_\beta(a_xa_ca_ya_d)}{\beta^4}=-\frac{2}{N^2}S_{xc,yd}$$
For planar rotators let the pairs $(x,d)$ and $(c,y)$ have no index in common and put $m_{ij}=2$ for $i\ne j$, $m_{ii}=1$. Then
$$\lim_{\beta\to0}\frac{E_\beta(a_xa_d\overline{a_ca_y})}{\beta^4}=-\frac{m_{xd}m_{cy}}{64N^2}S_{xc,yd}$$
In either model these limits determine the whole matrix $T_2$.
\end{theoremB}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

Suppose now that only the total energy is accessible. Can we recover $Tr(T_2^3)$? In \cite{Unification} this led to a question about the $24$th Ising moment. At order $20$ the cubic traces differ, so even knowing every moment of one array cannot suffice. Yet the cubic trace occurs with a nonzero coefficient in the expansion of the $24$th moment. Other contributions cancel the difference. We can separate them by correlating the spin configurations of several copies of the array.

Consider $6$ pairs of vertices arranged around a hexagon. Join each vertex in one pair to both vertices in each neighboring pair. There are $24$ edges. Color the pairs alternately black and white. For an assignment of indices to the vertices, each edge contributes one entry of $H$, with the row at the black end and the column at the white end. Summing over the indices gives $N^9Tr(T_2^3)$.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremC}[The $24$th moment]
For a real Hadamard matrix of order $N$, the contribution of this graph to the expansion of $E(\Omega^{24})$ by joint cumulants of the spins is
$$\frac{32}{3}\,24!\,N^9Tr(T_2^3)$$
when terms are grouped by graph isomorphisms preserving the $2$ colors.
\end{theoremC}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

The pattern at order $16$ is simpler. All $4$ black vertices are joined to all $4$ white vertices. Its contribution is $(4/9)\,16!\,N^6Tr(T_2^2)$, as in \cite{Unification}. Both calculations are instances of one formula for $Tr(T_k^m)$ at order $4km$.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small

\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 5.}} Row labels in black and column labels in white. On the right each side of the hexagon carries $4$ interactions. The $2$ vertices in a pair have independent labels.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

To separate the term at order $24$ from the other contributions, put one spin array on each edge. At every vertex take $3$ independent uniform sign vectors $u,v,w$ and assign $u,v,w,uvw$ to its $4$ incident edges, with pointwise products and independent choices at different vertices. For an edge $e$ write $a_e,b_e$ for its vectors at the black and white ends.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremD}[Coupled Ising arrays]
Put $X_e=a_e^tHb_e$, choose one edge $e_0$ and let $Y_+=\sum_e X_e$, $Y_-=Y_+-2X_{e_0}$. Then
$$E(Y_+^{24})-E(Y_-^{24})=2\cdot24!\,N^9Tr(T_2^3)$$
and all lower moments agree. Each individual $X_e$ has the ordinary glow of $H$.
\end{theoremD}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

What if we vary the junctions as well as the spins? We can keep the same matrix throughout the experiment, or draw a fresh matrix at each step. For $m$ steps the $2$ quantities measured after normalization are
$$E\left(Tr(T_2(H)^m)\right),\qquad Tr(\mathcal T^m),\qquad \mathcal T=E(T_2(H))$$
respectively. The construction also works for planar rotators, with real energies.

Our work on commuting families of Hadamard matrices gives new input for the spectral side of these questions. In \cite{CommNine} we constructed $2$ Walsh families related by a switch and identified their fixed tensors by comparison with Fourier matrices deformed along chains of subgroups. The switched family and the full Fourier family on the corresponding chain have exactly the same fixed space on pairs. Can the traces of powers of the transfer still distinguish the $2$ families?

There is another way to obtain the very same transfer. Suppose that we can repeat a spin measurement and record a linear combination of the spins on one layer. For a spin vector $\sigma$ with $C=E(\sigma\sigma^*)$, the mean intensity of the combination $q^*\sigma$ is $q^*Cq$. What do these intensities retain of the correlations?

Choose a column $\mu$ of $H$ uniformly and divide every column by it entrywise. Writing the normalized quotients as $q_\lambda$, we have
$$q_\lambda(x)=\frac{H_{x\lambda}\overline{H_{x\mu}}}{\sqrt N},\qquad \mathcal T(C)=E\left(\sum_\lambda(q_\lambda^*Cq_\lambda)q_\lambda q_\lambda^*\right)$$
Thus the intensities $q_\lambda^*Cq_\lambda$ give the diagonal of $C$ in one basis, and averaging these diagonal reconstructions gives the transfer.

Hadamard matrices thus occur twice in this problem. Their entries specify the couplings between spins, and their column quotients specify which combinations of spins we measure. For instance, all the bases just described are flat, so a traceless diagonal perturbation of $C$ is invisible in every one of them.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize]
\draw[black!35,very thick] (0,0.92) to (1.1,0.92);
\draw[glowblue,line width=1.5pt,->,>=stealth] (0,0.5) to (0,1.34);
\filldraw[glowblue] (0,0.92) circle (0.075);
\draw[glowblue,line width=1.5pt,->,>=stealth] (1.1,0.5) to (1.1,1.34);
\filldraw[glowblue] (1.1,0.92) circle (0.075);
\node[] at (0.55,0.05) {$2$};
\draw[black!35,very thick] (2.37,0.92) to (3.47,0.92);
\draw[glowblue,line width=1.5pt,->,>=stealth] (2.37,0.5) to (2.37,1.34);
\filldraw[glowblue] (2.37,0.92) circle (0.075);
\draw[glowblue,line width=1.5pt,->,>=stealth] (3.47,1.34) to (3.47,0.5);
\filldraw[glowblue] (3.47,0.92) circle (0.075);
\node[] at (2.92,0.05) {$0$};
\node[] at (1.74,1.94) {$q_+=(1,1)^t/\sqrt2$};
\draw[black!35,very thick] (7.36,0.92) to (8.46,0.92);
\draw[glowgold,line width=1.5pt,->,>=stealth] (7.36,0.5) to (7.36,1.34);
\filldraw[glowgold] (7.36,0.92) circle (0.075);
\draw[glowgold,line width=1.5pt,->,>=stealth] (8.46,0.5) to (8.46,1.34);
\filldraw[glowgold] (8.46,0.92) circle (0.075);
\node[] at (7.91,0.05) {$0$};
\draw[black!35,very thick] (9.73,0.92) to (10.83,0.92);
\draw[glowgold,line width=1.5pt,->,>=stealth] (9.73,0.5) to (9.73,1.34);
\filldraw[glowgold] (9.73,0.92) circle (0.075);
\draw[glowgold,line width=1.5pt,->,>=stealth] (10.83,1.34) to (10.83,0.5);
\filldraw[glowgold] (10.83,0.92) circle (0.075);
\node[] at (10.28,0.05) {$2$};
\node[] at (9.1,1.94) {$q_-=(1,-1)^t/\sqrt2$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 6.}} A $2$-spin measurement. Parallel and antiparallel spins give the indicated intensities $|q^*\sigma|^2$. The difference of the mean intensities is $2E(\sigma_1\sigma_2)$.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

Repeat the reconstruction on its own output, drawing a fresh basis each time. How quickly does the mean approach the common fixed space? Write $\Pi$ for the orthogonal projection onto this space. We call
$$g=1-\|\mathcal T-\Pi\|_{2\to2}$$
the gap on Hilbert-Schmidt space. We begin with the Fourier construction.

Let $X$ be a finite abelian group of order $N\ge2$ with a strict chain $0=K_0<K_1<\ldots<K_b=X$. Put $v(s)=\min\{j:s\in K_j\}$. The color of $s\ne0$ is $(k,s+K_{k-1})$ for $k=v(s)$, with zero a separate color. Write $\mathcal{A}$ for the matrices whose entries $A_{xc}$ depend only on the color of $x-c$. For columns $\lambda\in\widehat X$ use the layered Fourier family
$$H_{x\lambda}=\lambda(x)\prod_{j=1}^{b-1} t^j_{x+K_j,\lambda|_{K_j}}$$
The phases for distinct triples of indices are independent and uniform on the circle or on the $q$th roots of unity with $q\ge3$.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremE}[Layered transfer]
For the layered Fourier family, $\operatorname{Fix}\mathcal{T}=\mathcal{A}$. On a nonzero color $D+K_{k-1}$ of level $k$ use coordinates $(x,x-c-D)\in X\times K_{k-1}$. The transfer is convolution by the following law. Draw $s$ uniformly from $X$ and then draw $u$ uniformly from $K_{\max(0,\min(v(s),k)-1)}$. The increment is $(s,u)$. On the zero color the transfer averages all diagonal entries. In particular the gap is
$$g=\begin{cases}1 & b=1\\[3pt]
\displaystyle 1-\frac{|K_{b-1}|}{N} & b\ge2
\end{cases}$$
where $N=|X|$.
\end{theoremE}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

To see how commutation enters the problem, take $G=\mathbb F_2^r$, $m=2^r\ge4$ and $X=G^2$. Thus $N=m^2$. Choose a phase $z_{ij}=z_{ji}$ for each unordered pair in $G$, including $i=j$. The ordinary Walsh family of \cite{CommNine} consists of the matrices
$$(H_z)_{ia,jd}=(-1)^{(a+d)\cdot(i+j)}z_{ij}$$
where $i,a,j,d\in G$. Each $m\times m$ block is a fixed matrix of signs multiplied by a single phase. Varying the phases gives $H_zH_w=H_wH_z$ for any $z,w$.

Choose distinct coordinate vectors $s,t$ and put $h=s+t$. The switch changes only $4$ blocks. In $(0,s),(0,t)$ use $z_{0s}$ on rows with $a\cdot h=0$ and $z_{0t}$ on the other rows. Transpose these changes in the opposite blocks. The resulting matrices $H'_z$ again commute with one another.

We take the phases independently and uniformly on the circle or on the $q$th roots of unity with $q\ge3$. Removing the row and column signs $(-1)^{a\cdot i}$ and $(-1)^{d\cdot j}$ preserves the transfer. With $B=\{0\}\times G$, the corresponding chains are
$$0<B<X,\qquad 0<\{0\}\times h^\perp<B<\langle h\rangle\times G<X$$
for the ordinary and switched tables, respectively.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremF}[Cost of a sparse switch]
In each case the fixed space is $\mathcal{A}$ for the chain of the given family. The ordinary transfer has gap $1-1/m$. For the switched transfer set $p=1-4/m$, $\eta=1/m$ and
$$M=\begin{pmatrix}
p&(1-\eta)(1-p)\\
(1-\eta)p&(1-\eta/2)(1-p)
\end{pmatrix}$$
Its gap is $1-\rho(M)\sim 8/m^2$, where $\rho$ denotes spectral radius. For the layered Fourier family on the switched chain the gap is $1-2/m$.
\end{theoremF}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

Already on $16$ sites the switched and layered transfers have gaps $1/8$ and $1/2$ with the same fixed space. Thus the traces of high powers distinguish the $2$ transfers, even though the limiting traces agree. As $m$ grows, one gap tends to zero and the other to one. The difference is visible with Ising spins paired into independent dimers. On $16$ sites one can prepare $2$ ensembles whose covariance difference is multiplied by $7/8$ at each switched step and by $1/2$ at each layered step.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|}\hline
\textcolor{glowblue}{$m$} & \textcolor{glowblue}{$N=m^2$} & \textcolor{glowblue}{Ordinary gap} & \textcolor{glowblue}{Switched gap} & \textcolor{glowblue}{Layered gap}\\
\hline
$4$ & $16$ & $0.7500$ & $0.125000$ & $0.5000$\\
\hline
$8$ & $64$ & $0.8750$ & $0.077846$ & $0.7500$\\
\hline
$16$ & $256$ & $0.9375$ & $0.025092$ & $0.8750$\\
\hline
$32$ & $1024$ & $0.9688$ & $0.007009$ & $0.9375$\\
\hline
$64$ & $4096$ & $0.9844$ & $0.001850$ & $0.9688$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 1.}} Changing $4$ blocks. The last $2$ columns concern exactly the same fixed space at each order. The switched gap is rounded to $6$ decimal places.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

At the extreme $g=1$ a single step gives the limiting projection. Which families have this property?

There is a second spin model associated to this question. Regard the same pair transfer $T=\mathcal T$ as a bond energy on a quantum chain, each site having $N$ states. On a ring of $L\ge5$ sites put
$$h_i=T_{i,i+1},\qquad \mathcal H_L=\sum_i h_i,\qquad J_L=\sum_i\mathrm i[h_i,h_{i+1}]$$
with cyclic indices. The continuity equation for the bond energies identifies $J_L$ as the total energy current. Can it be conserved when neighboring bond energies do not commute? Here the answer is no. Moreover the condition for conservation has a precise formulation in terms of the Yang-Baxter equation.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small

\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 7.}} The bond energies on a ring of $9$ spins. The local energy current is $\mathrm i$ times the commutator of the $2$ bonds sharing the central spin of a triple.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

Put $V=\mathbb C^N$, $T=\mathcal T$ on $V\otimes V$ in matrix unit coordinates, $A=T\otimes I$ and $B=I\otimes T$. A regular additive family is a $C^3$ matrix function near zero with $R(0)=I$ and
$$R_{12}(u)R_{23}(u+v)R_{12}(v)=R_{23}(v)R_{12}(u+v)R_{23}(u)$$
for all sufficiently small real $u,v$. Here the subscripts denote the $2$ adjacent tensor factors.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremG}[Common Fourier criterion]
For the quotient transfer the following conditions are equivalent.
\begin{enumerate}[itemsep=1pt,parsep=0pt]
\item A regular additive family exists with $R'(0)=T$.
\item Some $K\in\operatorname{End}(V\otimes V)$ satisfies $[A+B,[A,B]]=K_{23}-K_{12}$.
\item The adjacent copies commute, $[A,B]=0$.
\item The constant braid identity $ABA=BAB$ holds.
\item $T^2=T$.
\item There is one labeling of the sites by a finite abelian group $G$ such that every matrix in the support has the form
$$H_{x\lambda}=a_x b_\lambda\,\chi_{\pi(\lambda)}(x)$$
with arbitrary phases and a bijection of columns with the character group, allowed to depend on $H$.
\end{enumerate}
In this case a solution is $R(u)=I+(e^u-1)T$.
\end{theoremG}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

Sanatani, Shiraishi and Ishii \cite{SSI} prove the equivalence of $(1)$ and $(2)$ in this setting and interpret the Reshetikhin condition $(2)$ as conservation of the total energy current. For our quotient transfers a test of current conservation on a single ring of any length $L\ge5$ suffices. If $J_L$ is conserved, every local current vanishes. It is the commutation of adjacent copies of $T$ on $3$ sites that matters here.

For one matrix the Fourier condition also characterizes classicality of the quantum permutation group \cite{Unification}. For a family the site labels must match. For example, the cyclic and Walsh matrices of order $4$ separately give zero current, while the mean of their transfers gives a nonzero current. The passage from $(2)$ to $(3)$ follows from an estimate that applies to more general $T$. We continue to write $A$ and $B$ for its adjacent copies.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremH}[Obstruction with a distinguished vector]
Let $T$ be any self-adjoint $2$-site matrix and $e$ a unit vector such that $T$ annihilates both $e\otimes e^\perp$ and $e^\perp\otimes e$, and $e\otimes e$ is an eigenvector. Put $D=[A+B,[A,B]]$. With operator norm $\|\cdot\|$ and unnormalized Schatten norms one has
$$\|D\|\le 5\inf_K\|D-(K_{23}-K_{12})\|, \qquad \|[A,B]\|_2^2\le\|A\|_1\|D\|$$
In particular, the existence of a regular additive family with derivative $T$ at zero, the identity $D=K_{23}-K_{12}$ for some $K$ and the commutation of adjacent copies are equivalent. In the commuting case a solution is $R(u)=\exp(uT)$.
\end{theoremH}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

Returning to the transfer, how far are its adjacent copies from commuting? This brings us back to the power traces. The fixed matrices form a commutative algebra, being the intersection of the algebras diagonal in the quotient bases. Call the ranges of its minimal projections the sectors. On each sector $W$ the transfer acts on the matrices supported on $W$.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremI}[Trace bound]
For the mean pair transfer $T$ and the unnormalized Hilbert-Schmidt norm we have
$$\|[T_{12},T_{23}]\|_2^2\le2Tr(T^3-T^4)$$
Equality holds precisely when the restriction of $T$ to each $\operatorname{End}(W)$ has at most one distinct eigenvalue in $(0,1)$. Every layered Fourier family attains equality. Every switched Walsh family described above gives strict inequality.
\end{theoremI}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

At infinite temperature the variance of $J_L$ per site is exactly the left side divided by $N^3$. The right side is measured by coupled arrays at orders $24$ and $32$. On $16$ sites the switched and layered transfers on the same chain have the same fixed matrices. For the layered transfer the $2$ sides of the bound are both $185/256$. For the switched transfer the difference is $75/256$.

Does allowing $2$ independent spectral parameters weaken the common Fourier criterion? We ask this for the Jones transfer at every cyclic length. We use the local placements of Rowell \cite{Row} without assuming distant commutation. For the ordinary $2$-site equations and their differentiated form see Corcoran and de Leeuw \cite{CL}.

Let $n=N$, $V={\mathbb C}^n$, $n\ge2$, $p\ge2$, $1\le s<p$. For a matrix $Z$ on $V^{\otimes p}$ put $Z_L=Z\otimes I^{\otimes s}$ and $Z_R=I^{\otimes s}\otimes Z$. A regular local braid on a real interval takes nonzero matrix values, satisfies $R(u,u)=I$ and obeys
$$R_L(u,v)R_R(u,w)R_L(v,w) =R_R(v,w)R_L(u,w)R_R(u,v)$$
for every triple there. Regularity here refers to the diagonal normalization. We introduce smoothness separately. Independent multiplication of each value by a nonzero scalar preserves the equation. Write ${\doteq}$ for equality up to such a scalar, $\tau$ for normalized trace on the current matrix space and $S^\circ=S-\tau(S)I$. For the projective logarithm near the identity put
$$L(M)=\big(\log(M/\tau(M))\big)^\circ$$
using the convergent logarithm near $I$. Thus $L(\exp X)=X$ for small traceless $X$ and $\exp L(M){\doteq} M$. A nonzero traceless $S$ is a projective tangent at $a$ if for some $t_j\to a$ and nonzero $z_j\in{\mathbb C}$ tending to zero,
$$R(t_j,a)/\tau(R(t_j,a))\to I,\qquad L(R(t_j,a))=z_j S+o(|z_j|)$$
In particular, a nonscalar first partial derivative gives its traceless part as a tangent.

Let $\mu$ be a probability measure on the compact space of complex Hadamard matrices $H$ with modulus-one entries and $HH^*=nI$. For each table set $q_{ij}=n^{-1/2}H_{:i}\overline{H_{:j}}$ entrywise and $Q_{ij}=q_{ij}q_{ij}^*$. The mean $T_p(\mu)=E_\mu T_p(H)$ is given by
$$T_p(\mu)=\frac1n E_\mu\sum_{i_1,\ldots,i_p} Q_{i_1i_2}\otimes\ldots\otimes Q_{i_pi_1},\qquad T=T_2(\mu)$$
We say that $\mu$ has a common table $F$ if a single bijective labeling of the sites by a finite abelian group makes every table in the support its character table up to individual row and column phases and column permutations. Equivalently, for fixed $F$, each such $H$ has entries $a_x b_i F_{x,\pi(i)}$. The columns of $F$ list the characters. Put
$$d(H,F)=n^{-1}\min_{a,b,\pi}\|H-{\operatorname{diag}}(a) F_\pi{\operatorname{diag}}(b)\|_2$$
with these choices, using unnormalized Hilbert-Schmidt norm. Norms without a subscript denote operator norm.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremJ}[One projective tangent]
For fixed $n,p,s,\mu$ as above there exists a regular local braid satisfying the braid equation with projective tangent $T_p(\mu)^\circ$ at a single point if and only if $\mu$ has a common table. No continuity outside the tangent condition is required. In the affirmative case a realization for all shifts is
$$R(u,v)=\exp((u-v)T_p(\mu))$$
For $p=2$ the equivalence persists on replacing this tangent by $T^\circ+Y\otimes I-I\otimes Y$ for arbitrary $Y$.
\end{theoremJ}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

A single specified derivative allows subsequent noncommutation.

We can also let the law vary with the point. The simplest statement uses a continuous derivative. The same conclusion holds with absolutely continuous projective sections and a derivative hypothesis almost everywhere, with the corresponding change in regularity.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremK}[A varying law]
Let a regular local braid be $C^1$ on a nondegenerate interval. At every point $a$ suppose
$$H(a)=(\partial_1 R(a,a))^\circ=\beta_a T_p(\mu_a)^\circ$$
for some complex $\beta_a$ and some law as in the cyclic formula, with no regularity required of these choices. On the entire interval there is a single character table $F$, a complex $C^1$ function $h$ of one real variable and a nonzero $C^1$ scalar $c$ with $c(u,u)=1$ such that
$$R(u,v)=c(u,v)\exp\big((h(u)-h(v))T_p(\delta_F)\big)$$
Every law with $\beta_a\ne0$ has $F$ as a common table. Conversely each displayed family works.
\end{theoremK}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small

\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 8.}} A varying tangent with $h(a)=a^2$ and $c=1$. The coefficient of the tangent passes through zero at $a=0$ while the Fourier table stays the same.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

For a local matrix $S$ put $A=S_L$, $B=S_R$ and define
$$\begin{aligned}
 {\mathcal D}(S)&=[A+B,[A,B]],\\
 {\mathcal N}(S)&=\{U_L+W_R+[C_L,B]+[A,E_R]\mid U,W,C,E\in\operatorname{End}(V^{\otimes p})\},\\
 \varepsilon(S)&=\inf_{Y\in{\mathcal N}(S)}\|{\mathcal D}(S)-Y\|
\end{aligned}$$
The $4$ independent corrections enlarge the freedom present in the differentiated equations. In particular a positive lower bound here also excludes cancellation with related corrections.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremL}[Quantitative obstruction and its limitation]
For the transfer in the cyclic formula put $m=n-1$, $\delta={Tr}(T-T^2)$ and $\varepsilon_p=\varepsilon(T_p)$. Then
$${Tr}(T^2-T^3)\le 2(m^2-1)\varepsilon_p,\qquad \delta^2\le 2m(m-1)(m^2-1)\varepsilon_p$$
If $\delta<1/2$, then also $\delta\le 16(m^2-1)\varepsilon_p$. For $p=2$, $s=1$, along orders $n=2^k\ge4$ there are laws consisting entirely of row permutations of the same Walsh table for which
$$\|{\mathcal D}(T)\|\le 8\left(\frac1{n-1}+\frac{4(n-2)}{n(n-3)}\right), \qquad \lim_{k\to\infty}\inf_F E\,d(H,F)^2=2$$
Here the infimum is over all abelian character tables with all site labels. Thus there is no dimension-independent modulus tending to zero with the raw cubic operator residual, even before allowing corrections.

Moreover, if $\delta<1/2048$, then
$$\frac{\delta}{8n}\le\min_F E\,d(H,F)^2\le\frac{8\delta}{n}$$
The lower bound holds for all $\delta$. In all cases the minimum is at most $\min(2,4096\delta)$.
\end{theoremL}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

The factor $1/8$ is sharp. For a single table of fixed order approaching the character tables we have
$$\min_F d(H,F)^2=\frac{\delta}{8n}+O_n(\delta^2)$$
Thus the trace defect measures the mean squared change of the junctions to first order, after the best adjustment of phases and labels.

Can we replace the smallness of $\delta$ by that of $\delta/n$ for a single matrix? Consider a Walsh table of order $2^r$. Let $C$ be the matrix left after removing the first row and column, and let $J$ have all entries equal to one.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremM}[One missing site]
At order $n=2^r-1$ put $H=(\sqrt n\,C+\mathrm i J)/\sqrt{n+1}$. For $p=2$ and shift $1$ its transfer $T$ is within $O(1/n)$ in operator norm of a projection of rank $n+1$, and
$$\delta\to9,\qquad \|\mathcal D(T)\|=O(1/n),\qquad \min_F d(H,F)^2\to2$$
where $F$ runs through all character tables of order $n$ with arbitrary labelings. For each $t>0$ we have $n^{-1}Tr(T^{[ tn]})\to e^{-5t}$.
\end{theoremM}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

The transfer still averages almost exactly on the fibers of the original binary addition. A group on the remaining sites has odd order. Comparing the $2$ additions by counting equal pair sums gives the separation, uniformly even after all row and column phases have been chosen.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small

\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 9.}} One site removed. The surviving signs give $2$ junction phases for $n=7$. The curve shows the large-order limit of the normalized power trace on the time scale $tn$ for $t>0$.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

The paper is organized as follows. Sections 1-2 relate the thermodynamics of crossed wires to Jones transfers, using correlations within a layer and energies of coupled arrays. Sections 3-4 describe the measurements and the Fourier and Walsh constructions. Sections 5-7 compute their spectra and study the loss of spin correlations. Sections 8-9 treat the energy current and the Yang-Baxter equations. Sections 10-11 relate current fluctuations to power traces and study equality and stability. Section 12 describes the computational checks.

\medskip
\noindent\textit{Acknowledgments.} OpenAI ChatGPT and Codex assisted with the mathematical exploration, the proofs, the computer programs and the preparation of the manuscript. Anthropic Claude helped with the reports, sometimes leading to new theorems. We are very grateful to both.

\section{Spin moments and power traces}

Let $H\in M_N(\mathbb C)$ have $|H_{ij}|=1$ and $HH^*=NI$, with $N\ge2$. For real $H$ we give the rows and columns independent uniform signs $a_i,b_j$. The law of the Ising sum
$$\Omega=a^tHb=\sum_{ij}H_{ij}a_i b_j$$
is the glow of $H$ \cite{Ising}. The physical energy is $-\Omega/\sqrt N$, so its distribution gives the partition function at every temperature.

To see where flatness enters, replace $H/\sqrt N$ by an arbitrary real orthogonal matrix $U$ and put $v=Ub$. For fixed $b$ we have $\sum_i v_i^2=N$. The fourth moment over the row spins is
$$E_a((a^tv)^4)=3N^2-2\sum_i v_i^4$$
by pairing the signs and correcting for the terms with all $4$ indices equal. Applying the same formula to each row of $U$ gives
$$E((a^tUb)^4)=3N^2-6N+4\sum_{ij}U_{ij}^4$$
as in \cite{Designs}. Each row contributes at least $1/N$ to the last sum by Cauchy-Schwarz, with equality exactly for equal absolute values. Thus the fourth moment singles out the Hadamard couplings among orthogonal couplings. It cannot distinguish any $2$ Hadamard matrices of the same order.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small

\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 10.}} The fourth moment for the rotation through $\theta$ is $8-4\sin^2(2\theta)$. At the minimum both columns, drawn on the right, are flat.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

To go beyond this calculation, keep the labels of the horizontal and vertical wires separate. In the terminology of the spin models of Jones \cite{Jones}, each junction contributes an edge weight and summing over the wire labels gives a partition sum.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{definition}
For a bipartite multigraph $\Gamma$ with black vertices $B$ and white vertices $W$, put
$$S_\Gamma(H)=\sum_{i:B\to\{1,\ldots,N\}}\ \sum_{j:W\to\{1,\ldots,N\}}\ \prod_{(u,v)\in E(\Gamma)}H_{i(u)j(v)}$$
where each edge appears with its multiplicity. For partitions $\pi,\rho$ of $\{1,\ldots,d\}$ write $\Gamma(\pi,\rho)$ for the graph whose black and white vertices are their respective blocks, with edge $l$ joining the $2$ blocks containing $l$.
\end{definition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

The indices on distinct vertices may coincide. For instance, if both partitions consist of a single block of size $2$, the contraction is $\sum_{ij}H_{ij}^2=N^2$ for real $H$.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}\label{cumulants}
Let $\log\cosh z=\sum_{r\ge1}c_r z^r/r!$ and $c_\pi=\prod_{V\in\pi}c_{\#V}$. The Ising moments are
$$E(\Omega^d)=\sum_{\pi,\rho}c_\pi c_\rho S_{\Gamma(\pi,\rho)}(H)$$
where only partitions with even block sizes contribute.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
For fixed row indices, the coefficient of $t_1\ldots t_d$ in
$$E\left(\exp\left(\sum_l t_l a_{i_l}\right)\right)=\exp\left(\sum_j\log\cosh\left(\sum_{l:i_l=j}t_l\right)\right)$$
is the sum of $c_\pi$ over partitions on whose blocks the index is constant. Apply the same expansion to the column signs and sum over the indices. This gives the moment formula of \cite{Unification}. Evenness of $\log\cosh$ removes odd blocks.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|c|c|}\hline
\textcolor{glowblue}{Order $r$} & \textcolor{glowblue}{2} & \textcolor{glowblue}{4} & \textcolor{glowblue}{6} & \textcolor{glowblue}{8} & \textcolor{glowblue}{10} & \textcolor{glowblue}{12}\\
\hline
Single sign $c_r$ & 1 & -2 & 16 & -272 & 7936 & -353792\\
\hline
Pairings only & 1 & 3 & 15 & 105 & 945 & 10395\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 2.}} The derivatives of $\log\cosh z$ at zero and the numbers of pairings. At order $4$ the single block corrects the $3$ pairings to give $E(a_i^4)=1$.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

We use the Jones transfers with the normalization of \cite{Unification}. All capital traces are unnormalized.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{definition}\label{higher}
For a complex Hadamard matrix $H$ and $k\ge2$ put
$$A_{i,x}=\prod_{s\in \mathbb Z_k}\overline{H_{i_s x_s}}H_{i_{s+1}x_s},\qquad T_k(H)=N^{-k-1}AA^*$$
where $i,x$ are systems of $k$ indices from $1$ to $N$, read cyclically.
\end{definition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

At $k=2$ the sums over the $2$ column indices in $AA^*$ are conjugate to each other. In particular
$$(T_2(H))_{xc,yd}=\frac1{N^3}\left|\sum_\lambda H_{x\lambda}\overline{H_{c\lambda}}\overline{H_{y\lambda}}H_{d\lambda}\right|^2$$
where $(x,c)$ and $(y,d)$ index the rows and columns. For higher $k$ one can keep the cyclic order by using a rectangular grid with opposite sides identified.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{definition}\label{grid}
For $k,m\ge2$ let $\Gamma_{k,m}$ have a black and a white copy of $\mathbb Z_k\times \mathbb Z_m$. Join the white vertex $(s,t)$ to the $4$ black vertices
$$(s,t),\quad(s+1,t),\quad(s,t+1),\quad(s+1,t+1)$$
using cyclic indices in both directions.
\end{definition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

The black vertices are corners and the white vertices are squares. The graph is simple, connected and regular of degree $4$. Indeed each square has $4$ distinct corners, and any horizontal or vertical step between corners can be made through an incident square.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small

\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 11.}} The $4$ couplings at a white vertex. Identify opposite sides of each grid. Boundary copies of the same black vertex carry the same row label.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}\label{contraction}
For real $H$ we have
$$S_{\Gamma_{k,m}}(H)=N^{(k+1)m}Tr(T_k(H)^m)$$
for every $k,m\ge2$.
\end{lemma}

\begin{proof}
Expand the cyclic product of $m$ entries of $AA^*$. At step $t$ sum over $x^t$ in $A_{i^t,x^t}\bar A_{i^{t+1},x^t}$. The index $x_s^t$ is paired once with each of $i_s^t,i_{s+1}^t,i_s^{t+1},i_{s+1}^{t+1}$. These are exactly the $4$ incidences of the square $(s,t)$. Dividing by $N^{(k+1)m}$ gives the trace.
\end{proof}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

We group the terms of Lemma~\ref{cumulants} by graph isomorphisms preserving the $2$ sides, before imposing any identities specific to $H$.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}\label{coefficient}
For $k,m\ge2$ put $d=4km$ and let $a_{k,m}$ count the automorphisms of $\Gamma_{k,m}$ preserving the $2$ sides. For a real Hadamard matrix $H$ the contribution of this graph to $E(\Omega^d)$ is
$$d!\,\frac{2^{2km}}{a_{k,m}}\,N^{(k+1)m}Tr(T_k(H)^m)$$
In particular the coefficient multiplying $N^9Tr(T_2^3)$ at order $24$ is $32\cdot24!/3$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
The row and column cumulant partitions of the $d$ labeled factors give black and white vertices, joined by one edge for each factor. The cumulant at a vertex of degree $4$ is $E(a_i^4)-3E(a_i^2)^2=-2$. Independence forces one index on each block and imposes no inequalities between blocks. Thus our $2km$ vertices contribute $(-2)^{2km}$. As the graph is simple and has no isolated vertices, a side-preserving automorphism fixing every edge is the identity. The $d!$ edge labelings give $d!/a_{k,m}$ distinct partition pairs. Apply Lemma~\ref{contraction}.

At $(k,m)=(2,3)$ each of the $6$ positions of a hexagon is replaced by a pair of vertices with identical neighbors. Within each pair we may interchange the vertices. The hexagon has $6$ side-preserving symmetries, giving $a_{2,3}=6\cdot2^6=384$. Hence $2^{12}/384=32/3$.
\end{proof}

At $(2,2)$ the graph is $K_{4,4}$. The coefficient is $16!\,2^8/(4!)^2=16!\,4/9$, recovering the term of \cite{Unification}. No degree-$2$ vertex or parallel edge can be removed from any $\Gamma_{k,m}$. This calculation concerns a particular graph contribution. At order $20$ the other graphs do compensate for its variation. The $3$ examples in \cite{Unification} have the same $24$th moment and different values of $Tr(T_2^3)$, so the sum of the remaining contributions changes by exactly the opposite amount.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}\label{counts}
For $2\le k\le m$ the denominator in Theorem~\ref{coefficient} is
$$a_{k,m}=\begin{cases}
(4!)^2 & k=m=2\\
2m\cdot2^{2m} & k=2<m\\
4km & 3\le k<m\\
8km & 3\le k=m
\end{cases}$$
Interchanging $k,m$ gives the same graph and must be counted only once.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
For $k=m=2$ one can permute each side arbitrarily. At $k=2<m$ the equal neighborhoods give $2m$ pairs of twins. Their quotient is a $2m$-cycle with $2m$ side-preserving symmetries and each twin pair can be interchanged independently. For $k,m\ge3$, grid neighbors are exactly the pairs of corners sharing $2$ squares. At a corner, $2$ of its neighbors point in perpendicular directions precisely when they belong to one square with it. Thus opposite directions are intrinsic. Continuing straight recovers cycles of lengths $k,m$.

The image of one corner and of an ordered perpendicular pair of neighbors fixes the grid by straight continuation and completing squares. Each square is determined by its corners. There are $km$ choices of origin and $4$ sign choices, with an extra interchange at $k=m$. Translations, reflections and the allowed interchange realize all choices.
\end{proof}

The program \texttt{check\_XIII.py} verifies these counts at $(2,2),(2,3),(3,3)$ and evaluates the contraction at $(2,3)$ directly for the Walsh matrix of order $4$.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{$(k,m)$} & \textcolor{glowblue}{Junctions $d$} & \textcolor{glowblue}{Symmetries $a_{k,m}$} & \textcolor{glowblue}{$2^{2km}/a_{k,m}$}\\
\hline
$(2,2)$ & $16$ & $576$ & $4/9$\\
\hline
$(2,3)$ & $24$ & $384$ & $32/3$\\
\hline
$(2,4)$ & $32$ & $2048$ & $32$\\
\hline
$(3,3)$ & $36$ & $72$ & $32768/9$\\
\hline
$(3,4)$ & $48$ & $48$ & $1048576/3$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 3.}} The combinatorial factor left after dividing by $d!$. Interchanging the $2$ side lengths gives no extra term.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

We now let the spins on the $2$ layers come to equilibrium. In the Ising model take $H$ real and use signs. In the planar model take $H$ complex and use phases. In both cases the Gibbs average of an observable $F$ is
$$E_\beta(F)=\frac{E\big(F\exp(\beta\operatorname{Re}(a^*Hb)/\sqrt N)\big)}{E\big(\exp(\beta\operatorname{Re}(a^*Hb)/\sqrt N)\big)}$$
where $E$ uses independent uniform spins. We are interested in measurements made on the horizontal wires alone. In particular we need no access to the vertical wires or to the energy of an individual junction.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Four spins on one layer]\label{thermal}
Put $S_{xc,yd}=\sum_jH_{xj}H_{dj}\overline{H_{cj}H_{yj}}$. For Ising spins on $4$ distinct rows we have
$$E_\beta(a_xa_ca_ya_d)=-\frac{2\beta^4}{N^2}S_{xc,yd}+O(\beta^6)$$
For planar rotators, put $m_{ij}=1$ for $i=j$ and $m_{ij}=2$ otherwise. If $\{x,d\}\cap\{c,y\}=\emptyset$ then
$$E_\beta(a_xa_d\overline{a_ca_y})=-\frac{m_{xd}m_{cy}\beta^4}{64N^2}S_{xc,yd}+O(\beta^6)$$
In each case the coefficients of order $4$ determine $T_2(H)$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Fix $a$ and put $h_j=\sum_i\bar a_iH_{ij}$. Summing over the other layer gives a product of one-spin averages with arguments $t_j=\beta|h_j|/\sqrt N$. The logarithms of these averages are
$$\begin{aligned}
\log\cosh t&=t^2/2-t^4/12+O(t^6)\\
\log\left(\sum_{k\ge0}\frac{(t/2)^{2k}}{(k!)^2}\right)&=t^2/4-t^4/64+O(t^6)
\end{aligned}$$
respectively. The second formula follows by keeping equal powers of a phase and its conjugate in the exponential, as in \cite{Rotators}. By orthogonality $\sum_j|h_j|^2=N^2$ for every $a$. The entire quadratic term thus cancels between numerator and denominator.

Both observables have mean zero at $\beta=0$. Writing $c=1/12$ or $1/64$, we obtain
$$E_\beta(F)=-\frac{c\beta^4}{N^2}\sum_j E(F|h_j|^4)+O(\beta^6)$$
since the expansions are uniform for fixed $N$. With signs, all $4$ labels must occur once, giving $4!$ terms. With phases, the $2$ factors of $h_j$ must supply $x,d$ and the $2$ factors of $\bar h_j$ must supply $c,y$. There are $m_{xd}m_{cy}$ choices, including the cases of a repeated index within a pair.

Finally, a repeated sign index cancels out of the product of matrix entries. For phases the same holds for any index common to the $2$ pairs. Orthogonality then gives $0$ or $N$ for the remaining sum. This accounts for every entry of $T_2(H)$ by Definition~\ref{higher}.
\end{proof}

For example, take $x=d=0$ and $c=y=1$ in the rotator model on $4$ wires per layer. For the cyclic Fourier table the sum of the squares of the second row is zero. For the Walsh table it is $4$. Thus the coefficient of $\beta^4$ in the mean of $\cos(2\theta_0-2\theta_1)$, with $a_j=e^{\mathrm i\theta_j}$, is $0$ and $-1/256$, respectively. The program \texttt{response.py} checks both expansions, including complex coefficients on a deformed Fourier table.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize]
\filldraw[fill=white,draw=black!40] (0,1.18) circle (0.515);
\draw[glowgold,line width=1.35pt,->,>=stealth] (0,1.18) to (0.455,1.18);
\node[] at (0,0.26) {$1$};
\filldraw[fill=white,draw=black!40] (1.3,1.18) circle (0.515);
\draw[glowgold,line width=1.35pt,->,>=stealth] (1.3,1.18) to (0.845,1.18);
\node[] at (1.3,0.26) {$-1$};
\filldraw[fill=white,draw=black!40] (2.6,1.18) circle (0.515);
\draw[glowgold,line width=1.35pt,->,>=stealth] (2.6,1.18) to (3.055,1.18);
\node[] at (2.6,0.26) {$1$};
\filldraw[fill=white,draw=black!40] (3.9,1.18) circle (0.515);
\draw[glowgold,line width=1.35pt,->,>=stealth] (3.9,1.18) to (3.445,1.18);
\node[] at (3.9,0.26) {$-1$};
\node[] at (1.95,2.18) {$F_4$};
\node[] at (4.99,1.18) {$=0$};
\filldraw[fill=white,draw=black!40] (7.26,1.18) circle (0.515);
\draw[glowblue,line width=1.35pt,->,>=stealth] (7.26,1.18) to (7.715,1.18);
\node[] at (7.26,0.26) {$1$};
\filldraw[fill=white,draw=black!40] (8.56,1.18) circle (0.515);
\draw[glowblue,line width=1.35pt,->,>=stealth] (8.56,1.18) to (9.015,1.18);
\node[] at (8.56,0.26) {$1$};
\filldraw[fill=white,draw=black!40] (9.86,1.18) circle (0.515);
\draw[glowblue,line width=1.35pt,->,>=stealth] (9.86,1.18) to (10.315,1.18);
\node[] at (9.86,0.26) {$1$};
\filldraw[fill=white,draw=black!40] (11.16,1.18) circle (0.515);
\draw[glowblue,line width=1.35pt,->,>=stealth] (11.16,1.18) to (11.615,1.18);
\node[] at (11.16,0.26) {$1$};
\node[] at (9.21,2.18) {$W_4$};
\node[] at (12.25,1.18) {$=4$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 12.}} The second row after doubling each angle. The cyclic array gives cancellation, while the Walsh array gives alignment. This is measured by the second angular harmonic.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

This is the same flux information that appears in the eighth moment in \cite{Rotators}. Indeed, with $F$ now denoting the flip of the tensor factors,
$$N^3Tr(T_2F)=\sum_{x,c}\left|\sum_j H_{xj}^2\bar H_{cj}^2\right|^2$$
by expanding the trace. The terms with $x=c$ sum to $N^3$. The rest can be read from the second harmonics of the relative angles, by taking $x=d$ and $c=y$ above. The eighth absolute moment of $a^*Hb$ is a universal polynomial in $N$ plus $18$ times this remainder \cite{Unification,Rotators}. For the Walsh and cyclic tables of order $4$ the $2$ full sums are $256$ and $128$. The difference of their eighth absolute moments is therefore $2304$.

\section{Coupled spin arrays}\label{coupled}

Fix $k,m\ge2$, put $d=4km$ and take $H$ real. Use one spin array for each edge of $\Gamma_{k,m}$. Each individual unscaled sum has the usual glow. To isolate one contraction, we correlate the $4$ spins at each vertex.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{definition}
Independently at each vertex choose $3$ independent uniform sign vectors $u,v,w\in\{-1,1\}^N$. Assign
$$u,\qquad v,\qquad w,\qquad uvw$$
to the $4$ incident edges in any fixed order, using pointwise products. For an edge $e$ use the vectors $a_e,b_e$ at its black and white ends and set $X_e=a_e^t H b_e$.
\end{definition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

Any $3$ vectors at one vertex are independent. Using all $4$ gives
$$E(u_i v_j w_l u_p v_p w_p)=\mathbf 1_{i=j=l=p}$$
so precisely the labelings in the graph sum survive. The $2$ ends of one edge are independent and hence $X_e$ has the law of $\Omega$.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small

\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 13.}} The $8$ equally likely assignments at one coordinate of one vertex. Deleting any row gives every sign triple once. Multiplying the $4$ entries in any column gives $+1$.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}\label{readout}
Fix an edge $e_0$. With $d=4km$, $Y_+=\sum_e X_e$ and $Y_-=Y_+-2X_{e_0}$ we have
$$\frac{E(Y_+^d)-E(Y_-^d)}{2d!}=E\left(\prod_e X_e\right)=N^{(k+1)m}Tr(T_k(H)^m)$$
All lower moments of $Y_+$ and $Y_-$ agree.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
The constraint at every vertex gives exactly the sum $S_{\Gamma_{k,m}}(H)$. To isolate the product, expand the difference of the moments. Only terms with odd multiplicity at $e_0$ remain. Simultaneously negating any $2$ vectors at a vertex preserves their joint law. A nonzero term must therefore have equal multiplicity parities on all incident edges. Connectivity propagates odd parity to every edge. This requires at least $d$ factors and at degree $d$ each edge occurs once, with coefficient $2d!$.
\end{proof}

What can we lose by recording only the total energy of a single array? At order $20$ the usual glow is the same for all real Hadamard matrices, although the cubic traces can differ \cite{Unification}. We give a proof of the first assertion using just $3$ rows at a time and a parity argument.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}\label{three}
Let $H$ be a real Hadamard matrix of order $20$, $b$ a uniform sign vector and $Y=Hb$. Then the $|Y_i|$ are all congruent modulo $4$, with common residue $0$ or $2$. In either class the joint distribution of any $3$ distinct absolute coordinates is independent of $H$ and of the choice of rows.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
$2$ rows differ in $10$ positions, so the difference of the corresponding coordinates is twice a sum of $10$ signs. To study $3$ rows, absorb the first into $b$ by coordinatewise multiplication. The remaining $2$ rows have each of the $4$ possible pairs of signs exactly $5$ times, by orthogonality. This determines their joint law with the first row. The class is determined by one absolute coordinate and has probability $1/2$ in either case.
\end{proof}

In particular the conditional moments of degree at most $3$ of the counts of any specified absolute values are universal. Indeed a product of $3$ counts expands into a sum involving at most $3$ distinct rows.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small

\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 14.}} $3$ horizontal wires after changing column signs and sorting. Before conditioning on parity, the numbers of positive vertical spins in the $4$ groups are independent binomial counts.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}\label{oddset}
Normalize the first column of $H$ to consist of ones. When $Y=4u$ with $u$ integral, let $S$ be the set of indices $i$ with $u_i$ odd. Then
$$b_j=b_0\prod_{i\in S}H_{ij}$$
where the first column has index $0$.
\end{lemma}

\begin{proof}
By $H^tu=5b$ we have
$$5(b_j-b_0)=-2\sum_{i:H_{ij}=-1}u_i$$
After division by $2$ the left side is odd precisely when $b_j\ne b_0$. The right side is odd precisely when the displayed product is $-1$.
\end{proof}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

These observations determine the full multiset law because the norm leaves very few possible counts.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}\label{glow20}
For every real Hadamard matrix of order $20$ the multiset of absolute coordinates of $Hb$ has the same distribution. In particular all these matrices have the same Ising glow.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
We may normalize the first column by row signs. Orthogonality gives
$$\sum_i Y_i^2=400,\qquad |Y_i|+|Y_j|\le20\quad(i\ne j)$$
Indeed the sum and the difference of $2$ rows each have $10$ nonzero entries of modulus $2$. We use Lemma~\ref{three} in the $2$ classes separately. A distribution on $r$ given distinct numbers is determined by its moments of orders $0,\ldots,r-1$ by Vandermonde.

First suppose the $|Y_i|/2$ are odd, and let $n_j$ count the indices with $|Y_i|/2=j$. The sum of squares is $100$ and any $2$ entries sum to at most $10$. If the maximum is $9$ the others are all $1$. If it is $7$ there are $4$ threes and $15$ ones. The probabilities of these cases are $E(n_9)$ and $E(n_7)$ in this class. For the remaining possibilities the norm gives
$$n_3+3n_5=10,\qquad n_5\in\{0,1,2,3\}$$
and $n_5$ determines the profile. Subtract the known cases from the moments of $n_5$ of orders $0,1,2,3$. The remaining probabilities are universal.

Next suppose $Y=4u$. Now let $n_j$ count occurrences of $j$ among the $|u_i|$ and put $s=\#S$. We have
$$\sum_i u_i^2=25,\qquad |u_i|+|u_j|\le5\quad(i\ne j),\qquad s\in\{1,5,9,13,17\}$$
where the last assertion follows by reduction modulo $4$. A maximum of $5$ forces all other entries to vanish. A maximum of $4$ forces $9$ ones and $10$ zeros. Again their probabilities are given by the means of $n_5,n_4$.

For a maximum at most $3$ the case $s=1$ is impossible. Indeed Lemma~\ref{oddset} would make $b$ a signed row and give maximum $5$. At $s=17$ the product in that lemma equals the product of the $3$ complementary rows, since every column has product one. The $3$ corresponding coordinates of $Y$ vanish by pairwise orthogonality. Hence $17+8n_3=25$, giving $n_3=1$.

After removing the cases with maximum $4,5$, the moments of $s$ through degree $3$ determine the masses at $5,9,13,17$. Since $n_3$ is either zero or one, the moments
$$E(n_3),\qquad E(sn_3),\qquad E(s^2n_3)$$
after subtraction of the known contribution at $s=17$ determine the masses with $n_3=1$ at $s=5,9,13$. These moments are universal because $s$ is a sum of counts. Now $n_1=s-n_3$ and $4n_2=25-s-8n_3$ determine the remaining counts.

Finally, conditioned on $b$ the characteristic function of $a^tHb$ is $\prod_i\cos(tY_i)$. Averaging over the multiset gives the assertion about the glow.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small

\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 15.}} Absolute half-fields in the odd class. Powers indicate repetitions. All $3$ profiles have squared norm $100$. The profile on the right gives a much larger sum of absolute fields.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

We give the $3$ different cubic traces of \cite{Unification} using explicit matrices so that the comparison requires no catalog.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{definition}\label{paley}
Index rows and columns by $0,\ldots,19$. Give $P$ first row and column equal to one. For $1\le i,j\le19$ put $P_{ij}=-1$ if $j-i$ is a square modulo $19$, including zero, and $P_{ij}=1$ otherwise. Obtain $Q$ from $P$ and then $R$ from $Q$ by reversing the signs on the following rectangles
$$
\begin{array}{|c|c|c|}\hline
\text{Step}&\text{Rows}&\text{Columns}\\
\hline
P\to Q & \{0,1,2,13\}&\{0,4,15,16\}\\
 & \{3,5,8,18\}&\{9,12,14,18\}\\
\hline
Q\to R & \{0,1,4,6\}&\{4,14,15,19\}\\
 & \{2,10,11,17\}&\{3,9,10,18\}\\
\hline
\end{array}$$
using both rectangles at each step.
\end{definition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

The first matrix is the Paley matrix in a convenient normalization. The $2$ changes of signs are specified entirely by the table.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
%
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 16.}} All $400$ junctions, with rows and columns numbered from $0$. Blue favors equal spins, gold opposite spins. White dots mark the $32$ junctions reversed at each step.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}\label{twenty}
The matrices $P,Q,R$ are Hadamard matrices with the same glow. Their values of $Tr(T_2^3)$, in this order, are
$$\frac{219124}{78125},\qquad\frac{1116356}{390625},\qquad\frac{230644}{78125}$$
so the coupled moment of order $24$ distinguishes all $3$.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
For each of $P,Q,R$ direct multiplication gives $HH^t=20I$, so Theorem~\ref{glow20} applies. To evaluate the traces form $U_{xc,j}=H_{xj}H_{cj}$ and let $B$ be the entrywise square of $UU^t$. By Definition~\ref{higher}, $B=20^3T_2(H)$. Integer summation gives
$$\sum_{i,j}(B^2)_{ij}B_{ij}= \begin{cases}1436051046400 & H=P\\1463230136320 & H=Q\\1511548518400 & H=R\end{cases}$$
respectively, where $i,j$ are pair indices. Divide by $20^9$ and apply Theorem~\ref{readout}. The program \texttt{check\_XIII.py} verifies these products and independently checks the equality of the multiset laws.
\end{proof}

A signed row permutation conjugates $T_2$ by the induced permutation of pairs, and signed column permutations leave it unchanged. Thus the distinct cubic traces show that $P,Q,R$ are inequivalent. Hall \cite{Hal} proved that there are exactly $3$ equivalence classes at order $20$, so these matrices represent all of them. Thus $P,Q,R$ give a concrete instance of cancellation in Theorem~\ref{coefficient}. Their $24$th moments coincide, while the contributions of $\Gamma_{2,3}$ are pairwise distinct.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{Array} & \textcolor{glowblue}{$Tr(T_2^3)$} & \textcolor{glowblue}{$20^9Tr(T_2^3)$} & \textcolor{glowblue}{Change from $P$}\\
\hline
$P$ & $2.804787$ & $1436051046400$ & $0$\\
\hline
$Q$ & $2.857871$ & $1463230136320$ & $27179089920$\\
\hline
$R$ & $2.952243$ & $1511548518400$ & $75497472000$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 4.}} The coupled signal at order $24$. The trace is rounded to $6$ decimal places. The last column gives the exact difference in the graph sums.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

Here is the common law from Theorem~\ref{glow20}. Write $y=Hb/2$ and let $n_j$ count the indices with $|y_i|=j$. For $n=(n_0,\ldots,n_{10})$ the column $M=M(n)$ counts sign vectors up to simultaneous reversal, so the probability is $M/2^{19}$. The last column gives $L=\sum_i|(Hb)_i|$. A dot denotes zero.

\begin{center}
\setlength{\arraycolsep}{5pt}
$\begin{array}{|rrrrrrrrrrr|r|r|}\hline
n_0 & n_1 & n_2 & n_3 & n_4 & n_5 & n_6 & n_7 & n_8 & n_9 & n_{10} & M &L\\
\hline
4 & \cdot & 13 & \cdot & 3 & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & 41040 & 76\\
 7 & \cdot & 9 & \cdot & 4 & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & 109440 & 68\\
 10 & \cdot & 5 & \cdot & 5 & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & 10944 & 60\\
 3 & \cdot & 16 & \cdot & \cdot & \cdot & 1 & \cdot & \cdot & \cdot & \cdot & 1140 & 76\\
 6 & \cdot & 12 & \cdot & 1 & \cdot & 1 & \cdot & \cdot & \cdot & \cdot & 36480 & 68\\
 9 & \cdot & 8 & \cdot & 2 & \cdot & 1 & \cdot & \cdot & \cdot & \cdot & 54720 & 60\\
 12 & \cdot & 4 & \cdot & 3 & \cdot & 1 & \cdot & \cdot & \cdot & \cdot & 4560 & 52\\
 10 & \cdot & 9 & \cdot & \cdot & \cdot & \cdot & \cdot & 1 & \cdot & \cdot & 3800 & 52\\
 19 & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & 1 & 20 & 20\\
\hline
\cdot & 10 & \cdot & 10 & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & 20064 & 80\\
 \cdot & 12 & \cdot & 7 & \cdot & 1 & \cdot & \cdot & \cdot & \cdot & \cdot & 132240 & 76\\
 \cdot & 14 & \cdot & 4 & \cdot & 2 & \cdot & \cdot & \cdot & \cdot & \cdot & 82080 & 72\\
 \cdot & 16 & \cdot & 1 & \cdot & 3 & \cdot & \cdot & \cdot & \cdot & \cdot & 4560 & 68\\
 \cdot & 15 & \cdot & 4 & \cdot & \cdot & \cdot & 1 & \cdot & \cdot & \cdot & 22800 & 68\\
 \cdot & 19 & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & 1 & \cdot & 400 & 56\\
\hline
\end{array}$
\end{center}

We can compute the table with only $4$ binomial counts. In the proof of Lemma~\ref{three} let $k_{uv}$ count the positive signs among the $5$ positions of type $(u,v)$, with $u,v=\pm1$. For the $3$ chosen rows we get
$$(Y_1,Y_2,Y_3)=\sum_{u,v=\pm1}(2k_{uv}-5)(1,u,v)$$
where $Y=Hb$ and the $k_{uv}$ are independent with law $\operatorname{Bin}(5,1/2)$. For example, an entry $|Y_i|=20$ occurs at most once and has probability $2/2^{20}$ at a given position. This gives $M=20$ in the last row of the even class.

More generally, put $D_{abc}(n)=n_a(n_b-\mathbf 1_{a=b})(n_c-\mathbf 1_{a=c}-\mathbf 1_{b=c})$. This counts ordered choices of $3$ distinct positions with values $a,b,c$ of $|Y_i|/2$. For each $a,b,c$ the entries of the table satisfy
$$2\sum_n M(n)D_{abc}(n)=20\cdot19\cdot18\sum_k\prod_{u,v=\pm1}\binom{5}{k_{uv}}$$
where the second sum runs over the $0\le k_{uv}\le5$ giving $(|Y_1|,|Y_2|,|Y_3|)=2(a,b,c)$. Indeed the left side counts the choices over the full sign cube and the right side counts them by rows. Summing over one or $2$ values recovers the corresponding counts for pairs and single positions. These identities determine the table by the proof of Theorem~\ref{glow20}. The program \texttt{check\_XIII.py} verifies the identities by summing over the $6^4$ choices of $k$.

The table recovers the maximal excess at order $20$ \cite{FK}. It also explains the equality of absolute permanents found by Wanless \cite{Wan}.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}\label{permanent}
Every real Hadamard matrix $H$ of order $20$ satisfies
$$\max_{a,b\in\{-1,1\}^{20}}a^tHb=80,\qquad |\operatorname{per}(H)|=219414528$$
where the maximum is the maximal excess in the equivalence class of $H$.
\end{corollary}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
For fixed $b$ the maximum over $a$ is $L$. Its largest value in the table is $80$, attained when $n_1=n_3=10$.

For the permanent we use the sign formula of Glynn \cite{Glynn}
$$\operatorname{per}(H)=E\left(\prod_j b_j\prod_i(Hb)_i\right)=2^{20}E\left(\prod_j b_j\prod_i y_i\right)$$
Indeed, on expanding the first expectation each column must occur an odd number of times, hence exactly once.

When the $y_i$ are even, at least one vanishes. Otherwise the $20$ nonzero integers $y_i/2$ would have squares summing to $25$, and $5$ cannot be written as a sum of the positive increments $3,8,15,\ldots$ over $1$.

When the $y_i$ are odd, write $y_1=10-k$ with $k$ the number of disagreements of $b$ with the first row. Thus $k$ is odd, $\prod_j b_j$ is fixed, and we can pass between any $2$ such vectors by changing $2$ signs at a time. Changing the signs at $j,l$ changes $y_i$ by $\pm2$ precisely when $b_jH_{ij}=b_lH_{il}$. There are exactly $10$ such rows by column orthogonality. Each changed odd entry is negated modulo $4$, so
$$\prod_j b_j\prod_i y_i=c\qquad\text{modulo }4$$
throughout this class, for a fixed $c\in\{-1,1\}$ depending on $H$.

Let $\chi(t)$ be $0$ for even $t$ and $\pm1$ for $t=\pm1$ modulo $4$. For an odd entry, $\chi(y_i)=\operatorname{sgn}(y_i)\chi(|y_i|)$. Applying $\chi$ to the congruence determines the missing sign and gives
$$\operatorname{per}(H)=c\,2^{20}E\left(\prod_i\chi(|y_i|)|y_i|\right)=2c\sum_{\text{odd class}} M(n)\prod_{j\in\{1,3,5,7,9\}}(\chi(j)j)^{n_j}$$
where the sum uses the $6$ rows of the odd class. By Theorem~\ref{glow20} only $c$ can depend on $H$. Substitution gives $-219414528c$, as claimed.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small

\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 17.}} One ground state per array. Disks give the vertical spins $b$, blue for $+1$ and gold for $-1$. Bars show $Hb$. For $Q,R$ even these fields coincide. The program \texttt{pictures.py} finds the first choice giving $\Omega=80$ in binary order.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

Equality of the energy distributions does not by itself tell us whether individual wires are correlated. To answer this we need a conditional version of the multiset argument. Fix one layer, say the rows, and write
$$s_I=\sum_{j=0}^{19}\prod_{i\in I}H_{ij},\qquad A_I=\prod_{i\in I}a_i$$
for a set $I$ of distinct rows. We continue to use zero applied field.

For $\#I=4$ the histogram of $|s_I|$ is the $4$-profile of Cooper, Milas and Wallis \cite{CMW}. Column signs disappear from the product, while a change of row signs can reverse $s_I$. Taking absolute values and forgetting the row labels therefore gives an invariant of Hadamard equivalence. In the magnetic experiment we know which wires were measured and how their spins were oriented. We can retain both the labels and the signs.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}[Observing one layer]\label{onelayer}
For any real Hadamard matrix of order $20$ and any inverse temperature, the marginal law of any $3$ spins in the same layer is uniform. For $4$ distinct rows the mean $E_\beta(A_I)$ is an odd function of $s_I$, the same function for every array. The possible arguments are $\pm4,\pm12$.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Start with independent signs $a$ and fix their values on $I$. After summing out $b$ the weight of $a$ is
$$\prod_{j=0}^{19}2\cosh\left(\frac{\beta(H^ta)_j}{\sqrt{20}}\right)$$
so we need only the conditional law of the multiset of absolute column fields. By the proof of Theorem~\ref{glow20} applied to $H^t$, this law is determined by the joint moments of the counts through degree $3$. Indeed the restrictions on possible profiles hold pointwise, and the moment inversions work for arbitrary masses, separately in the $2$ parity classes. The class itself is read from any one absolute field.

Choose $3$ distinct column indices uniformly in order. The joint law of their absolute fields gives all these moments by counting ordered samples without replacement. More explicitly, probabilities of prescribed values multiplied by $20\cdot19\cdot18$ give the third factorial moments of the counts, with lower orders obtained by taking marginals. Restriction to a parity class is automatic once one value is specified.

Change column signs to make the first marked row positive. On the chosen columns the row patterns, identified up to simultaneous reversal of their $3$ entries, come in $4$ kinds, each occurring $5$ times by orthogonality. Delete the marked rows. The remaining contributions to the $3$ fields are independent random signs times these patterns, so their joint law depends only on the kinds deleted. We then add the fixed contributions from the marked rows.

For $2$ marked rows the second row has $10$ signs of either kind. Its sampled pattern and the opposite pattern have equal probability and delete the same kind. Thus changing the second marked spin has no effect on the multiset law. Reversing all spins handles the first one too. The pair stays uniform under the Gibbs weight. All odd moments vanish by simultaneous reversal of both layers, so every triple is uniform. Transposition treats the other layer.

For $4$ marked rows write $r,s,t$ for the entries of the last $3$ marked rows in a column after normalization. The number of columns with a given pattern is
$$\frac{20+rst\,s_I}{8},\qquad r,s,t=\pm1$$
by expanding the $3$ sign indicators and using orthogonality. This determines their joint sampling law on the $3$ columns. Thus the conditional weight of every assignment of the marked spins depends on the array only through $s_I$. Changing one marked row sign negates both $s_I$ and the correlation.

Integrality gives $s_I=4\ (8)$. Fix rows $i,j,k$ and expand their pointwise product in the orthogonal row basis. Its scalar products with the chosen rows vanish. Parseval gives
$$\sum_{l\notin\{i,j,k\}}s_{\{i,j,k,l\}}^2=400$$
since the squared norm of the product is $20$. Each of the $17$ terms is at least $16$. The excess is $400-17\cdot16=128=12^2-4^2$. Hence exactly one fourth row gives absolute value $12$, and all others give $4$.
\end{proof}

The uniformity assertion concerns a single layer. Across the layers even the initial slope gives information, since differentiating at $\beta=0$ gives
$$\left.\frac{d}{d\beta}E_\beta(a_i b_j)\right|_{\beta=0}=\frac{H_{ij}}{\sqrt{20}}$$
by independence of the spins at infinite temperature. The interest of a measurement within one layer is that the entire other layer can be inaccessible.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small

\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 18.}} Complete the triple $0,1,3$ by a fourth row. The exceptional sum of magnitude $12$ occurs at $17$ for $P$ and at $9$ for both $Q$ and $R$. This triple alone cannot distinguish $Q$ from $R$.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

Let us come back to the thermodynamics of the $3$ arrays. Use the labeling of Definition~\ref{paley}, with $a$ on the rows, and set
$$X=a_0a_1(a_3a_{17}-a_{10}a_{18})$$
The choice of the wires can be understood directly from the junctions. Multiplying the $4$ rows of the first product and adding gives $12,4,4$ for $P,Q,R$. For the second product we get $4,4,12$. By Theorem~\ref{thermal} the leading coefficients of $E_\beta(X)$ are therefore $-1/25,0,1/25$. It remains to see what happens on cooling the arrays.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[A thermal distinction at order $20$]\label{contrast}
For the $3$ labeled arrays $P,Q,R$ the zero-field partition function $Z$ is the same. Their averages of $X$ are respectively
$$-f(\beta),\qquad 0,\qquad f(\beta)$$
where $f(\beta)>0$ for every $\beta>0$. We have $f(\beta)\sim\beta^4/25$ at high temperature and $f(\beta)\to20/627$ at zero temperature.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Equality of the partition functions follows from Theorem~\ref{glow20} by summing $e^{\beta\Omega/\sqrt{20}}$ over the $2^{40}$ configurations. We use a finite integer calculation for the signed sums. Put $z=e^{\beta/\sqrt{20}}$ and, for $I$ a set of $4$ rows, form
$$B_I(H,z)=2\sum_{b_0=1}\prod_{i=0}^{19}\left(z^{(Hb)_i}+(-1)^{\mathbf 1_{i\in I}}z^{-(Hb)_i}\right)$$
where the other $19$ signs are free. Indeed summing over $a_i$ gives a difference on the selected wires and a sum on the others. Replacing $b$ by $-b$ reverses $4$ differences and has no effect on the product.

Take $I=\{0,1,3,17\}$ and $J=\{0,1,10,18\}$. Then $B_I-B_J=Z E_\beta(X)$. By Lemma~\ref{onelayer} only the sums for $s_I=4,12$ are needed. Write $x=z^4$ and $u=x+x^{-1}-2$. The finite calculation for $P$ gives
$$-B_J(P,z)=32\sum_{k=2}^{20}c_k u^k,\qquad B_J(P,z)-B_I(P,z)=64\sum_{k=2}^{20}d_k u^k$$
with the following positive coefficients. Thus the $2$ sums are $Zg(\beta)$ and $Zf(\beta)$, respectively, where $-g$ is the mean for a quartet with sum $4$.

\begin{center}
\begin{tabular}{|r|r|r|r|r|r|}\hline
$k$&$c_k$&$d_k$&$k$&$c_k$&$d_k$\\
\hline
2&1073741824&1073741824&12&6263305216&6420079616\\
3&8589934592&8589934592&13&1683164672&1740207616\\
4&32078036992&32078036992&14&356910784&372457408\\
5&73886859264&73886859264&15&58847552&61996608\\
6&117272739840&117306294272&16&7352062&7816590\\
7&136046444544&136214216704&17&665735&713775\\
8&119547887616&119929569280&18&40350&43602\\
9&81413931008&81938219008&19&1395&1521\\
10&43602829312&44088909824&20&18&20\\
11&18523111424&18844893184&&&\\
\hline
\end{tabular}
\end{center}

For $Q$ both quartet sums are $4$. For $R$ their order is reversed from that for $P$. This gives the claimed pattern.

Here are full details for reproducing the finite step. For each of the $2^{19}$ sign choices start with $p_0=1$ and all other coefficients zero. At each row, with $v=(Hb)_i$, replace the entire list by
$$p'_s=p_{s-v}+(-1)^{\mathbf 1_{i\in I}}p_{s+v}$$
taking missing entries to be zero. Double and add the final lists. Do the same for $J$ and take the indicated combinations. Only the powers $z^{4j}$ with $|j|\le20$ occur. To check the displayed coefficients multiply by $x^{20}$ and put $x=1+t$. Starting with $k=0$, take the coefficient of $t^{2k}$ in the remainder and subtract this coefficient times
$$t^{2k}(1+t)^{20-k}=x^{20}u^k$$
before increasing $k$. The first $2$ coefficients and the final remainder vanish in both cases. The program \texttt{heat.py} implements these operations, grouping equal absolute fields on the marked and unmarked rows separately and retaining the product of the signs on the marked rows.

Now $u>0$ whenever $\beta>0$, and every $d_k$ is positive. The first coefficient gives the stated high-temperature behavior since $u\sim4\beta^2/5$ and $Z(0)=2^{40}$. At the other end the coefficient of $z^{80}$ in $Z$ is $2\cdot20064$ by the multiset table. Indeed the maximizing profile has no zero coordinate, so $b$ determines $a$. The limiting ratio is $64\cdot20/40128=20/627$.
\end{proof}

For the specific heat per spin we use $c=\beta^2(\log Z)''/40$. In terms of the fluctuations of the unscaled sum this gives
$$c(\beta)=\frac{\beta^2}{800}\left(E_\beta(\Omega^2)-E_\beta(\Omega)^2\right)$$
The $2$ measurements can now be compared over the same temperature range.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small

\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 19.}} The specific heat per spin and $E_\beta(X)$ for the $3$ arrays of order $20$. The horizontal axis is inverse temperature in both plots. The curves use the finite sums of \texttt{heat.py}. The strict separation on the right follows from the integer coefficients, independently of the plotting grid.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

For instance at $\beta=2$ the specific heat per spin is about $0.18242$ for each wiring, while the mean of $X$ is about $-0.01671$, $0$ and $0.01671$, respectively. Both products in $X$ can be read from the same spin configuration. This comparison assumes known wire labels and orientations. The cubic traces of Proposition~\ref{twenty} give a distinction independent of these choices.

We can now recover the wiring without having to recognize any of the $3$ representatives. We assume that the orientations and labels of the observed spins are fixed. The opposite wires can always be permuted or reversed, since their spins are summed out.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[One layer at one temperature]\label{onerecover}
For a real Hadamard matrix of order $20$, fix a reference row. At any one finite positive temperature the $969$ four-spin means containing this row determine the matrix up to signed permutations of its columns. The temperature need not be known. All marginals on at most $3$ row spins are independent of the matrix.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
By Lemma~\ref{onelayer} and the signed sums in Theorem~\ref{contrast}, the means at $s_I=4,12$ are $-g,-g-f$, respectively, with $g,f>0$. The other $2$ values follow by oddness. Both magnitudes occur by the count in Lemma~\ref{onelayer}. Thus the sign and relative size of a measured mean give $s_I$ without measuring $\beta$.

Number the reference row $0$ and use column signs to make it positive. For each $i$ we now know the matrix
$$M_i(j,k)=\frac{1}{20}\sum_l H_{0l}H_{il}H_{jl}H_{kl}$$
from the measured sums for distinct indices and orthogonality for repeated ones. With $U=H/\sqrt{20}$ this reads
$$M_i=U\operatorname{diag}(H_{i0},\ldots,H_{i,19})U^t$$
so the columns of $U$ are common eigenvectors. Their lists of eigenvalues are the columns of $H$, which are distinct. The joint eigenlines therefore give the required columns up to signs and permutation. A similar use of joint diagonalization occurs in signal processing, where Cardoso and Souloumiac \cite{CS} use matrices of fourth cumulants to separate independent sources. The last assertion follows from Lemma~\ref{onelayer}.
\end{proof}

For the $3$ prescribed wirings, $2$ correlations on $6$ wires suffice. To recover an arbitrary labeled table the argument uses $\binom{19}{3}=969$ correlations. Absolute errors strictly below $\min(g,f/2)$ preserve both the signs and the ordering between the $2$ magnitudes. Indeed, for each triple through row $0$ we need only identify its unique completion of larger magnitude. The allowable error tends to zero at high temperature.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small

\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 20.}} The $4$ possible thermal means $E_\beta(A_I)$ on one layer. At fixed positive $\beta$, the sign distinguishes $2$ pairs and the relative magnitude identifies the quartet sum within each pair.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

The spin coupling also allows the matrix to vary from one step of the trace to the next.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}
Let $H_0,\ldots,H_{m-1}$ be real Hadamard matrices of order $N$, independent of the spins. Use $H_t$ for all edges incident to the squares $(s,t)$ with second coordinate $t$. The right side in Theorem~\ref{readout} becomes
$$N^{(k+1)m}Tr\left(T_k(H_0)\ldots T_k(H_{m-1})\right)$$
conditional on the matrices. For independent identically distributed matrices, averaging gives $N^{(k+1)m}Tr((E T_k)^m)$.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
In the proof of Lemma~\ref{contraction} the factor at step $t$ now uses only $H_t$. Independence gives the product of the expectations in the indicated order.
\end{proof}

For complex matrices we use the planar rotators of \cite{Rotators}. A junction contributes a real energy even though its weight in the Jones sum is complex. We therefore need a correlation of the phases which allows us to read the trace from the real part alone. The conjugations in Definition~\ref{higher} determine which phases to correlate.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{definition}
Assign the signs $\sigma_e=-1,1,1,-1$ to the $4$ incidences of each square in the order of Definition~\ref{grid}. For each vertex $v$ take uniform phase vectors $z_{v,e}$ on its incident edges with
$$\prod_{e\ni v}z_{v,e}^{\sigma_e}=\mathbf 1$$
pointwise, independently over vertices and coordinates.
\end{definition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

This means choosing $3$ phases freely and solving for the fourth. At every vertex $2$ incidences have each sign. As before, $a_e,b_e$ denote the vectors at the black and white ends.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize]
\filldraw[draw=black!40,fill=white] (0,1) circle (1);
\draw[black!23] (-1,1) to (1,1);
\draw[black!23] (0,0) to (0,2);
\draw[glowblue,line width=1.55pt,->,>=stealth] (0,1) to (1,1);
\node[] at (0,-0.4) {$\theta_1=0$};
\node[] at (0,2.42) {$\sigma=-1$};
\filldraw[draw=black!40,fill=white] (3.45,1) circle (1);
\draw[black!23] (2.45,1) to (4.45,1);
\draw[black!23] (3.45,0) to (3.45,2);
\draw[glowgold,line width=1.55pt,->,>=stealth] (3.45,1) to (3.95,1.866);
\node[] at (3.45,-0.4) {$\theta_2=\pi/3$};
\node[] at (3.45,2.42) {$\sigma=1$};
\filldraw[draw=black!40,fill=white] (6.9,1) circle (1);
\draw[black!23] (5.9,1) to (7.9,1);
\draw[black!23] (6.9,0) to (6.9,2);
\draw[glowgold,line width=1.55pt,->,>=stealth] (6.9,1) to (6.9,2);
\node[] at (6.9,-0.4) {$\theta_3=\pi/2$};
\node[] at (6.9,2.42) {$\sigma=1$};
\filldraw[draw=black!40,fill=white] (10.35,1) circle (1);
\draw[black!23] (9.35,1) to (11.35,1);
\draw[black!23] (10.35,0) to (10.35,2);
\draw[glowblue,line width=1.55pt,->,>=stealth] (10.35,1) to (9.484,1.5);
\node[] at (10.35,-0.4) {$\theta_4=5\pi/6$};
\node[] at (10.35,2.42) {$\sigma=-1$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 21.}} $3$ freely chosen angles fix the fourth. Here the $2$ blue angles add up to the same value as the $2$ gold ones, as required by the product constraint.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}
For complex Hadamard matrices $H_t$ of order $N$ independent of the phases, put $X_e=a_e^*H_t b_e$ and form $Y_\pm$ as in Theorem~\ref{readout}. Write $S=N^{(k+1)m}Tr(T_k(H_0)\ldots T_k(H_{m-1}))$. Then
$$\begin{aligned}
E(|Y_+|^d)-E(|Y_-|^d)&=4((d/2)!)^2\operatorname{Re} S\\
E((\operatorname{Re}Y_+)^d)-E((\operatorname{Re}Y_-)^d)&=2^{2-d}d!\operatorname{Re} S
\end{aligned}$$
conditional on the matrices. With one fixed matrix, or after averaging independent identically distributed copies, the trace is real.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Let $n_e$ count occurrences of $X_e$ minus those of $\bar X_e$. Invariance under constant phase changes with product constraint forces $n_e=r\sigma_e$ at each vertex, with $r$ an integer. Connectivity gives a common $r$. The sign change at $e_0$ requires $r$ odd and the total degree gives $d|r|\le d$. Thus $r=\pm1$ and each edge occurs once. For each coordinate the exponents on the incident edges must also be a multiple of the same sign vector. A proper nonempty subset of its entries cannot support such a multiple. Thus the $4$ indices agree at every vertex.

The $2$ choices give $S,\bar S$, by the conjugations in $AA^*$. Each occurs with coefficient $2((d/2)!)^2$ in the difference. Multiplying every white vector by the same phase preserves the constraint, so $Y_\pm$ are circular. In the expansion of the real part only the central term survives, giving
$$E((\operatorname{Re}Y_\pm)^d)=2^{-d}\binom{d}{d/2}E(|Y_\pm|^d)$$
This gives the real energy formula. Positivity of $T_k$ and of its mean gives the reality assertion.
\end{proof}

For $k=2$ the distinction between the $2$ choices of matrices is particularly useful. With the same random matrix at each step we obtain $E(Tr(T_2(H)^m))$ after normalization. With fresh independent copies we obtain $Tr((E(T_2(H)))^m)$.

\section{The pair transfer}

Fix a set $X$ of $N\ge2$ sites. If we divide row $x$ of a Fourier matrix by row $c$, the resulting vector depends only on $x-c$. To measure what remains of this property for a general matrix, we compare the row quotients in pairs.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{definition}\label{transfer}
For a complex Hadamard matrix $H$ its normalized row quotients and their projections are
$$v_{xc}(\lambda)=\frac{H_{x\lambda}\overline{H_{c\lambda}}}{\sqrt N},\qquad P_{xc}=v_{xc}v_{xc}^*$$
For a probability law on these matrices we define the pair transfer $\mathcal T$ by
$$\mathcal T_{xc,yd}=\frac1N E\left(Tr(P_{xc}P_{yd})\right)$$
in the basis of matrix units $E_{xc}$ of $M_N(\mathbb C)$.
\end{definition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

For a single matrix the weight from $(x,c)$ to $(y,d)$ is the squared overlap of the corresponding unit vectors divided by $N$. The choice of pairs agrees with the transfer of Definition~\ref{higher}.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}\label{entry}
The pair transfer is $\mathcal T=E(T_2(H))$. Its entries are
$$\mathcal T_{xc,yd}=\frac1{N^3}E\left(\left|\sum_\lambda H_{x\lambda}\overline{H_{c\lambda}}\overline{H_{y\lambda}}H_{d\lambda}\right|^2\right)$$
and are unchanged by row and column phases or a permutation of the columns.
\end{proposition}

\begin{proof}
The trace of $P_{xc}P_{yd}$ is $|\langle v_{xc},v_{yd}\rangle|^2$. Expanding gives the formula, which agrees with the expansion of $T_2$ in Definition~\ref{higher} after averaging. Its summands acquire the same scalar of modulus one under row phases. Column phases cancel and a permutation only reorders the sum.
\end{proof}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

The same expression results from $Tr(P_{xy}P_{cd})$ in Definition~\ref{transfer}. Thus either pairing of the indices gives the same weight.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.5pt]
\draw[black!32] (0,0) circle[radius=.72cm];
\draw[black!23] (-0.8,0) to (0.8,0);
\draw[black!23] (0,-0.8) to (0,0.8);
\draw[glowblue,line width=.95pt,->,>=stealth] (0,0) to (0.72,0);
\node[] at (0.92,0) {$6$};
\node[] at (0,-1.28) {$y=0,\quad 1/6$};
\draw[black!32] (3.45,0) circle[radius=.72cm];
\draw[black!23] (2.65,0) to (4.25,0);
\draw[black!23] (3.45,-0.8) to (3.45,0.8);
\draw[glowgold,line width=.95pt,->,>=stealth] (3.45,0) to (4.17,0);
\node[] at (4.37,0) {$1$};
\draw[glowgold,line width=.95pt,->,>=stealth] (3.45,0) to (3.81,0.6235);
\node[] at (3.91,0.7967) {$1$};
\draw[glowgold,line width=.95pt,->,>=stealth] (3.45,0) to (3.09,0.6235);
\node[] at (2.99,0.7967) {$1$};
\draw[glowgold,line width=.95pt,->,>=stealth] (3.45,0) to (2.73,0);
\node[] at (2.53,0) {$1$};
\draw[glowgold,line width=.95pt,->,>=stealth] (3.45,0) to (3.09,-0.6235);
\node[] at (2.99,-0.7967) {$1$};
\draw[glowgold,line width=.95pt,->,>=stealth] (3.45,0) to (3.81,-0.6235);
\node[] at (3.91,-0.7967) {$1$};
\node[] at (3.45,-1.28) {$y=1,\quad 0$};
\draw[black!32] (6.9,0) circle[radius=.72cm];
\draw[black!23] (6.1,0) to (7.7,0);
\draw[black!23] (6.9,-0.8) to (6.9,0.8);
\draw[glowgold,line width=.95pt,->,>=stealth] (6.9,0) to (7.62,0);
\node[] at (7.82,0) {$2$};
\draw[glowgold,line width=.95pt,->,>=stealth] (6.9,0) to (6.54,0.6235);
\node[] at (6.44,0.7967) {$2$};
\draw[glowgold,line width=.95pt,->,>=stealth] (6.9,0) to (6.54,-0.6235);
\node[] at (6.44,-0.7967) {$2$};
\node[] at (6.9,-1.28) {$y=2,\quad 0$};
\draw[black!32] (10.35,0) circle[radius=.72cm];
\draw[black!23] (9.55,0) to (11.15,0);
\draw[black!23] (10.35,-0.8) to (10.35,0.8);
\draw[glowgold,line width=.95pt,->,>=stealth] (10.35,0) to (11.07,0);
\node[] at (11.27,0) {$3$};
\draw[glowgold,line width=.95pt,->,>=stealth] (10.35,0) to (9.63,0);
\node[] at (9.43,0) {$3$};
\node[] at (10.35,-1.28) {$y=3,\quad 0$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 22.}} For $F_6$, the $6$ summands at $x=c=d=0$ group by phase. Each arrow carries its multiplicity. Below are $y$ and the transfer weight.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

To interpret the transfer as a measurement on a matrix $A$, we divide columns instead of rows. The column used as divisor is called the anchor.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{definition}\label{anchor}
For a complex Hadamard matrix $H$ and a column $\mu$ put
$$q_{\lambda\mu}(x)=\frac{H_{x\lambda}\overline{H_{x\mu}}}{\sqrt N},\qquad Q_{\lambda\mu}=q_{\lambda\mu}q_{\lambda\mu}^*$$
The diagonal reconstruction in this basis is the map
$$\mathcal D_{H,\mu}(A)=\sum_\lambda(q_{\lambda\mu}^*Aq_{\lambda\mu})Q_{\lambda\mu}$$
where the coefficients are the measured intensities for $A\ge0$.
\end{definition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

Multiplying all columns by the same diagonal unitary preserves orthogonality. Thus the $q_{\lambda\mu}$ form an orthonormal basis, and $q_{\mu\mu}=N^{-1/2}\mathbf 1$. The $Q_{\lambda\mu}$ form an orthonormal basis of its diagonal algebra in Hilbert-Schmidt norm.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small

\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 23.}} Intensities about the unit baseline in $F_8$ at anchor $0$ for unit variances and one correlated pair. Flipping one spin of the pair reverses the contrast.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}\label{mean}
For an independent uniform anchor $\mu$ we have
$$\mathcal T=E(\mathcal D_{H,\mu}),\qquad 0\le\mathcal T\le I,\qquad Tr(\mathcal T)=N$$
on Hilbert-Schmidt space. In matrix unit coordinates $\mathcal T$ is symmetric and stochastic.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
The coefficient of $E_{xc}$ in the mean reconstruction of $E_{yd}$ at fixed $H$ is
$$\frac1{N^3}\sum_{\lambda,\mu}H_{x\lambda}\overline{H_{c\lambda}}\overline{H_{y\lambda}}H_{d\lambda}\overline{H_{x\mu}}H_{c\mu}H_{y\mu}\overline{H_{d\mu}}$$
Averaging over $H$ gives Proposition~\ref{entry}. Each reconstruction is an orthogonal projection of rank $N$, proving the operator bounds and the trace identity. The entries are real, symmetric and $\ge0$. Since the constant matrix is $NQ_{\mu\mu}$, each row sums to one.
\end{proof}

In particular the weights of paths of length $n$ are calculated by $\mathcal T^n$ when the matrices at successive steps are independent. This multiplication requires no Yang-Baxter relation.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{definition}
Write $\Pi$ for the orthogonal projection onto $\operatorname{Fix}\mathcal T$. The gap of the transfer is
$$g=1-\|\mathcal T-\Pi\|_{2\to2}$$
where $2\to2$ refers to the Hilbert-Schmidt norm.
\end{definition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

Thus $g$ measures the rate at which the powers of the mean reconstruction approach $\Pi$. The space onto which they project can be read either from the bases or from the positive entries of $\mathcal T$.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}\label{graph}
Join $(x,c)$ to $(y,d)$ if $\langle v_{xc},v_{yd}\rangle\ne0$ for some $H$ in the support. The following conditions on $A$ are equivalent.
\begin{enumerate}[itemsep=1pt,parsep=0pt]
\item $\mathcal T(A)=A$.
\item $A$ is diagonal in every quotient basis on the support.
\item $A_{xc}$ is constant on each connected component of the graph.
\end{enumerate}
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
The same quadratic form admits the expressions
$$\begin{aligned}
\langle (I-\mathcal T)A,A\rangle_F
 &=E\left(\|A-\mathcal D_{H,\mu}A\|_F^2\right)\\
 &=\frac12\sum_{x,c,y,d}\mathcal T_{xc,yd}|A_{xc}-A_{yd}|^2
\end{aligned}$$
by orthogonality and symmetry, respectively. The first expression vanishes exactly when every reconstruction on the support fixes $A$, by continuity. The edges are precisely the positive entries of $\mathcal T$, again by continuity. Thus the last sum gives the graph criterion of \cite{CommNine}.
\end{proof}

In terms of spin measurements, a common fixed matrix is recovered after every choice of basis. The choice of probabilities affects the decay of the other components. For one table $H$ the same fixed space occurs in the spin model of Jones. Montgomery \cite{Mon} identifies $T_2(H)$ with the restriction of the angle operator to the positive $2$-box space of the ambient spin planar algebra. The power traces also occur as quantum permutation character moments \cite{formal}. Since the eigenvalues lie in $[0,1]$,
$$\lim_{m\to\infty}Tr(T_2(H)^m)=\dim\operatorname{Fix} T_2(H)=\dim P_{2,+}^H$$
where $P_{2,+}^H$ is the positive $2$-box space of the planar algebra of $H$ \cite{Unification}.

For a finite family $H_1,\ldots,H_l$ with common row labels, Nicoar\u{a} \cite{Nic} uses the uniform average of the angle operators to compute the box spaces of the intersection of the standard invariants. At level $2$ the first quadratic form in the proof of Proposition~\ref{graph} gives, for any strictly positive weights summing to one,
$$\operatorname{Fix}\left(\sum_i p_iT_2(H_i)\right)=\bigcap_i\operatorname{Fix}T_2(H_i)=\bigcap_i P_{2,+}^{H_i}$$
with all the spaces embedded in the same spin planar algebra.

For the undeformed Fourier matrix the components are individual group diagonals.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}\label{plain}
For $H_{x\lambda}=\lambda(x)$ on a finite abelian group $X$ the transfer is given by
$$(\mathcal T A)_{xc}=\frac1N\sum_{y\in X}A_{y,y-(x-c)}$$
and is the orthogonal projection onto the matrices constant along each group diagonal.
\end{proposition}

\begin{proof}
In Proposition~\ref{entry} the character sum at $x-c-y+d$ equals $N$ if $x-c=y-d$ and vanishes otherwise. Thus each group diagonal is replaced by its mean.
\end{proof}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small

\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 24.}} Components on ordered pairs $(x,c)$, with labels $0,1,2,3$ on each axis. Mixing the cyclic and Walsh bases merges $2$ classes.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\section{Fourier and Walsh families}\label{walshsection}

For the character table the difference $x-c$ determines the entire row quotient. We first allow a chain of subgroups to group these differences into classes.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{definition}
Let $X$ be a finite abelian group with a strict chain
$$0=K_0<K_1<\ldots<K_b=X,\qquad v(s)=\min\{j:s\in K_j\}$$
We give zero its own color. For $s\ne0$ the color is the coset $s+K_{k-1}$ at level $k=v(s)$. We denote by $\mathcal A$ the space of matrices $A$ for which $A_{xc}$ depends only on the color of $x-c$.
\end{definition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

For instance, in the chain $0<K<X$ every nonzero element of $K$ has its own color. Outside $K$ a whole coset has the same color.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}\label{dimcolor}
Writing $d_j=|K_j|/|K_{j-1}|$, we have
$$\dim\mathcal A=1+\sum_{j=1}^b(d_j-1)\le N$$
with equality precisely for $b=1$.
\end{proposition}

\begin{proof}
At level $j$ the nonzero cosets in $K_j/K_{j-1}$ give $d_j-1$ independent indicator matrices. The diagonal contributes one more. Expanding $N=\prod_j(1+(d_j-1))$ proves the assertion since each $d_j>1$.
\end{proof}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small

\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 25.}} Colors of $x-c$ on $\mathbb F_2^3$ in binary order, taking the low bits first in the chain. The indices above give $8,5,4$ colors.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

To deform a Fourier matrix, multiply a rectangle by a phase. At level $j$ take the rows in a coset of $K_j$ and the columns with a common restriction to $K_j$, as in \cite{CommNine}.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{definition}\label{layer}
The layered Fourier family associated to the chain consists of the matrices
$$H_{x\lambda}=\lambda(x)\prod_{j=1}^{b-1}t^j_{x+K_j,\lambda|_{K_j}},\qquad x\in X,\quad\lambda\in\widehat X$$
where each triple of indices carries a phase. We give these phases independent uniform laws on the circle or on the $q$th roots of unity for a fixed $q\ge3$.
\end{definition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

At $b=1$ the product is empty and $H$ is the character table of $X$. For larger $b$ the nesting of the subgroups preserves row orthogonality.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}
Every matrix in Definition~\ref{layer} is a complex Hadamard matrix.
\end{lemma}

\begin{proof}
Take $x\ne c$ and $k=v(x-c)$. In the quotient of the $2$ rows, the phases of levels $j\ge k$ cancel. The others depend only on $\lambda|_{K_{k-1}}$. Choosing an extension $\lambda_0$ of a fixed restriction we have
$$\sum_{\chi\in K_{k-1}^\perp}(\lambda_0\chi)(x-c)=0$$
where $K_{k-1}^\perp$ consists of the characters trivial on $K_{k-1}$. Indeed $x-c\notin K_{k-1}$. Summing over the restrictions gives orthogonality, and each row has squared norm $N$.
\end{proof}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small

\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 26.}} $2$ phase rectangles in an $8$-site array, with columns grouped by restriction. The violet cells acquire both factors.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

Take $G=\mathbb F_2^r$, $m=2^r\ge4$ and $X=G^2$. The $N=m^2$ sites are pairs $(i,a)$. For $u\in G$ put $w_u(a)=(-1)^{a\cdot u}$. We use the commuting families of \cite{CommNine}.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{definition}\label{ord}
Choose phases $z_{ij}=z_{ji}$ for $i,j\in G$, including $i=j$. The ordinary Walsh family consists of the matrices
$$(H_z)_{ia,jd}=(-1)^{(a+d)\cdot(i+j)}z_{ij}$$
with one parameter for each unordered pair.
\end{definition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

The $m(m+1)/2$ parameters multiply fixed blocks of rank one, with the same phase on transposed blocks. Indeed the block with indices $i,j$ is $z_{ij}w_{i+j}w_{i+j}^t$.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{definition}
Fix distinct coordinate vectors $s,t$ and put $h=s+t$. Write $p(a)=s$ for $a\cdot h=0$ and $p(a)=t$ otherwise. The switched family consists of the matrices
$$(H'_z)_{ia,jd}=(-1)^{(a+d)\cdot(i+j)}\begin{cases}
z_{0,p(a)} & i=0,\ j\in\{s,t\}\\
z_{0,p(d)} & j=0,\ i\in\{s,t\}\\
z_{ij} & \text{otherwise}
\end{cases}$$
with the same parameters as in Definition~\ref{ord}.
\end{definition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

For example, in the blocks $(0,s),(0,t)$ the ordinary phases are $z_{0s},z_{0t}$ on every row. After the switch the $2$ phases agree on each row. For $r=2$, $s=(1,0)$ and $t=(0,1)$, the rows $00,11$ use $z_{0s}$ in both blocks and the rows $01,10$ use $z_{0t}$ in both.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small

\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 27.}} The phase switch on a pair of $4\times4$ blocks, before multiplying by the Walsh signs. The other $2$ affected blocks are their transposes.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}
Both families consist of complex Hadamard matrices. For any phase choices $z,w$ we have
$$H_zH_w=H_wH_z,\qquad H'_zH'_w=H'_wH'_z$$
and there is a real orthogonal matrix $R$, independent of $z$, with $H'_z=RH_zR^t$.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Put $g_{ij}=m^{-1/2}e_i\otimes w_{i+j}$, with $e_i$ the coordinate vectors in $\mathbb C^G$. Walsh orthogonality gives an orthonormal basis and the block formula gives
$$\frac{H_z}{m}g_{ij}=z_{ij}g_{ji}$$
Thus $H_z/m$ acts by a scalar on each line $\mathbb C g_{ii}$. On each plane spanned by $g_{ij},g_{ji}$ with $i\ne j$ it acts by $z_{ij}$ times the same interchange. These actions are unitary and commute as $z$ varies.

Let $R$ replace the ordered pair $g_{0s},g_{0t}$ by its normalized sum and difference, and do the same for $g_{s0},g_{t0}$. It fixes the other basis vectors. In block $(0,s)$ the entry of $RH_zR^t$ at $(a,d)$ is
$$\frac{w_s(d)}2\left[z_{0s}(w_s(a)+w_t(a))+z_{0t}(w_s(a)-w_t(a))\right]$$
Since $w_t(a)=(-1)^{a\cdot h}w_s(a)$, the sum survives on the even rows and the difference on the odd rows. In block $(0,t)$ the difference has the opposite sign, giving the same phase choice with Walsh sign $w_t(a)w_t(d)$. Transposing gives the other $2$ blocks. Thus $H'_z=RH_zR^t$, so the switched family inherits unitarity after division by $m$ and commutation. The entry formula gives modulus one throughout.
\end{proof}

For both families take the independent phase laws of Definition~\ref{layer}, now indexed by the unordered pairs. By Proposition~\ref{entry} we may remove the signs $(-1)^{a\cdot i}$ and $(-1)^{d\cdot j}$ when computing the transfer. This leaves $(-1)^{a\cdot j+i\cdot d}$ in both formulas.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{definition}\label{chains}
With $B=\{0\}\times G$ we call
$$0<B<X,\qquad 0<\{0\}\times h^\perp<B<\langle h\rangle\times G<X$$
the ordinary and switched chains, respectively. Here $h^\perp=\{a\in G:a\cdot h=0\}$.
\end{definition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

The indices of the first chain are $m,m$, and those of the second are $m/2,2,2,m/2$. By Proposition~\ref{dimcolor} their color spaces have dimensions $2m-1$ and $m+1$, respectively.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
{\small
\begin{tabular}{|c|c|c|c|c|c|}\hline
\textcolor{glowblue}{Side $m$} & \textcolor{glowblue}{Sites $N$} & \textcolor{glowblue}{Ordinary indices} & \textcolor{glowblue}{Switched indices} & \textcolor{glowblue}{$\dim\mathcal A_{\rm ord}$} & \textcolor{glowblue}{$\dim\mathcal A_{\rm sw}$}\\
\hline
$4$ & $16$ & $4,4$ & $2,2,2,2$ & $7$ & $5$\\
$8$ & $64$ & $8,8$ & $4,2,2,4$ & $15$ & $9$\\
$16$ & $256$ & $16,16$ & $8,2,2,8$ & $31$ & $17$\\
\hline
\end{tabular}}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 5.}} The dimension counts independent values of a matrix constant on each color, including its diagonal.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\section{The layered Fourier spectrum}

Fix the chain and the independent phases of Definition~\ref{layer}. The product inside the transfer involves $4$ rows. At each level we only need to know how the corresponding cosets match.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{definition}\label{active}
For $x,c,y,d\in X$ we call a level $1\le j<b$ active if the multisets
$$\{x+K_j,d+K_j\},\qquad \{c+K_j,y+K_j\}$$
are different. We write $a$ for the last active level, with $a=0$ if there is none.
\end{definition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

The level is inactive precisely when either $x-c,y-d\in K_j$ or $x-y,c-d\in K_j$. Once a matching occurs, it persists at every larger level. Thus the active levels are exactly $1,\ldots,a$.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}\label{activekernel}
With $a$ as in Definition~\ref{active} the transition weight is
$$\mathcal T_{xc,yd}=\frac1{N|K_a|}\mathbf 1_{\{(x-c)-(y-d)\in K_a\}}$$
for both the continuous and the finite phase laws.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Expand the square in Proposition~\ref{entry} using columns $\lambda,\mu$. At an inactive level all phase factors cancel. At an active level they cancel when the restrictions of $\lambda,\mu$ agree. Otherwise at least one independent phase has exponent $\pm1$ or $\pm2$, whose average is zero since $q\ge3$. The surviving pairs are precisely those with $\lambda\mu^{-1}\in K_a^\perp$. Summing first over $\mu$ gives
$$\mathcal T_{xc,yd}=\frac1{N^2}\sum_{\chi\in K_a^\perp}\chi(x-c-y+d)$$
and character orthogonality gives the formula.
\end{proof}

To describe a single step, fix a nonzero color $D+K_{k-1}$ of level $k$ and write $x-c=D+e$. Thus $(x,e)$ runs through $X\times K_{k-1}$.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}\label{increment}
The transfer preserves the color and acts there by convolution with the law of $(s,u)$ given by
$$s\sim\operatorname{Unif}(X),\qquad u\mid s\sim\operatorname{Unif}(K_{r(s)}),\qquad r(s)=\max(0,\min(v(s),k)-1)$$
On the zero color the transfer averages all diagonal entries.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Choose $y=x+s$ and $y-d=D+e+u$ with $u\in K_{r(s)}$. Both inner differences have level $k$. For $s\ne0$, the differences $y-x=s$ and $d-c=s-u$ have the same level $v(s)$. The first matching therefore occurs at $\min(v(s),k)$, so $a=r(s)$. For $s=0$ we have $u=0$ and $a=0$.

Lemma~\ref{activekernel} assigns weight $1/(N|K_{r(s)}|)$ to each of these targets. They exhaust the row sum. If $x=c$, the $N$ targets with $y=d$ each have weight $1/N$ and again exhaust it.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small

\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 28.}} Joint step probabilities multiplied by $32$ on the chain of sizes $1,2,4,8$ in low-bit order. Blank cells are zeros.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

The $2$ coordinates now separate by Fourier transformation.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Layered transfer]\label{a}
For the layered Fourier family, $\operatorname{Fix}\mathcal T=\mathcal A$. On each nonzero color of level $k$ there is one eigenvalue $1$. For $1\le j<k$ the eigenvalue $|K_j|/N$ has multiplicity
$$\frac{N}{|K_j|}\left(\frac{|K_{k-1}|}{|K_{j-1}|}-\frac{|K_{k-1}|}{|K_j|}\right)$$
All other eigenvalues on this color vanish. The gap is
$$g=1-\frac{|K_{b-1}|}{N}\quad(b\ge2)$$
and $g=1$ for $b=1$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
By Proposition~\ref{increment}, the eigenvalue of the character $(\chi,\psi)$ of $X\times K_{k-1}$ is $E(\chi(s)\psi(u))$. For $\psi=1$ this gives $\mathbf 1_{\chi=1}$. Otherwise let $j$ be the first index with $\psi|_{K_j}\ne1$. The conditional average over $u$ is one for $r(s)<j$ and zero otherwise. Since $j<k$, the surviving $s$ are exactly those in $K_j$. Thus
$$E(\chi(s)\psi(u))=\frac1N\sum_{s\in K_j}\chi(s)=\frac{|K_j|}{N}\mathbf 1_{\chi|_{K_j}=1}$$
There are $N/|K_j|$ choices of $\chi$ trivial on $K_j$. The number of $\psi$ trivial on $K_{j-1}$ but nontrivial on $K_j$ is the difference of indices in the statement.

Including the diagonal gives one fixed vector per color. For $b\ge2$ the largest eigenvalue below one occurs at $j=b-1$, $k=b$. For $b=1$ we have the projection of Proposition~\ref{plain}.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
{\small
\begin{tabular}{|c|c|c|c|c|c|c|}\hline
\textcolor{glowblue}{Level $k$} & \textcolor{glowblue}{States} & \textcolor{glowblue}{$0$} & \textcolor{glowblue}{$1/8$} & \textcolor{glowblue}{$1/4$} & \textcolor{glowblue}{$1/2$} & \textcolor{glowblue}{$1$}\\
\hline
$0$ & $16$ & $15$ & $0$ & $0$ & $0$ & $1$\\
$1$ & $16$ & $15$ & $0$ & $0$ & $0$ & $1$\\
$2$ & $32$ & $23$ & $8$ & $0$ & $0$ & $1$\\
$3$ & $64$ & $43$ & $16$ & $4$ & $0$ & $1$\\
$4$ & $128$ & $85$ & $32$ & $8$ & $2$ & $1$\\
\hline
\end{tabular}}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 6.}} Multiplicities for the chain of sizes $1,2,4,8,16$. Each level gives one color, with the diagonal at level $0$.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

For $2$ layers the multiplicities give a short formula for all power traces.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}
For $0<K_1<X$ put $u=|K_1|$ and $v=N/u$. Then
$$Tr(\mathcal T^n)=u+v-1+(u-1)(v-1)v^{1-n}$$
for all $n\ge1$.
\end{corollary}

\begin{proof}
There are $u+v-1$ colors. Each of the $v-1$ outer colors contributes $v(u-1)$ copies of $1/v$ by Theorem~\ref{a}. Taking powers gives the formula.
\end{proof}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

This agrees with the truncated moments in \cite{formal}. The program \texttt{check\_X.py} compares the predicted eigenvalues with the full spectra on small chains.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small

\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 29.}} Power traces on $16$ sites. Interchanging $u$ and $v$ preserves the limiting trace but changes the rate of approach.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\section{Spectrum of the sparse switch}

For the Walsh matrices of Section~\ref{walshsection} we use the coordinates
$$x=(i,a),\quad c=(i+\delta,a+e),\qquad y=(l,b),\quad d=(l+\delta',b+f)$$
Thus the initial pair has coordinates $(i,a,\delta,e)$ and the target has coordinates $(l,b,\delta',f)$. All coordinates lie in $G$.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}\label{ordinary}
The ordinary transfer preserves $\delta$ and chooses $(l,b)$ uniformly. The conditional law of $f$ is
$$P(f=u\mid l,b)=\begin{cases}
\mathbf 1_{u=e} & \delta=0\text{ or }l=i\\
1/m & \delta\ne0\text{ and }l\ne i
\end{cases}$$
Its fixed space is the ordinary color space and its gap is $1-1/m$.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Summation over the inner column coordinate forces $\delta'=\delta$. After removing the row and column signs the transition weight is
$$\frac1{m^4}E\left(\left|\sum_j(-1)^{(e+f)\cdot j}z_{ij}\overline{z_{i+\delta,j}}\overline{z_{lj}}z_{l+\delta,j}\right|^2\right)$$
If $\delta=0$ or $l=i$ the phases cancel, giving $m^{-2}\mathbf 1_{e=f}$. Otherwise the monomial at $j$ uses $2$ distinct edges with exponents $\pm2$ or $4$ distinct edges with exponents $\pm1$. The edges are unordered pairs, with loops allowed. Their common vertex determines $j$. Thus different $j$ give orthogonal monomials even on the finite grids, and the weight is $m^{-3}$.

At $\delta=0$ each $e$ gives one fixed class. At $\delta\ne0$ functions independent of $e$ are averaged to constants. On functions centered in $e$ the operator acts by
$$(\mathcal T F)(i,a,\delta,e)=\frac1{m^2}\sum_b F(i,b,\delta,e)$$
which is $1/m$ times an orthogonal projection with nonzero range. This gives both assertions.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small

\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 30.}} Conditional probabilities of $f$ for the ordinary transfer at $m=4$, $i=2$, $e=1$. The row $l=i$ always retains the original label.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

We pass to the switch. Let $S=\{s,t\}$, so $S+h=S$. Only column block zero changes the dependence of a row quotient on the inner column coordinate.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}\label{cross}
A transition can only have $\delta'=\delta$ or $\delta'=\delta+h$. At $\delta=0,h$ only the first occurs. For $\delta\notin\{0,h\}$ set
$$a_\delta(i)=\mathbf 1_S(i)-\mathbf 1_S(i+\delta),\qquad u=a_\delta(i)$$
For each $l$ the probabilities, summed over $b,f$, are
$$\begin{aligned}
P(l,\delta+h)&=\frac1{2m^2}\mathbf 1_{u\ne a_{\delta+h}(l)}\\
P(l,\delta)&=\frac1m-\frac1{2m^2}\mathbf 1_{u\ne a_\delta(l)}
\end{aligned}$$
and in the first case all $m^2$ choices of $(b,f)$ are equally weighted.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Write $d_0$ for the inner column variable. In a block $j\ne0$ its only contribution to the overlap is $(-1)^{d_0\cdot(\delta+\delta')}$. At $j=0$ there is an extra phase depending on $d_0\cdot h$. Fourier summation therefore permits just the $2$ indicated differences. At $\delta=0,h$ both first indices of each pair are in $S$ or both are outside, so the extra phase is independent of parity.

At $j=0$ denote the phases of the $2$ parities by $U,V$. With $v=a_{\delta'}(l)$ their ratio is $U/V=(z_{0s}/z_{0t})^{u-v}$. Since $|u-v|\le2$, we get
$$E\left|\frac{U-V}{2}\right|^2=\frac12\mathbf 1_{u\ne v},\qquad E\left|\frac{U+V}{2}\right|^2=1-\frac12\mathbf 1_{u\ne v}$$
When $\delta'=\delta+h$ the difference is the only term. The factor $m^{-6}$ in the weight and the $m^2$ from the inner sum give $1/(2m^4)$ per target when $u\ne v$.

For $\delta'=\delta$, sum over the independent coordinates $b,b+f$. At least one of $l,l+\delta$ is nonzero, so its inner coordinate enters only through the Walsh sign. Its sum kills products of distinct column blocks. The $m-1$ blocks $j\ne0$ each contribute one after normalization, while block zero contributes the second expectation above. Multiplication by $m^{-2}$ proves the formula.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small

\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 31.}} The $2$ sides at $m=4$ and $\delta=s$. Entries are $32P(l,\delta^\prime)$, so each row sends $1/16$ of its mass across.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

Call the $2$ sets with first differences $\delta$ and $\delta+h$ the sides of this color. The slower part of the transfer only uses the side and the label $a_\delta(i)$ on it.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{definition}\label{small}
For $0\le p<1$ and $0<\eta\le1$ let
$$\pi=\left(p,\frac{1-p}{2},\frac{1-p}{2}\right)^t,\qquad L(p,\eta)=(1-\eta)\mathbf 1\pi^t+\eta\operatorname{diag}(\pi)$$
in the order $0,1,-1$. We also put
$$M(p,\eta)=\begin{pmatrix}
p&(1-\eta)(1-p)\\
(1-\eta)p&(1-\eta/2)(1-p)
\end{pmatrix}$$
and write $\rho$ for the spectral radius.
\end{definition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

On functions with equal values at $1,-1$ the action of $L$ is given by $M$. The contrast $(0,1,-1)^t$ has eigenvalue $\eta(1-p)/2$, at most the lower right entry of $M$. At $p=0$ the label zero is absent and the extra eigenvalue of $M$ is zero.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}\label{labels}
For $\delta\notin\{0,h\}$ the functions of the side and label form an invariant space. The transfer averages the side-symmetric functions to constants and acts on the side-antisymmetric functions by
$$L(p,\eta),\qquad p=1-4/m,\qquad\eta=1/m$$
with largest eigenvalue $\rho(M(p,\eta))<1$ on this latter space.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
The sets $S$ and $S+\delta$ are disjoint, each of size $2$. Thus the label has law $\pi$ on either side under uniform sampling. By Lemma~\ref{cross} the probabilities from label $u$ to label $v$ on the same and opposite sides are respectively
$$\pi_v\left(1-\frac{\eta}{2}\mathbf 1_{u\ne v}\right),\qquad \pi_v\frac{\eta}{2}\mathbf 1_{u\ne v}$$
Adding gives averaging and subtracting gives $L$. Its row sums on the occupied labels are strictly below one. Since $L$ is self-adjoint for the weights $\pi$, testing the constant vector gives
$$1-\rho(M(p,\eta))\le\eta(1-\|\pi\|_2^2)=\frac{8(m-3)}{m^3}$$
which also holds at $m=4$ after omission of the absent label.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
{\small
\begin{tabular}{|c|c|c|c|c|c|c|}\hline
& \multicolumn{3}{c|}{Same side} & \multicolumn{3}{c|}{Opposite side}\\\hline
Initial label $u$ & $v=0$ & $v=1$ & $v=-1$ & $v=0$ & $v=1$ & $v=-1$\\
\hline
$0$ & $32$ & $15$ & $15$ & $0$ & $1$ & $1$\\
$1$ & $30$ & $16$ & $15$ & $2$ & $0$ & $1$\\
$-1$ & $30$ & $15$ & $16$ & $2$ & $1$ & $0$\\
\hline
\end{tabular}}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 7.}} At $m=8$ the first $3$ weights stay on the original side, the last $3$ cross. Divide by $64$ to get probabilities.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

To compare the remaining modes we use the ordinary column blocks that are unaffected by the switch.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}\label{others}
On each pair of sides the orthogonal complement of the functions in Lemma~\ref{labels} satisfies
$$\langle(I-\mathcal T)F,F\rangle\ge\frac{(m-1)(m-3)}{m^2}\|F\|_2^2$$
The same estimate holds on the single side $\delta=h$ for functions of mean zero.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
For $\delta'=\delta\ne0$ and $l\ne i$ the transition weight is at least $(m-3)/m^4$. In fact each $j$ outside $D=\{0,s,t\}$ gives an ordinary monomial of squared norm one after the inner average. These $m-3$ monomials are orthogonal as in Proposition~\ref{ordinary}.

No such monomial can occur in an exceptional block. An edge with both ends outside $D$ cannot come from an exceptional block, since every edge there meets $D$. Otherwise all row ends are in $D$, since no row end cancels against one of opposite sign. The exceptional blocks then use only edges inside $D$, whereas the ordinary monomial uses $j\notin D$. This argument works modulo $q\ge3$ as well.

By symmetry the indicated complement is invariant. On each side $F$ has mean zero. Partition the side into the $m$ sets $V_i$ of size $m^2$ with first index $i$. In any ordering of the parts, expansion of the squares gives
$$\sum_{i<l}\sum_{x\in V_i,y\in V_l}|F(x)-F(y)|^2 =(m-1)m^2\sum_x|F(x)|^2+\sum_i\left|\sum_{x\in V_i}F(x)\right|^2$$
where $x,y$ denote pair states on this side. Apply the weight bound to this sum in the Dirichlet form of Proposition~\ref{graph} and add over the sides.
\end{proof}

There remains the case $\delta=0$. Here the switch acts on the inner difference $e$.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}\label{odd}
At $\delta=0$ each $e$ with $e\cdot h=0$ gives a separate class with uniform averaging. The labels $e$ with $e\cdot h=1$ form a single class. On this class the largest eigenvalue below one is
$$\rho(M(1-1/m,4/m))$$
with the notation of Definition~\ref{small}.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Put $z=z_{0s}/z_{0t}$. The row quotient has the extra factor $z^\alpha$ on blocks $s,t$, where
$$\alpha=\begin{cases}(-1)^{a\cdot h} & i=0,\ e\cdot h=1\\0 & \text{otherwise}\end{cases}$$
Use $\alpha'$ for the target. The normalized overlap is
$$\mathbf 1_{e=f}+\frac{w_s(e+f)+w_t(e+f)}m(z^{\alpha-\alpha'}-1)$$
For opposite parities the characters cancel. For $2$ even labels the extra term vanishes. For $2$ odd labels the squared modulus, averaged and divided by $m^2$, gives the transition weight
$$\frac1{m^2}\left[\left(1-\frac4m\mathbf 1_{\alpha\ne\alpha'}\right)\mathbf 1_{e=f} +\frac8{m^2}\mathbf 1_{\alpha\ne\alpha'}\right]$$
Indeed when $\alpha\ne\alpha'$ the phase has mean zero, and at $e=f$ both characters are one.

Equivalently, choose $(l,b)$ uniformly. If $\alpha\ne\alpha'$, replace $e$ by a uniformly chosen odd label with probability $4/m$. Otherwise retain $e$. The target exponent has distribution $\pi$ with $p'=1-1/m$, independent of the odd label. The transfer kills functions of mean zero at fixed label and exponent, and averages functions of the exponent alone to constants.

On a product $F(\alpha,e)=u(\alpha)v(e)$ with $\sum_{e\cdot h=1}v(e)=0$, the action is
$$(\mathcal T F)(\alpha,e)=v(e)\sum_{\alpha'}\pi_{\alpha'}\left(1-\frac4m\mathbf 1_{\alpha\ne\alpha'}\right)u(\alpha')$$
This gives $L(p',4/m)$ on every such contrast. Its row sums are strictly below one, proving the assertion.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.5pt]
\node[] at (1.7,0.3) {$m=4$};
\fill[glowblue] (0,0) rectangle (1.76,-0.96);
\node[text=white] at (0.88,-0.48) {$1/2$};
\fill[glowgold!75] (1.76,0) rectangle (3.52,-0.96);
\draw[white,semithick] (1.76,0) to (1.76,-0.96);
\node[] at (1.76,-1.27) {$2$ odd labels};
\node[] at (6.38,0.3) {$m=8$};
\fill[glowblue] (4.68,0) rectangle (6.88,-0.96);
\node[text=white] at (5.78,-0.48) {$5/8$};
\fill[glowgold!75] (6.88,0) rectangle (7.32,-0.96);
\draw[white,semithick] (6.88,0) to (6.88,-0.96);
\fill[glowgold!75] (7.32,0) rectangle (7.76,-0.96);
\draw[white,semithick] (7.32,0) to (7.32,-0.96);
\fill[glowgold!75] (7.76,0) rectangle (8.2,-0.96);
\draw[white,semithick] (7.76,0) to (7.76,-0.96);
\node[] at (6.44,-1.27) {$4$ odd labels};
\node[] at (11.06,0.3) {$m=16$};
\fill[glowblue] (9.36,0) rectangle (12.11,-0.96);
\node[text=white] at (10.735,-0.48) {$25/32$};
\fill[glowgold!75] (12.11,0) rectangle (12.22,-0.96);
\draw[white,semithick] (12.11,0) to (12.11,-0.96);
\fill[glowgold!75] (12.22,0) rectangle (12.33,-0.96);
\draw[white,semithick] (12.22,0) to (12.22,-0.96);
\fill[glowgold!75] (12.33,0) rectangle (12.44,-0.96);
\draw[white,semithick] (12.33,0) to (12.33,-0.96);
\fill[glowgold!75] (12.44,0) rectangle (12.55,-0.96);
\draw[white,semithick] (12.44,0) to (12.44,-0.96);
\fill[glowgold!75] (12.55,0) rectangle (12.66,-0.96);
\draw[white,semithick] (12.55,0) to (12.55,-0.96);
\fill[glowgold!75] (12.66,0) rectangle (12.77,-0.96);
\draw[white,semithick] (12.66,0) to (12.66,-0.96);
\fill[glowgold!75] (12.77,0) rectangle (12.88,-0.96);
\draw[white,semithick] (12.77,0) to (12.77,-0.96);
\node[] at (11.12,-1.27) {$8$ odd labels};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 32.}} Transition from an odd $e$ at $\delta=0$, given $\alpha\ne\alpha^\prime$. The blue segment gives the probability of retaining $e$. Each gold segment represents one alternative.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

We can now compare the contributions from all first differences.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Cost of a sparse switch]\label{b}
The ordinary and switched transfers have fixed spaces $\mathcal A$ for the respective chains of Definition~\ref{chains}. Their gaps are
$$g_{\rm ord}=1-\frac1m,\qquad g_{\rm sw}=1-\rho(M(1-4/m,1/m))\sim\frac8{m^2}$$
whereas the layered Fourier transfer on the switched chain has gap $1-2/m$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
The ordinary assertion is Proposition~\ref{ordinary}. At $\delta\ne0$ Lemmas~\ref{labels} and~\ref{others} leave just the constants on each color. Since $m(m-1)>8$, the gap in Lemma~\ref{others} is strictly larger than the upper bound in Lemma~\ref{labels}. At $\delta=0$ Lemma~\ref{odd} gives precisely the remaining colors of the switched chain.

Write $\theta=4/m$, $\eta=1/m$ and $M=M(1-\theta,\eta)$ for the matrix of Lemma~\ref{labels}. Directly,
$$Tr(M)=1-\frac{\theta\eta}{2},\qquad \det(M)=\theta\eta(1-\theta)\left(\frac32-\eta\right)$$
The matrix of Lemma~\ref{odd} interchanges $\theta$ and $\eta$. This keeps the trace and increases the determinant by $\theta\eta(\theta-\eta)/2>0$. Hence its larger eigenvalue is smaller, and the switched gap is $1-\rho(M)$.

Finally we have
$$\det(I-M)=\theta\eta\left[\frac12+(1-\theta)\left(\frac32-\eta\right)\right]\sim\frac8{m^2}$$
Since the smaller eigenvalue tends to zero, the gap has the same asymptotic. For the layered family the penultimate subgroup has size $2m$, so Theorem~\ref{a} gives $1-2/m$.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.5pt]
\draw[black!25,thin] (0,0.54) to (8.73,0.54);
\node[left] at (-0.075,0.54) {$2$};
\draw[black!25,thin] (0,1.08) to (8.73,1.08);
\node[left] at (-0.075,1.08) {$4$};
\draw[black!25,thin] (0,1.62) to (8.73,1.62);
\node[left] at (-0.075,1.62) {$6$};
\draw[black!25,thin] (0,2.16) to (8.73,2.16);
\node[left] at (-0.075,2.16) {$8$};
\draw[black!45] (0,0) to (8.73,0);
\node[left] at (-0.075,0) {$0$};
\node[] at (0,-0.27) {$4$};
\node[] at (1.22,-0.27) {$8$};
\node[] at (2.44,-0.27) {$16$};
\node[] at (3.66,-0.27) {$32$};
\node[] at (4.88,-0.27) {$64$};
\node[] at (6.1,-0.27) {$128$};
\node[] at (7.32,-0.27) {$256$};
\node[] at (8.54,-0.27) {$512$};
\draw[glowgold,thick,dashed] (0,2.16) to (8.73,2.16);
\draw[glowblue,line width=.95pt] plot coordinates {(0,0.54) (1.22,1.3452) (2.44,1.7343) (3.66,1.9378) (4.88,2.0457) (6.1,2.1019) (7.32,2.1307) (8.54,2.1453)};
\fill[glowblue] (0,0.54) circle[radius=0.055cm];
\fill[glowblue] (1.22,1.3452) circle[radius=0.055cm];
\fill[glowblue] (2.44,1.7343) circle[radius=0.055cm];
\fill[glowblue] (3.66,1.9378) circle[radius=0.055cm];
\fill[glowblue] (4.88,2.0457) circle[radius=0.055cm];
\fill[glowblue] (6.1,2.1019) circle[radius=0.055cm];
\fill[glowblue] (7.32,2.1307) circle[radius=0.055cm];
\fill[glowblue] (8.54,2.1453) circle[radius=0.055cm];
\node[] at (9.25,-0.27) {$m$};
\node[right,text=glowgold!80!black] at (9.12,2.16) {Limit $8$};
\node[right,text=glowblue] at (9.12,1.34) {$m^2g_{\rm sw}$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 33.}} The switched gap multiplied by the number of sites. Each step to the right doubles $m$ and quadruples $N$.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

The fixed spaces agree with the calculation in \cite{CommNine}. To see what the power traces detect beyond this common limit, let $\mathcal T_{\rm sw}$ and $\mathcal T_{\rm lay}$ denote the switched and layered transfers on the switched chain.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}
For $U=\mathcal T_{\rm sw}$ or $\mathcal T_{\rm lay}$ put $a_n(U)=Tr(U^n)-(m+1)$. Then
$$\lim_{n\to\infty}a_n(\mathcal T_{\rm sw})^{1/n}=\rho(M(1-4/m,1/m))>\frac2m=\lim_{n\to\infty}a_n(\mathcal T_{\rm lay})^{1/n}$$
In particular $Tr(\mathcal T_{\rm sw}^n)>Tr(\mathcal T_{\rm lay}^n)$ for all sufficiently large $n$.
\end{corollary}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Both fixed spaces have dimension $m+1$. The remaining eigenvalues lie in $[0,1)$, so $a_n(U)^{1/n}$ tends to their maximum. Theorem~\ref{b} gives the limits. By Lemma~\ref{labels} the first is at least $1-8(m-3)/m^3$, which exceeds $2/m$ for $m\ge4$.
\end{proof}

On $16$ sites we can describe all the colors using just the bits of a lag.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}
At $m=4$ the ordinary and switched fixed spaces have dimensions $7$ and $5$. In suitable binary coordinates the nonzero switched colors are
$$\{2\},\qquad\{1,3\},\qquad\{4,5,6,7\},\qquad\{8,\ldots,15\}$$
The switched and layered transfers on this chain have gaps $1/8$ and $1/2$, respectively.
\end{corollary}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
The dimensions follow from the chain indices. Choose the low bits so that $2$ spans $h^\perp$ and the high bits so that $4$ spans $\langle h\rangle$. Each subgroup has index $2$ in the next, so the successive differences are the displayed cosets. At $p=0$, $\eta=1/4$ the eigenvalues of $M$ are $0,7/8$. Theorem~\ref{b} gives the gaps.
\end{proof}

The program \texttt{check\_X.py} constructs both transfers at $m=4$. In the table, $m$ is the side of the Walsh square. The gaps from Theorem~\ref{b} are given here with the third column rounded to $6$ decimal places.
\begin{center}
\setlength{\extrarowheight}{2pt}
\begin{tabular}{|c|c|c|c|}\hline
Side $m$ & Sites $N$ & Switched gap & Layered gap\\
\hline
$4$ & $16$ & $0.125000$ & $1/2$\\
$8$ & $64$ & $0.077846$ & $3/4$\\
$16$ & $256$ & $0.025092$ & $7/8$\\
\hline
\end{tabular}
\end{center}

These $2$ gaps approach opposite limits. The layered matrices need not commute. Here each step is a diagonal reconstruction, so the gaps measure convergence in the number of reconstructions.

One can see the difference with ordinary Ising pairs. Number the sites by $4$ bits, with addition given by bitwise addition modulo $2$. Put
$$U=\{8,9,10,11\},\qquad V=\{12,13,14,15\}$$
Choose $d$ uniformly from $U$ and join each site $x$ to $x+d$. This gives $8$ disjoint pairs. Sample the pairs independently, using on each pair the zero-field Ising law with energy $-J\sigma_x\sigma_{x+d}$, where $\beta J>0$. Write $C_U$ for the resulting covariance after averaging over $d$, and define $C_V$ in the same way.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[A pair of spin ensembles]
The difference $D=C_U-C_V$ realizes both slowest rates. For all integers $k\ge0$ we have
$$\mathcal T_{\rm sw}^k(D)=(7/8)^kD,\qquad \mathcal T_{\rm lay}^k(D)=(1/2)^kD$$
for the switched and layered transfers on the same chain of $16$ sites.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
A pair has mean product $r=\tanh(\beta J)$ and both single-spin means vanish. Thus
$$(C_U)_{xc}=\mathbf 1_{x=c}+\frac r4\mathbf 1_{x+c\in U}$$
and similarly for $V$. On the outer color $D$ takes the opposite values $r/4,-r/4$ on the $2$ sides and vanishes elsewhere. In Lemma~\ref{labels} the label zero is absent and the other labels have probabilities $1/2,1/2$. The side contrast, constant on the labels, therefore has eigenvalue $1-\eta/2=7/8$.

In the lag coordinates of Proposition~\ref{increment}, the sign distinguishing the sides is a character of the penultimate subgroup, trivial on its subgroup of order $4$. In the convolution of Theorem~\ref{a} the change of lag stays in this latter subgroup when the first increment lies in the penultimate subgroup. Otherwise the change is uniform on the penultimate subgroup and the character averages to zero. The first event has probability $1/2$. Taking powers gives the formulas.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small

\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 34.}} The $16$ spins are numbered from $0$ to $15$. Dark squares have value one, colored squares $r/4$ and white squares zero. The points give the remaining fraction of the difference after $k$ mean reconstructions, with the same initial pair of spin ensembles in both cases.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

For instance, after $6$ steps more than $4/9$ of the original contrast remains in the switched case and only $1/64$ remains in the layered case. The step here is an operation on the measured covariance. The spins themselves need not evolve during these steps.

\section{Residuals and finite sampling}

A matrix in the fixed space is recovered from one quotient basis. For a general matrix we can ask how the error of this reconstruction compares with the distance to the fixed space.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{definition}
For a matrix $A$ and a setting $(H,\mu)$ put
$$r_{H,\mu}(A)=\|A-\mathcal D_{H,\mu}A\|_F,\qquad d(A)=\|A-\Pi A\|_F$$
where $\|\cdot\|_F$ is the Hilbert-Schmidt norm.
\end{definition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

The residual depends on the chosen setting. The distance $d(A)$ depends on the whole support of the law.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}
For any ensemble we have
$$g\,d(A)^2\le E(r_{H,\mu}(A)^2)\le d(A)^2,\qquad \|\mathcal T^n-\Pi\|_{2\to2}=(1-g)^n$$
for $n\ge1$. The lower constant $g$ is sharp.
\end{proposition}

\begin{proof}
By Proposition~\ref{graph} the expectation is the quadratic form of $I-\mathcal T$. On the orthogonal complement of the fixed space, $\mathcal T$ is positive with largest eigenvalue $1-g$. An eigenvector for this eigenvalue gives equality on the left. The norm formula follows by taking powers.
\end{proof}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

For a finite sample we want a bound valid for all input matrices, even if some settings are removed.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}
Take $L$ independent settings and let $r_j$ be the corresponding residuals. With probability at least $1-N^2e^{-Lg/8}$ we have
$$\sum_{j\notin S}r_j(A)^2\ge\left(\frac{Lg}{2}-\#S\right)d(A)^2$$
simultaneously for all $A$ and all $S\subset\{1,\ldots,L\}$.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Restrict $I-\mathcal D_j$ to the orthogonal complement of the fixed space. The restrictions $X_j$ are independent positive contractions and $\sum_j E(X_j)\ge LgI$. The lower-tail inequality of Tropp \cite{Tropp} in dimension $d$ gives
$$P\left(\lambda_{\min}\left(\sum_j X_j\right)\le Lg/2\right)\le d e^{-Lg/8}$$
Here $d\le N^2$. Deleting the summands in $S$ costs at most $(\#S)I$. Evaluate the remaining quadratic form on $A-\Pi A$ to conclude.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
{\small
\begin{tabular}{|l|c|c|c|c|}\hline
\textcolor{glowblue}{Family on $16$ sites} & \textcolor{glowblue}{Gap $g$} & \textcolor{glowblue}{Settings $L$} & \textcolor{glowblue}{$Lg/2$} & \textcolor{glowblue}{Losses allowed}\\\hline
Switched & $1/8$ & $650$ & $40.625$ & $40$\\\hline
Layered & $1/2$ & $163$ & $40.75$ & $40$\\\hline
\end{tabular}}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 8.}} The least $L$ giving $16^2e^{-Lg/8}\le 0.01$ on the switched chain and the largest number of lost settings leaving a positive lower bound.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

Computing a residual requires more information than the intensities alone.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}\label{blind}
For a self-adjoint matrix $A$ we have
$$r_{H,\mu}(A)^2=\|A\|_F^2-\sum_\lambda |q_{\lambda\mu}^*Aq_{\lambda\mu}|^2$$
No collection of these settings distinguishes all positive definite matrices of a given positive trace.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
The formula is Pythagoras in the orthonormal system of Definition~\ref{anchor}. For a traceless real diagonal matrix $D$ flatness gives
$$q_{\lambda\mu}^*Dq_{\lambda\mu}=\frac1N Tr(D)=0$$
Thus $aI$ and $aI+D$ have the same intensities for $0<\|D\|<a$ and are both positive definite.
\end{proof}

For real spins there is a direct way to obtain the missing norm. Prepare $2$ independent copies $\sigma,\sigma'$ of the same spin system and write $C=E(\sigma\sigma^t)$. By independence
$$E((\sigma^t\sigma')^2)=\sum_{x,c}E(\sigma_x\sigma_c)^2=\|C\|_F^2$$
while $E(|q^*\sigma|^2|q^*\sigma'|^2)=(q^*Cq)^2$. Subtract the sum of these last products over the measured basis from the squared overlap and average. Proposition~\ref{blind} gives exactly the squared residual. This requires access to the overlap between the copies in addition to the intensities.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize]
\path[fill=glowgold!15] (1.6,-0.37) rectangle (2.4,1.08);
\path[fill=glowgold!15] (5.6,-0.37) rectangle (6.4,1.08);
\node[black] at (-0.83,0.72) {$\sigma$};
\draw[black!55] (-0.2,0.72) to (7.2,0.72);
\fill[glowblue] (0,0.72) circle[radius=0.249cm];
\node[white,font=\small] at (0,0.72) {$+$};
\fill[glowblue] (1,0.72) circle[radius=0.249cm];
\node[white,font=\small] at (1,0.72) {$+$};
\fill[glowgold!90!black] (2,0.72) circle[radius=0.249cm];
\node[white,font=\small] at (2,0.72) {$-$};
\fill[glowblue] (3,0.72) circle[radius=0.249cm];
\node[white,font=\small] at (3,0.72) {$+$};
\fill[glowgold!90!black] (4,0.72) circle[radius=0.249cm];
\node[white,font=\small] at (4,0.72) {$-$};
\fill[glowblue] (5,0.72) circle[radius=0.249cm];
\node[white,font=\small] at (5,0.72) {$+$};
\fill[glowgold!90!black] (6,0.72) circle[radius=0.249cm];
\node[white,font=\small] at (6,0.72) {$-$};
\fill[glowgold!90!black] (7,0.72) circle[radius=0.249cm];
\node[white,font=\small] at (7,0.72) {$-$};
\node[black] at (-0.83,0) {$\sigma'$};
\draw[black!55] (-0.2,0) to (7.2,0);
\fill[glowblue] (0,0) circle[radius=0.249cm];
\node[white,font=\small] at (0,0) {$+$};
\fill[glowblue] (1,0) circle[radius=0.249cm];
\node[white,font=\small] at (1,0) {$+$};
\fill[glowblue] (2,0) circle[radius=0.249cm];
\node[white,font=\small] at (2,0) {$+$};
\fill[glowblue] (3,0) circle[radius=0.249cm];
\node[white,font=\small] at (3,0) {$+$};
\fill[glowgold!90!black] (4,0) circle[radius=0.249cm];
\node[white,font=\small] at (4,0) {$-$};
\fill[glowblue] (5,0) circle[radius=0.249cm];
\node[white,font=\small] at (5,0) {$+$};
\fill[glowblue] (6,0) circle[radius=0.249cm];
\node[white,font=\small] at (6,0) {$+$};
\fill[glowgold!90!black] (7,0) circle[radius=0.249cm];
\node[white,font=\small] at (7,0) {$-$};
\node[black] at (10.3,0.72) {$\sigma^t\sigma'=6-2=4$};
\node[glowblue] at (10.3,0) {$(\sigma^t\sigma')^2=16$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 35.}} $2$ independent spin samples on $8$ sites, with the $2$ disagreements shaded. Averaging the squared overlap gives $\|C\|_F^2$.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

An independent norm estimate also makes the residual accessible. A known diagonal or additional exchange symmetry can restrict the ambiguity. Commutation of the Hadamard matrices alone leaves the example in Proposition~\ref{blind} unchanged.

\section{The local Yang-Baxter problem}\label{localbraid}

Put $n=N$, $V=\mathbb C^n$ and identify $E_{xc}$ with $e_x\otimes e_c$. We write $T$ for $\mathcal T$ in these coordinates. To test a local equation we need the action of $T$ on the $2$ tensor factors separately.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}\label{tensor}
With the column projections of Definition~\ref{anchor} we have
$$T=\frac1n E\left(\sum_{\lambda,\mu}Q_{\lambda\mu}\otimes\overline{Q_{\lambda\mu}}\right)$$
where the expectation is over the Hadamard matrix alone.
\end{proposition}

\begin{proof}
The matrix $Q_{\lambda\mu}$ corresponds to $q_{\lambda\mu}\otimes\bar q_{\lambda\mu}$. The projection onto this vector is $Q_{\lambda\mu}\otimes\bar Q_{\lambda\mu}$. Sum over $\lambda$ and apply Proposition~\ref{mean}.
\end{proof}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

We now allow an arbitrary $T\in\operatorname{End}(V\otimes V)$. For any such matrix write $T_{12}=T\otimes I$ and $T_{23}=I\otimes T$.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{definition}
A regular additive solution is a $C^3$ function $R$ near $0$ with values in $\operatorname{End}(V\otimes V)$, with $R(0)=I$ and
$$R_{12}(u)R_{23}(u+v)R_{12}(v)=R_{23}(v)R_{12}(u+v)R_{23}(u)$$
for sufficiently small real $u,v$. Its local derivative is $T=R'(0)$.
\end{definition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize]
\draw[black!35] (-0.24,1.6) to (5.7,1.6);
\node[black] at (-0.55,1.6) {$1$};
\draw[black!35] (-0.24,0.8) to (5.7,0.8);
\node[black] at (-0.55,0.8) {$2$};
\draw[black!35] (-0.24,0) to (5.7,0);
\node[black] at (-0.55,0) {$3$};
\path[fill=glowblue!11,draw=glowblue,rounded corners=3pt] (-0.25,0.59) rectangle (1.57,1.81);
\node[glowblue!87!black] at (0.66,1.2) {$R_{12}(v)$};
\path[fill=glowgold!11,draw=glowgold,rounded corners=3pt] (1.76,-0.21) rectangle (3.58,1.01);
\node[glowgold!87!black] at (2.67,0.4) {$R_{23}(u+v)$};
\path[fill=glowblue!11,draw=glowblue,rounded corners=3pt] (3.77,0.59) rectangle (5.59,1.81);
\node[glowblue!87!black] at (4.68,1.2) {$R_{12}(u)$};
\draw[black!35] (7.41,1.6) to (13.35,1.6);
\node[black] at (7.1,1.6) {$1$};
\draw[black!35] (7.41,0.8) to (13.35,0.8);
\node[black] at (7.1,0.8) {$2$};
\draw[black!35] (7.41,0) to (13.35,0);
\node[black] at (7.1,0) {$3$};
\path[fill=glowgold!11,draw=glowgold,rounded corners=3pt] (7.4,-0.21) rectangle (9.22,1.01);
\node[glowgold!87!black] at (8.31,0.4) {$R_{23}(u)$};
\path[fill=glowblue!11,draw=glowblue,rounded corners=3pt] (9.41,0.59) rectangle (11.23,1.81);
\node[glowblue!87!black] at (10.32,1.2) {$R_{12}(u+v)$};
\path[fill=glowgold!11,draw=glowgold,rounded corners=3pt] (11.42,-0.21) rectangle (13.24,1.01);
\node[glowgold!87!black] at (12.33,0.4) {$R_{23}(v)$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 36.}} The $2$ products in order of application, read from left to right. Each step uses the middle spin and one neighbor.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

For a prescribed derivative $T$ we put
$$A=T_{12},\qquad B=T_{23},\qquad D=[A+B,[A,B]]$$
and ask what the equation forces on these matrices. Its quadratic term allows a scalar normalization.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}\label{normal}
Multiplying a regular additive solution by a scalar function with value $1$ and derivative $0$ at the origin, we can arrange that
$$R(u)=I+uT+\frac{u^2}{2}T^2+u^3M+o(u^3)$$
for some $2$-site matrix $M$.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Let $L$ be the original quadratic coefficient. Set $v=-u$ and compare the terms of order $2$. This gives $Z_{12}=Z_{23}$ for $Z=2L-T^2$. Taking normalized partial traces over the outer sites yields $Z=U\otimes I=I\otimes W$ for suitable $U,W$. Hence $Z=cI$. Multiplication by $1-cu^2/2$ gives the desired coefficient and introduces the same scalar factor on both sides.
\end{proof}

At order $3$ the unknown coefficient can enter only through a difference of adjacent copies.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}\label{cubicnecessary}
For a regular additive solution in the normalization of Lemma~\ref{normal} we have
$$D=K_{23}-K_{12},\qquad K=6M-T^3$$
which is the Reshetikhin condition in the normalization of Bibikov \cite{Bib}.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Subtract the right side of the equation from the left and collect $u^2v$. The cubic terms give $3(M_{23}-M_{12})$, the products involving the quadratic coefficient give
$$\frac12(A^3-B^3+AB^2+B^2A-A^2B-BA^2)$$
and the $3$ linear factors give $ABA-BAB$. Doubling the sum and expanding the commutators gives $K_{23}-K_{12}-D=0$.
\end{proof}

The constant quotient in every basis singles out a line in $V$. We isolate the property of this line used in the cubic identity.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{definition}
For a self-adjoint $T$ we call a unit vector $e$ distinguished if
$$T(e\otimes e)=\tau(e\otimes e),\qquad T(e\otimes e^\perp)=T(e^\perp\otimes e)=0$$
for some $\tau\in\mathbb R$.
\end{definition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

Equivalently, writing $P=ee^*$ and $Q=I-P$, we have
$$T=\tau P\otimes P+(Q\otimes Q)T(Q\otimes Q)$$
Indeed the remaining sector $e^\perp\otimes e^\perp$ is invariant by self-adjointness.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}\label{compress}
For $T$ with a distinguished vector and every $2$-site matrix $K$, put $\varepsilon=\|D-K_{23}+K_{12}\|$. Then
$$\inf_{c\in\mathbb C}\|K-cI\|\le2\varepsilon$$
in operator norm.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
The splitting $V=\mathbb Ce\oplus e^\perp$ gives $8$ invariant tensor sectors for $A,B$. On each sector with at least one factor $\mathbb Ce$ at least one of $A,B$ is scalar, so $D$ vanishes there.

Let $Jx=e\otimes x$ and $L=J^*KJ$. Compress the error to the first site $e$, then compress the resulting difference once more. We get
$$\|K-L\otimes I\|\le\varepsilon,\qquad \|L-(e^*Le)I\|\le\varepsilon$$
and the triangle inequality gives the result with $c=e^*Le$.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize]
\fill[black!22] (0,0.2) circle[radius=0.163cm];
\fill[black!22] (0.415,0.2) circle[radius=0.163cm];
\fill[black!22] (0.83,0.2) circle[radius=0.163cm];
\node[black!70] at (0.415,-0.4) {$0$};
\fill[black!22] (1.72,0.2) circle[radius=0.163cm];
\fill[black!22] (2.135,0.2) circle[radius=0.163cm];
\fill[glowblue] (2.55,0.2) circle[radius=0.163cm];
\node[black!70] at (2.135,-0.4) {$0$};
\fill[black!22] (3.44,0.2) circle[radius=0.163cm];
\fill[glowblue] (3.855,0.2) circle[radius=0.163cm];
\fill[black!22] (4.27,0.2) circle[radius=0.163cm];
\node[black!70] at (3.855,-0.4) {$0$};
\fill[black!22] (5.16,0.2) circle[radius=0.163cm];
\fill[glowblue] (5.575,0.2) circle[radius=0.163cm];
\fill[glowblue] (5.99,0.2) circle[radius=0.163cm];
\node[black!70] at (5.575,-0.4) {$0$};
\fill[glowblue] (6.88,0.2) circle[radius=0.163cm];
\fill[black!22] (7.295,0.2) circle[radius=0.163cm];
\fill[black!22] (7.71,0.2) circle[radius=0.163cm];
\node[black!70] at (7.295,-0.4) {$0$};
\fill[glowblue] (8.6,0.2) circle[radius=0.163cm];
\fill[black!22] (9.015,0.2) circle[radius=0.163cm];
\fill[glowblue] (9.43,0.2) circle[radius=0.163cm];
\node[black!70] at (9.015,-0.4) {$0$};
\fill[glowblue] (10.32,0.2) circle[radius=0.163cm];
\fill[glowblue] (10.735,0.2) circle[radius=0.163cm];
\fill[black!22] (11.15,0.2) circle[radius=0.163cm];
\node[black!70] at (10.735,-0.4) {$0$};
\fill[glowblue] (12.04,0.2) circle[radius=0.163cm];
\fill[glowblue] (12.455,0.2) circle[radius=0.163cm];
\fill[glowblue] (12.87,0.2) circle[radius=0.163cm];
\node[glowgold] at (12.455,-0.4) {$D$};
\draw[glowgold,rounded corners=3pt,line width=.9pt] (11.79,-.67) rectangle (13.12,.50);
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 37.}} The $8$ sectors of $3$ sites. Gray denotes $\mathbb Ce$ and blue $e^\perp$. Only the last sector can contribute to $D$.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

The estimate forces the cubic obstruction to vanish whenever it is a difference of adjacent copies.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Obstruction with a distinguished vector]\label{B}
Let $T$ be self-adjoint with a distinguished vector. In operator norm and unnormalized Schatten norms we have
$$\|D\|\le5\inf_K\|D-(K_{23}-K_{12})\|,\qquad \|[A,B]\|_2^2\le\|A\|_1\|D\|$$
The following conditions are equivalent.
\begin{enumerate}[itemsep=1pt,parsep=0pt]
\item There is a regular additive solution with $R'(0)=T$.
\item $D=K_{23}-K_{12}$ for some $K$.
\item $[A,B]=0$.
\end{enumerate}
In this case one can take $R(u)=\exp(uT)$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
With $\varepsilon$ as in Lemma~\ref{compress}, subtracting the same scalar from the $2$ copies gives $\|K_{23}-K_{12}\|\le4\varepsilon$. Adding the error gives the first estimate. For the second, cyclicity and skew-adjointness give
$$Tr(AD)=Tr([A,A+B][A,B])=-\|[A,B]\|_2^2$$
so trace duality applies. Lemma~\ref{cubicnecessary} gives $(1)\Rightarrow(2)$ and the estimates give $(2)\Rightarrow(3)$. If $A,B$ commute, both sides of the equation for the exponential reduce to $\exp((u+v)(A+B))$.
\end{proof}

The equivalence of $(1)$ and $(2)$ in Theorem~\ref{B} holds for any self-adjoint $T$. Indeed, Sanatani, Shiraishi and Ishii \cite{SSI} prove sufficiency of the Reshetikhin condition when the periodic chain Hamiltonian $\sum_{i=1}^L T_{i,i+1}$ is diagonalizable for all sufficiently large $L$, with site labels taken modulo $L$. This holds here by self-adjointness. In braided form their solution starts with $I+uT$. For an iterative reconstruction of the $R$-matrix from the successive constraints, starting with the Reshetikhin condition, see Zhang \cite{Zha}. The distinguished vector allows us to deduce $(3)$ directly from $(2)$, with the estimates above.

The distinguished vector required for a quotient transfer is independent of the phases.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}\label{constantline}
For every quotient transfer the vector $e=n^{-1/2}\mathbf 1$ is distinguished with $\tau=1$. Hence a regular additive solution with derivative $T$ exists exactly when $[A,B]=0$.
\end{corollary}

\begin{proof}
For each $\mu$ the vector $q_{\mu\mu}$ equals $e$ and the other quotients are orthogonal to $e$. In Proposition~\ref{tensor} the $n$ equal-column terms give $P\otimes P$ after division by $n$. All other terms act on $e^\perp\otimes e^\perp$. Apply Theorem~\ref{B}.
\end{proof}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

We can now ask a dynamical question. Use the same matrix $T$ as the interaction on each bond of a quantum spin chain. This is a second spin system. Its local space is $\mathbb C^n$ and its coupling is the transfer obtained from the crossed wires. In the units $\hbar=1$ the Heisenberg equation is $\dot X=\mathrm i[\mathcal H,X]$.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{definition}
On a ring of $L\ge5$ sites, with indices modulo $L$, put
$$h_i=T_{i,i+1},\qquad \mathcal H_L=\sum_i h_i,\qquad j_i=\mathrm i[h_i,h_{i+1}],\qquad J_L=\sum_i j_i$$
We call $j_i$ the energy current from bond $i$ to bond $i+1$ and $J_L$ the total energy current.
\end{definition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

Indeed, only the neighboring terms contribute to the derivative of a bond energy, giving $\dot h_i=j_{i-1}-j_i$. The conservation of the total current is a familiar question for quantum chains, as in the work of Zotos, Naef and Prelov\v{s}ek \cite{ZNP}. Sanatani, Shiraishi and Ishii \cite{SSI} identify the Reshetikhin condition with conservation of this sum and propose the current as a test of integrability. For translation invariant nearest-neighbor chains, Hokkyo \cite{Hok} shows how conservation of the sum of these $3$-site commutators implies mutual commutation of the higher charges generated by the boost.

The sum could in principle be conserved with nonzero local currents. For quotient transfers the constant vector rules this out. In fact, a single ring suffices and the norm of the time derivative admits a lower bound growing linearly with the number of disjoint groups of $4$ sites.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize]
\draw[glowblue!35,line width=2.4pt] (0,0) to (2.4,0);
\draw[glowblue,line width=2.4pt] (2.4,0) to (4.8,0);
\node[glowblue] at (3.6,-0.5) {$h_{i-1}$};
\draw[glowgold,line width=2.4pt] (4.8,0) to (7.2,0);
\node[glowgold] at (6,-0.5) {$h_i$};
\draw[glowblue,line width=2.4pt] (7.2,0) to (9.6,0);
\node[glowblue] at (8.4,-0.5) {$h_{i+1}$};
\draw[glowblue!35,line width=2.4pt] (9.6,0) to (12,0);
\fill[glowblue] (0,0) circle[radius=0.17cm];
\fill[white] (0,0) circle[radius=0.084cm];
\fill[glowblue] (2.4,0) circle[radius=0.17cm];
\fill[white] (2.4,0) circle[radius=0.084cm];
\fill[glowblue] (4.8,0) circle[radius=0.17cm];
\fill[white] (4.8,0) circle[radius=0.084cm];
\fill[glowblue] (7.2,0) circle[radius=0.17cm];
\fill[white] (7.2,0) circle[radius=0.084cm];
\fill[glowblue] (9.6,0) circle[radius=0.17cm];
\fill[white] (9.6,0) circle[radius=0.084cm];
\fill[glowblue] (12,0) circle[radius=0.17cm];
\fill[white] (12,0) circle[radius=0.084cm];
\draw[sea,->,line width=1.1pt] (3.8000,0.2100) to[bend left=27] (5.8000,0.2100);
\node[sea!80!black] at (4.8,0.89) {$j_{i-1}$};
\draw[sea,->,line width=1.1pt] (6.2000,0.2100) to[bend left=27] (8.2000,0.2100);
\node[sea!80!black] at (7.2,0.89) {$j_i$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 38.}} Local energy balance on part of the ring. The gain on the gold bond is $j_{i-1}-j_i$. Each current acts on $3$ sites.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Energy current]\label{ring}
For a quotient transfer put $A=T_{12}$, $B=T_{23}$, $D=[A+B,[A,B]]$ on $3$ sites. Then
$$\left\|\frac{dJ_L}{dt}\right\|\ge [L/4]\,\|D\|$$
in operator norm. Conservation of $J_L$ on a single ring of length $L\ge5$ is equivalent to the vanishing of every local current and to the existence of a regular additive solution with derivative $T$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Expand $\mathrm i[\mathcal H_L,J_L]$. The terms involving $4$ consecutive sites cancel in pairs since
$$[h_{i-1},[h_i,h_{i+1}]]+[h_{i+1},[h_{i-1},h_i]]=0$$
by the Jacobi identity and commutation on disjoint bonds. The remaining terms give
$$\frac{dJ_L}{dt}=-\sum_i D_{i,i+1,i+2}$$
at time zero, with the time evolution of this identity at all other times.

Take $e=n^{-1/2}\mathbf 1$. By Corollary~\ref{constantline} and the splitting in the proof of Lemma~\ref{compress}, $D$ vanishes on a triple having $e$ in any one position. Choose a unit eigenvector of the self-adjoint matrix $D$ for an eigenvalue of absolute value $\|D\|$. Place $[L/4]$ copies on disjoint triples, each followed by one copy of $e$, and fill any remaining sites with $e$. On this product vector the only possible contributions are the chosen triples. They give the same eigenvalue with the same sign, proving the bound by unitary invariance.

Conservation now implies $D=0$, so $[A,B]=0$ by Theorem~\ref{B}. Conversely, commutation makes each current vanish. Corollary~\ref{constantline} gives the last equivalence.
\end{proof}

Thus the cubic obstruction has a direct meaning as the local contribution to the rate of change of the total energy current. This is a finite ring statement. It requires no assumption about transport in the thermodynamic limit.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small

\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 39.}} Blue triples carry copies of an extremal eigenvector of $D$. Gold sites in state $e$ isolate them. The lower bound grows by $\|D\|$ every $4$ sites.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\section{The common Fourier criterion}\label{fouriercrit}

There is a second way for $T$ to enter a braid equation. We can use $T$ itself in place of each factor, without a parameter.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{definition}
A $2$-site matrix $T$ satisfies the constant braid equation if
$$T_{12}T_{23}T_{12}=T_{23}T_{12}T_{23}$$
on $V^{\otimes3}$.
\end{definition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

In terms of $A,B$ this is $ABA=BAB$. Positivity gives a direct restriction on this identity.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}\label{braidlemma}
If positive semidefinite matrices $A,B$ satisfy $ABA=BAB$, then $AB=BA$. Conversely, commuting projections satisfy the braid identity.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Suppose $A,B$ are positive semidefinite and $C=ABA=BAB$. The identities $CA=BC$ and $CB=AC$ imply $C^2$ commutes with both. Since $C\ge0$, it is the positive square root of $C^2$, hence also commutes with both.

The range and kernel of $C$ therefore reduce $A,B$. Since $AC=BC$, we have $A=B$ on the range. On the kernel we have
$$\|B^{1/2}Ax\|^2=\langle Cx,x\rangle=0$$
so $BA$ vanishes there, and by adjunction so does $AB$. This proves commutation. Conversely, for commuting projections $ABA=AB=BAB$.
\end{proof}

For commuting matrices the constant equation is equivalent to $AB(A-B)=0$. This last condition is automatic for projections, but it does not follow from commutation alone.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}\label{distinction}
Let $P$ be a nonzero proper orthogonal projection on $V$. Then $T=I+P\otimes I$ is a local derivative of a regular additive solution and fails the constant braid equation.
\end{proposition}

\begin{proof}
The copies $A,B$ act on different sites and commute, so $R(u)=\exp(uT)$ works. Both copies are invertible and $A\ne B$. Thus $AB(A-B)\ne0$.
\end{proof}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
{\small
\begin{tabular}{|l|c|c|c|c|}\hline
\textcolor{glowblue}{$P$ on sites $1,2$} & \textcolor{glowblue}{$(0,0)$} & \textcolor{glowblue}{$(1,0)$} & \textcolor{glowblue}{$(0,1)$} & \textcolor{glowblue}{$(1,1)$}\\\hline
$(A,B)$ & $(1,1)$ & $(2,1)$ & $(1,2)$ & $(2,2)$\\\hline
$ABA-BAB$ & $0$ & \textcolor{glowblue}{$2$} & \textcolor{glowgold}{$-2$} & $0$\\\hline
\end{tabular}}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 9.}} Joint eigenvalues for $T=I+P\otimes I$. The $2$ orders disagree exactly when the first $2$ sites have different $P$ values.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

We return to the quotient transfer of Proposition~\ref{tensor}. To decide whether $T_{12}$ and $T_{23}$ commute we can test the first and third sites separately. What remains on the middle site is a pair of ordinary matrices.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{definition}
For $T\in\operatorname{End}(V)\otimes\operatorname{End}(V)$ put
$$\begin{aligned}
\mathcal L(T)&=\{(\mathrm{id}\otimes\varphi)(T):\varphi\in\operatorname{End}(V)^*\}\\
\mathcal R(T)&=\{(\varphi\otimes\mathrm{id})(T):\varphi\in\operatorname{End}(V)^*\}
\end{aligned}$$
These are the left and right slice spaces of $T$.
\end{definition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

For instance, taking $\varphi$ to be a matrix entry extracts a single block of $T$. Linear combinations give the whole slice space.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}\label{slicespan}
For a quotient transfer we have
$$\mathcal L(T)=\mathcal R(T)=\operatorname{span}\{Q_{\lambda\mu}(H):H\in\operatorname{supp}\nu,\ \lambda,\mu=1,\ldots,n\}$$
where $\nu$ is the law of $H$. Thus $[A,B]=0$ precisely when all these projections commute with each other.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Group the entries of the first factor of $T$ as a row index and those of the second factor as a column index. With $\operatorname{vec}(Q)$ denoting the vector of entries of $Q$, the resulting matrix is
$$\frac1n E\left(\sum_{\lambda,\mu}\operatorname{vec}(Q_{\lambda\mu})\operatorname{vec}(Q_{\lambda\mu})^*\right)$$
Its kernel is the orthogonal complement of the displayed vectors on the support, since its quadratic form is a sum of mean squares of continuous functions. Its column space therefore gives the stated span. The other slice space is conjugate to the first, and $\bar Q_{\lambda\mu}=Q_{\mu\lambda}$.

For functionals $\varphi,\psi$ on the outer sites we have
$$(\varphi\otimes\mathrm{id}\otimes\psi)([A,B])=[(\varphi\otimes\mathrm{id})(T),(\mathrm{id}\otimes\psi)(T)]$$
These functionals separate tensors, so the equality of the slice spaces gives the equivalence.
\end{proof}

For rank-one projections commutation has a simple geometric meaning. Their ranges must coincide or be orthogonal.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}\label{lines}
The following conditions on the quotient transfer are equivalent.
\begin{enumerate}[itemsep=1pt,parsep=0pt]
\item $[A,B]=0$.
\item All quotient bases on the support give the same set of $n$ lines.
\item $T^2=T$.
\end{enumerate}
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
If $[A,B]=0$, fix one table and one anchor. By Lemma~\ref{slicespan} every quotient projection commutes with the $n$ rank-one projections of this basis, so is diagonal in it. Having rank one, it must be one of them. Conversely projections onto a common set of orthogonal lines commute.

Common lines give a common diagonal reconstruction, so $T$ is a projection. For the reverse implication take $P'=\mathcal D_{H,\mu}$ in tensor coordinates. Since $E(P')=T$ and $(P')^2=P'$, we have
$$E(\|P'-T\|_2^2)=Tr(T-T^2)$$
If $T^2=T$ this vanishes, and continuity gives $P'=T$ throughout the support. The ranges of the reconstructions are the same diagonal algebra. Its rank-one projections recover the common lines.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small

\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 40.}} Squared overlaps of normalized columns and the defect of the mixed transfer. The sum of the squares of the entries on the left is $3$.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

We describe these lines without choosing a preferred order for the columns.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}\label{character}
All quotient bases on the support have the same lines if and only if there is a labeling of the sites by a finite abelian group $G$ such that
$$H_{x\lambda}=a_x b_\lambda\chi_{\pi(\lambda)}(x)$$
for every $H$ in the support. Here $a_x,b_\lambda$ are phases and $\pi$ is a bijection of the columns with the character group. These data may depend on $H$, while the labeling of the sites is fixed.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Fix a site $x_0$. On each common line take the vector whose value at $x_0$ is one. All its entries have modulus one. For any table and anchor $\mu$ the resulting set is
$$D_0=\left\{v_\lambda:\lambda=1,\ldots,n\right\},\qquad v_\lambda(x)=\frac{H_{x\lambda}H_{x_0\mu}}{H_{x\mu}H_{x_0\lambda}}$$
Dividing the vectors for $\lambda$ and $\lambda'$ gives the normalized quotient for $\lambda$ with anchor $\lambda'$. Hence $D_0$ is closed under division and is a finite abelian group for pointwise multiplication.

Each site defines a character of $D_0$ by evaluation. Distinct sites give distinct characters by row orthogonality. Since $\#D_0=n$, these evaluations exhaust $G=\widehat{D_0}$. Its character table consists of the normalized vectors above. Undoing the normalization gives the column phases and multiplying by the anchor gives the row phases.

Conversely, dividing the columns of the stated matrix by any anchor gives all characters of $G$ up to scalar factors. The resulting lines depend only on the common site labeling.
\end{proof}

The preceding character calculation identifies the solutions of both braid problems.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Common Fourier criterion]\label{A}
For the quotient transfer the following conditions are equivalent.
\begin{enumerate}[itemsep=1pt,parsep=0pt]
\item A regular additive family exists with $R'(0)=T$.
\item Some $K\in\operatorname{End}(V\otimes V)$ satisfies $[A+B,[A,B]]=K_{23}-K_{12}$.
\item The adjacent copies commute, $[A,B]=0$.
\item The constant braid identity $ABA=BAB$ holds.
\item $T^2=T$.
\item There is one labeling of the sites by a finite abelian group $G$ such that every matrix in the support has the form
$$H_{x\lambda}=a_x b_\lambda\,\chi_{\pi(\lambda)}(x)$$
with arbitrary phases and a bijection of columns with the character group, allowed to depend on $H$.
\end{enumerate}
In this case a solution is $R(u)=I+(e^u-1)T$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Corollary~\ref{constantline} and Theorem~\ref{B} give the equivalence of $(1)$, $(2)$ and $(3)$. Lemma~\ref{lines} and Proposition~\ref{character} identify $(3)$ with $(5)$ and $(6)$. Since $A,B\ge0$, Lemma~\ref{braidlemma} gives $(4)\Rightarrow(3)$. Conversely $(3)$ implies $(5)$, so $A,B$ are commuting projections and satisfy $(4)$. Finally $T^2=T$ gives $\exp(uT)=I+(e^u-1)T$.
\end{proof}

Combining Theorems~\ref{ring} and~\ref{A}, we see that the total energy current on the ring is conserved precisely for a common Fourier table. The choice of phases on the wires can vary with the table. The group structure on the sites must stay the same.

In particular, the equivalence of $(1)$ and $(2)$ also follows from \cite{SSI}. For quotient transfers the constant vector allows us to deduce $(3)$ from $(2)$, and then to recover the group in $(6)$. The common site labeling allows permutations induced by group automorphisms, which are absorbed into the column labels.

\smallskip
\noindent\textit{Cyclic transfers and $2$ spectral parameters.} Fix $V=\mathbb C^n$ with $n=N\ge2$, a length $p\ge2$ and a shift $1\le s<p$. As in Theorem~\ref{A}, a common table means a single abelian character table for the entire support, with phases and column permutations allowed to vary. For a law $\mu$ on the Hadamard matrices of order $n$ put $T_p=T_p(\mu)=E_\mu T_p(H)$ and $T=T_2$. We use the distinction between the row projections $P_{xy}$ of Definition~\ref{transfer} and the column projections $Q_{ij}$ of Definition~\ref{anchor}. For a fixed $H$ and a multi-index $x=(x_1,\ldots,x_p)$, column $x$ of the matrix $A$ in Definition~\ref{higher} is
$$n^{p/2}q_{x_p x_1}\otimes q_{x_1 x_2}\otimes\ldots\otimes q_{x_{p-1}x_p}$$
by collecting the $2$ contributions at each site. Hence the normalized product $AA^*/n^{p+1}$, averaged over $H$, gives the cyclic formula
$$T_p=\frac1n E_\mu\sum_{i_1,\ldots,i_p}Q_{i_1 i_2}\otimes\ldots\otimes Q_{i_p i_1}$$
with $Q_{ij}$ formed from the normalized column quotient $q_{ij}$. Equivalently the entry in position $(\boldsymbol i,\boldsymbol j)$ is $n^{-1}E Tr(P_{i_1 j_1}\ldots P_{i_p j_p})$ by expanding this trace. The program \texttt{higher.py} compares the $2$ constructions. For fixed first column label the cyclic tensors are orthonormal as the remaining labels vary, by the quotient at the first differing label. Thus $T_p(\mu)$ is an average of projections of rank $n^{p-1}$.

For $Z$ acting on $V^{\otimes p}$ set $Z_L=Z\otimes I^{\otimes s}$ and $Z_R=I^{\otimes s}\otimes Z$. We assign the same matrix function to the $3$ edges. A regular local braid on an interval is a function $R$ with nonzero values on pairs of points, normalized by $R(u,u)=I$, satisfying
$$R_L(u,v)R_R(u,w)R_L(v,w)=R_R(v,w)R_L(u,w)R_R(u,v)$$
for all triples. We do not assume continuity. Multiplication at each pair by an arbitrary nonzero scalar preserves the braid equation.

Write $\tau$ for normalized trace, $S^\circ=S-\tau(S)I$ and $M\doteq M'$ for equality up to a nonzero scalar. For $M/\tau(M)$ close to $I$, the projective logarithm
$$L(M)=\big(\log(M/\tau(M))\big)^\circ$$
satisfies $\exp L(M)\doteq M$ and $L(e^X)=X$ for small traceless $X$. A projective tangent at $a$ is a nonzero traceless $S$ for which the tangent condition
$$R(t_j,a)/\tau(R(t_j,a))\to I,\qquad L(R(t_j,a))=z_jS+o(|z_j|)$$
holds for some $t_j\to a$ and $0\ne z_j\to0$ in $\mathbb C$. In particular, a nonscalar derivative in the first variable gives its traceless part as a projective tangent.

For a local matrix $S$, write $A=S_L$, $B=S_R$ and put
$$\begin{aligned}
\mathcal D(S)&=[A+B,[A,B]],\\
\mathcal N(S)&=\{U_L+W_R+[C_L,B]+[A,E_R]:U,W,C,E\in\operatorname{End}(V^{\otimes p})\},\\
\varepsilon(S)&=\inf_{Y\in\mathcal N(S)}\|\mathcal D(S)-Y\|
\end{aligned}$$
with the operator norm. We use $\varepsilon_p=\varepsilon(T_p)$ and $\delta=Tr(T-T^2)$, where $Tr$ is the unnormalized trace.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
{\small
\begin{tabular}{|l|c|c|c|c|}\hline
\textcolor{glowblue}{Length $p$} & \textcolor{glowblue}{$2$} & \textcolor{glowblue}{$3$} & \textcolor{glowblue}{$4$} & \textcolor{glowblue}{$5$}\\\hline
States $4^p$ & $16$ & $64$ & $256$ & $1024$\\\hline
$Tr(T_p)$ & $4$ & $16$ & $64$ & $256$\\\hline
$\tau(T_p)$ & $1/4$ & $1/4$ & $1/4$ & $1/4$\\\hline
\end{tabular}}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 10.}} At order $4$ the normalized trace stays fixed as the cycle grows. Each anchor projection has rank $4^{p-1}$.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\smallskip
\noindent\textit{Projective composition without smoothness.} Write $\mathfrak g$ for the traceless local matrices. For $X,Y$ near zero in $\mathfrak g$, the unknown middle matrix $M$ must solve
\hypertarget{display4}{}
$$e^{X_L} M_R e^{Y_L}- e^{Y_R} M_L e^{X_R}=0$$

In particular no differentiation of the given solution is needed to construct the next map.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}\label{map}
Near $(0,0)$ there is a holomorphic map $g(X,Y)$ to $\mathfrak g$ such that every nonzero solution of \hyperlink{display4}{the middle equation} satisfies $M{\doteq}\exp g(X,Y)$. We have $g(X,0)=X$, $g(0,Y)=Y$ and
$$g(tS,yS)=(t+y)S+O((|t|+|y|)^3),\qquad S\in\mathfrak g$$
For each sufficiently small $X$ the only nonzero solutions $M'$ up to scalars of $e^{X_L}M'_L=M'_R e^{X_R}$ are $e^{-X}$.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
The kernel at zero consists of scalar matrices. Expand $M$ in a tensor basis starting at the identity at each site. If a nonconstant word occurs, the earliest position of a nonidentity symbol among such words moves by $s$ between the left and right placements. Thus $M_L=M_R$ excludes all nonconstant terms. Add the condition $\tau(M)=1$ and choose a nonsingular square subsystem of the augmented system there. The subsystem remains nonsingular nearby. Any nonzero solution of the homogeneous system must have nonzero trace since otherwise it solves the augmented system with zero right hand side. The selected inverse therefore gives its trace-normalized representative whenever a solution exists. Apply $L$ to this inverse's output to define $g$, including at points where the other equations fail. The special values follow by substitution.

Take $X=tS,Y=yS$ and try $M=\exp((t+y)S)$ normalized to trace one. Through degree $2$ both sides before normalization have constant term $I$, linear term $(t+y)(A+B)$ and quadratic term
$$(t+y)^2(A^2+B^2)/2+(t+y)(tAB+yBA)$$
The residual is of order $3$. The bounded selected inverse and the chart preserve this order. The final assertion uses the same kernel argument at zero for the indicated linear equation in $M'$ and the exact inverse solution.
\end{proof}

Define the holomorphic error near zero by setting $Z=g(X,Y)$ in
$$\Phi(X,Y)=\log(e^{X_L}e^{Z_R}e^{Y_L}) -\log(e^{Y_R}e^{Z_L}e^{X_R})$$
The scalar representing the middle matrix cancels. Whenever \hyperlink{display4}{the middle equation} admits a nonzero solution, $\Phi=0$. Write $J(U)=U_L-U_R$ and
$${\mathcal K}(X,Y)=[X_L,Y_R]-[Y_L,X_R]$$
Expanding the logarithm by $\log(I+U)=U-U^2/2+\ldots$ yields
\hypertarget{display5}{}
$$\begin{aligned}
 \Phi(X,Y)=J(X+Y-g(X,Y))&+\tfrac12([X,Y]_L+[X,Y]_R)\\
 &+{\mathcal K}(X,Y)+P_3(X,Y)+O_4
\end{aligned}$$
Here $P_3$ is the homogeneous cubic remainder and $O_4$ is a convergent series of total degree at least $4$. Indeed the quadratic logarithm term of $3$ exponentials is half the sum of the $3$ ordered commutators. In those commutators $Z=X+Y$ to first order, giving the $2$ mixed terms above.

On the line $(X,Y)=(tS,yS)$ the cubic part beyond $J$ is
\hypertarget{display6}{}
$$P_3(tS,yS)=-ty(t+y){\mathcal D}(S)/2$$
By Lemma~\ref{map} the cubic adjustment in $Z$ occurs only in $J$. The remaining $2$ products agree to second order, so the logarithm difference at third order equals the product difference there. The coefficient of either $t^2y$ or $ty^2$ in twice the latter is
$$2ABA-2BAB+AB^2+B^2A-A^2B-BA^2=-{\mathcal D}(S)$$
Terms of pure degree $3$ cancel on setting either parameter to zero.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize]
\draw[black!55] (0,0) to (8.35,0);
\draw[black!55] (4,-1) to (4,0.09);
\draw[glowblue,line width=1pt] plot coordinates {(0.0000,-0.3333) (0.1333,-0.3007) (0.2667,-0.2696) (0.4000,-0.2400) (0.5333,-0.2119) (0.6667,-0.1852) (0.8000,-0.1600) (0.9333,-0.1363) (1.0667,-0.1141) (1.2000,-0.0933) (1.3333,-0.0741) (1.4667,-0.0563) (1.6000,-0.0400) (1.7333,-0.0252) (1.8667,-0.0119) (2.0000,0.0000) (2.1333,0.0104) (2.2667,0.0193) (2.4000,0.0267) (2.5333,0.0326) (2.6667,0.0370) (2.8000,0.0400) (2.9333,0.0415) (3.0667,0.0415) (3.2000,0.0400) (3.3333,0.0370) (3.4667,0.0326) (3.6000,0.0267) (3.7333,0.0193) (3.8667,0.0104) (4.0000,0.0000) (4.1333,-0.0119) (4.2667,-0.0252) (4.4000,-0.0400) (4.5333,-0.0563) (4.6667,-0.0741) (4.8000,-0.0933) (4.9333,-0.1141) (5.0667,-0.1363) (5.2000,-0.1600) (5.3333,-0.1852) (5.4667,-0.2119) (5.6000,-0.2400) (5.7333,-0.2696) (5.8667,-0.3007) (6.0000,-0.3333) (6.1333,-0.3674) (6.2667,-0.4030) (6.4000,-0.4400) (6.5333,-0.4785) (6.6667,-0.5185) (6.8000,-0.5600) (6.9333,-0.6030) (7.0667,-0.6474) (7.2000,-0.6933) (7.3333,-0.7407) (7.4667,-0.7896) (7.6000,-0.8400) (7.7333,-0.8919) (7.8667,-0.9452) (8.0000,-1.0000)};
\fill[glowgold] (0,-0.333333) circle[radius=0.07cm];
\node[black] at (0,0.29) {$-2$};
\fill[glowgold] (2,0) circle[radius=0.07cm];
\node[black] at (2,-0.3) {$-1$};
\fill[glowgold] (4,0) circle[radius=0.07cm];
\node[black] at (4,0.29) {$0$};
\fill[glowgold] (6,-0.333333) circle[radius=0.07cm];
\node[black] at (6,0.29) {$1$};
\fill[glowgold] (8,-1) circle[radius=0.07cm];
\node[black] at (8,0.29) {$2$};
\node[black] at (8.67,0) {$y$};
\node[glowblue] at (11.04,0.45) {$t=1$};
\node[black] at (11.04,-0.35) {$-y(1+y)/2$};
\node[glowgold] at (7.68,-1.23) {$-3$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 41.}} Coefficient of $\mathcal D(S)$ in the cubic polynomial at $t=1$. The inverse pair $y=-1$ and the identity $y=0$ both cancel it.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[Sequence obstruction]\label{jet}
Every projective tangent $S$ in the tangent condition satisfies ${\mathcal D}(S)\in{\mathcal N}(S)$.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Set $X_j=L(R(t_j,a))$. Apply the braid equation at $(t_j,a,t_j)$. The equation and Lemma~\ref{map} give $R(a,t_j){\doteq} e^{-X_j}$. For all sufficiently large $i,j$ the middle factor at $(t_i,a,t_j)$ is nonzero. Hence $\Phi(X_i,-X_j)=0$. First fix $j$, subtract $\Phi(0,-X_j)=0$, divide by $z_i$ and send $i$ to infinity. Holomorphy implies
$$\partial_1\Phi(0,-X_j)[S]=0$$
Pass to the quotient by the complex linear space ${\mathcal N}(S)$. In \hyperlink{display5}{the error expansion} the entire $J$ term and both local commutators disappear. The derivative ${\mathcal K}(S,-X_j)$ also vanishes there for every $j$. The derivative of $P_3$ is quadratic in $-X_j=-z_j S+o(|z_j|)$ at first argument zero. By \hyperlink{display6}{the cubic formula} its value is $-z_j^2{\mathcal D}(S)/2+o(|z_j|^2)$. The remaining series contributes $O(|z_j|^3)$. Divide by $z_j^2$ in the quotient and take the limit. This proves the proposition without differentiating the given family.
\end{proof}

In particular an unknown variation of the generator along the diagonal cannot be ignored by applying a difference-form cubic test to a general braid. It is precisely the mixed commutator space that permits the preceding limit.

\smallskip
\noindent\textit{Eliminating the drift.} Let $e=n^{-1/2}(1,\ldots,1)^t$ and $P=ee^*$. Superscript $t$ denotes transpose. We use the unnormalized partial trace. On $3$ active sites write $A=T_{12}$, $B=T_{23}$ and $D=[A+B,[A,B]]$.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}[Active sites]\label{freeze}
For the transfer in the cyclic formula, $\varepsilon(T_p)\ge\varepsilon(T)$, the right side using $2$ sites and shift one. The pair transfer is a positive contraction of trace $n$ with both partial traces equal to $I$. It commutes with $P$ in either leg, with compression to $e$ on one leg equal to $P$ on the other.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Each $Q_{ij}$ equals $P$ if $i=j$ and is supported on $e^\perp$ otherwise. Restricting a frozen leg to $e$ therefore forces equality of $2$ successive labels in the cyclic formula. It shortens the cycle by one with the same factor $1/n$. Keep one site in each of the $3$ intervals of lengths $s,p-s,s$, freezing every other site. Both placements reduce the resulting subspace and restrict there to $A,B$. The correction $[C_L,(T_p)_R]$ compresses to $[C'_{12},B]$ since the second factor reduces the subspace, even if $C_L$ does not. The second commutator and both local corrections have the corresponding property. Compression is contractive.

For each table and a uniformly chosen anchor $j$, write $P_i=Q_{ij}$. These projections come from an orthonormal basis, and
$$T=E\sum_i P_i\otimes\overline{P_i}$$
is an average of rank $n$ projections with both partial traces $I$. The assertion about $e$ follows directly from the same formula.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize]
\fill[black!22] (0,0) circle[radius=0.163cm];
\node[black!63] at (0,0.42) {$e$};
\draw[black!36] (0.163,0) to (0.99,0);
\fill[sea] (1.155,0) circle[radius=0.163cm];
\node[sea] at (1.155,0.42) {$1$};
\draw[black!36] (1.318,0) to (2.145,0);
\fill[black!22] (2.31,0) circle[radius=0.163cm];
\node[black!63] at (2.31,0.42) {$e$};
\draw[black!36] (2.473,0) to (3.3,0);
\fill[black!22] (3.465,0) circle[radius=0.163cm];
\node[black!63] at (3.465,0.42) {$e$};
\draw[black!36] (3.628,0) to (4.455,0);
\fill[black!22] (4.62,0) circle[radius=0.163cm];
\node[black!63] at (4.62,0.42) {$e$};
\draw[black!36] (4.783,0) to (5.61,0);
\fill[sea] (5.775,0) circle[radius=0.163cm];
\node[sea] at (5.775,0.42) {$2$};
\draw[black!36] (5.938,0) to (6.765,0);
\fill[black!22] (6.93,0) circle[radius=0.163cm];
\node[black!63] at (6.93,0.42) {$e$};
\draw[black!36] (7.093,0) to (7.92,0);
\fill[black!22] (8.085,0) circle[radius=0.163cm];
\node[black!63] at (8.085,0.42) {$e$};
\draw[black!36] (8.248,0) to (9.075,0);
\fill[sea] (9.24,0) circle[radius=0.163cm];
\node[sea] at (9.24,0.42) {$3$};
\draw[black!36] (9.403,0) to (10.23,0);
\fill[black!22] (10.395,0) circle[radius=0.163cm];
\node[black!63] at (10.395,0.42) {$e$};
\draw[glowblue,line width=1.5pt] (-0.23,0.84) to (7.16,0.84);
\draw[glowgold,line width=1.5pt] (3.24,-0.4) to (10.64,-0.4);
\node[glowblue] at (-0.87,0.84) {$L$};
\node[glowgold] at (11.21,-0.4) {$R$};
\draw[black!55,dashed] (2.8875,-0.56) to (2.8875,1.03);
\draw[black!55,dashed] (7.5075,-0.56) to (7.5075,1.03);
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 42.}} Length $7$ and shift $3$. Freezing the gray sites at $e$ leaves the blue interaction on $1,2$ and the gold one on $2,3$.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

The following test applies to other local observables as well. In its statement any unit vector $e$ is allowed, with $P=ee^*$.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}[Trace witness]\label{witness}
Let $T$ be self-adjoint with both partial traces scalar. Suppose it commutes with $P$ in both legs and each compression to $e$ is in ${\operatorname{span}}\{I,P\}$. For any $2$-site matrix $M$ commuting with $T$, with ${Tr}_1 M=0$ and $[M,I\otimes P]=0$, put $Z=I-nP$. The functional
$$\varphi_M(X)=Tr((M\otimes Z)X)$$
annihilates ${\mathcal N}(T)$. In particular $\varepsilon(T)=0$ if and only if $[A,B]=0$.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
The trace conditions eliminate the $2$ local terms. Commutation with $A$ eliminates $[A,E_{23}]$ by cyclicity. For $[C_{12},B]$ the contraction over site $3$ contains
$${Tr}_3(B(I\otimes I\otimes Z))\in{\operatorname{span}}\{I\otimes I,I\otimes P\}$$
It commutes with $M$, so the remaining trace of the commutator vanishes. To get the assertion take $M=T-cI$, $c={Tr}(T)/n^2$. On site $3$ frozen at $e$ the $2$ placements commute by the compression assumptions, so $D$ restricts to zero. The witness applied to $D$ gives
$${Tr}(AD)={Tr}([A,B]^2)=-\|[A,B]\|_2^2$$
The term from $cI$ vanishes since $D$ has trace zero. In finite dimension ${\mathcal N}(T)$ is closed. The converse holds because $D=0$ for commuting placements.
\end{proof}

Thus in this class commutation also characterizes realizability of a nonscalar $2$-site direction by the braid equation, by Proposition~\ref{jet} and the commuting exponential. Scalar shifts of the direction leave both ${\mathcal D}$ and ${\mathcal N}$ unchanged.

\smallskip
\noindent\textit{An entangled trace test.} The invariant entangled line on the orthogonal complement of the constant vector gives a second witness. Working on that complement ensures compatibility with the projection on the shared leg.

Let $m=n-1$, $W=e^\perp$ and $\Omega_W=m^{-1/2}\sum_{a=1}^m w_a\otimes w_a$ in any real orthonormal basis of $W$. Write $\Pi=I-P$ and $P_\Omega=\Omega_W\Omega_W^*$. Then
$$M=P_\Omega-\Pi\otimes\Pi/m^2$$
has zero first partial trace and commutes with $I\otimes P$. Every anchor projection fixes $\Omega_W$ since its vectors other than $e$ form a basis of $W$ and $\Omega_W$ is the normalized vectorization of the identity there. Hence $[M,T]=0$. Also $D$ vanishes on any sector with an $e$ factor. Indeed on either outer frozen site one placement is a multiple of $P$ on the shared site, and on a frozen shared site the $2$ remaining operators act on separate factors. With $Z=I-nP$ as above we get
\hypertarget{display7}{}
$${Tr}((M\otimes Z)D)={Tr}((P_\Omega\otimes I)D), \qquad \|M\otimes Z\|_1=4m(1-m^{-2})$$
The subtraction term vanishes since the trace of $D$ is zero and it is supported on $W^{\otimes3}$.

On the real Hilbert space of self-adjoint operators on $W$ with Hilbert-Schmidt inner product diagonalize the operator
$$\mathcal S(X)=E\sum_{i:P_i\ne P}{Tr}(P_i X)P_i$$
in an orthonormal basis $X_j$ with eigenvalues $\lambda_j\in[0,1]$. The operator is an average of orthogonal projections. The same basis is complex orthonormal on all matrices on $W$. Use $\operatorname{vec}(X)=\sum_{a,b}X_{ab}w_a\otimes w_b$. On $W^{\otimes2}$ the restriction of $T$ has the $2$ descriptions
$$T|_{W^{\otimes2}}=\sum_j\lambda_j X_j\otimes\overline{X_j} =\sum_j\lambda_j\operatorname{vec}(X_j)\operatorname{vec}(X_j)^*$$
The first equality follows by expanding each $P_i$ in this basis and using the diagonal covariance. The second follows because for rank-one $P_i$, $P_i\otimes\bar P_i$ projects onto $\operatorname{vec}(P_i)$. Exchanging the quotient labels conjugates the aggregate list, so $\overline{X_j}=X_j^t$ has the same eigenvalue as $X_j$ under the displayed map.

On $u_a=\Omega_W\otimes w_a$ we have $A u_a=u_a$. Expanding $D$ gives
$$\langle u_a,D u_a\rangle=2\langle B u_a,(A-I)B u_a\rangle,\qquad B u_a=\frac1{\sqrt m}\sum_j\lambda_j\operatorname{vec}(X_j^t)\otimes\overline{X_j}w_a$$
Orthogonality on the first $2$ legs and $\sum_a\|\overline{X_j} w_a\|^2=1$ yield
\hypertarget{display8}{}
$${Tr}((P_\Omega\otimes I)D)=-\frac2m\sum_j\lambda_j^2(1-\lambda_j) =-\frac2m{Tr}(T^2-T^3)$$
The additional $e\otimes e$ eigenvalue is one and the mixed sectors have eigenvalue zero. For $m>1$, \hyperlink{display7}{the witness norm}, trace duality and Lemmas~\ref{freeze} and \ref{witness} give the estimates
$${Tr}(T^2-T^3)\le2(m^2-1)\varepsilon_p,\qquad \delta^2\le 2m(m-1)(m^2-1)\varepsilon_p$$
Indeed $\sum_j\lambda_j=m$ and Cauchy-Schwarz bounds $(\sum_j\lambda_j(1-\lambda_j))^2$ by $(m^2-m)\sum_j\lambda_j^2(1-\lambda_j)$. For $m=1$ the single eigenvalue on $W^{\otimes2}$ is one.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small

\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 43.}} Contribution of one mode to $\delta$ and $Tr(T^2-T^3)$. The entangled test gives less weight to weak modes.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

To obtain the additional linear estimate, let
$$a=\sum_{\lambda_j\ge1/2}(1-\lambda_j),\qquad b=\sum_{\lambda_j<1/2}\lambda_j$$
Then $a-b$ is an integer since the eigenvalues sum to $m$. If $\delta<1/2$, then $a+b\le 2\delta<1$, so $a=b$. Thus
$$\delta\le 2a\le 8{Tr}(T^2-T^3)\le 16(m^2-1)\varepsilon_p$$

These estimates give a criterion for the pair transfer to be close to a projection. For example, $8m(m-1)(m^2-1)\varepsilon_p<1$ ensures $\delta<1/2$. The free-word expansion and the annihilation of the correction space are tested in \texttt{jets.py}.

\smallskip
\noindent\textit{Character projections and arbitrary overlaps.} Suppose a regular local braid admits $T_p(\mu)^\circ$ as a projective tangent at a single point. Proposition~\ref{jet} gives $\varepsilon_p=0$ since scalar shifts leave both the obstruction and correction space unchanged. The estimates just proved give $\delta=0$. A positive contraction with this property is a projection, so Theorem~\ref{A} gives a common table. For a single matrix the conclusion is equivalent to classicality of its quantum permutation group \cite{Unification}. The common site labeling is essential for the ensemble.

Conversely every quotient in a common table is a character up to phase and normalization. Around a cycle the characters multiply to one. A list with product one has exactly $n$ lifts to column labels, since any first label determines the others successively. Consequently $T_p$ is the projection onto the corresponding tensors in the normalized character basis. Its placements commute and the exponential
$$R(u,v)=\exp((u-v)T_p(\mu))$$
solves the braid equation by adding the $2$ differences in each placement. For any law in the cyclic formula the tensor is nonscalar, since its active $2$-site restriction is one on $e\otimes e$ and zero on $e\otimes W$. This gives the converse for any length and shift.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[All overlaps]\label{overlaps}
For any one length and shift put $A_p=(T_p)_L$ and $B_p=(T_p)_R$. The common table condition in Theorem~\ref{A} is equivalent to each of the following.
\begin{enumerate}[itemsep=1pt,parsep=0pt]
\item There exists a solution of the additive equation of Section~\ref{localbraid} with placements $L,R$, differentiable at zero with $R(0)=I$ and $R'(0)=T_p$.
\item $\mathcal D(T_p)\in\mathcal N(T_p)$.
\item $\mathcal D(T_p)=U_R-W_L$ for some possibly distinct $U,W$.
\item $[A_p,B_p]=0$.
\item $A_pB_pA_p=B_pA_pB_p$.
\item $T_p^2=T_p$.
\item A regular local braid has projective tangent $T_p(\mu)^\circ$ at one point.
\end{enumerate}
When these conditions hold, all lengths and shifts work, and every solution in the first item is locally $R(u)=c(u)\exp(uT_p)$ with $c(0)=1$, $c'(0)=0$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
A common table gives all $7$ properties by the character expansion above. The tangent argument proves sufficiency of the last one. An additive solution yields a regular local braid $R(u-v)$ on a short interval and hence a projective tangent, so the first property suffices. The second suffices by the estimates just proved, and includes the third and fourth cases. Both the fifth and the sixth compress to their pair versions by the reducing subspaces in Lemma~\ref{freeze}. Apply Theorem~\ref{A}.

For uniqueness put $X(u)=L(R(u))$. The chart is valid on a neighborhood by continuity at zero. With no differentiability away from zero assumed, Lemma~\ref{map} gives $X(u+v)=g(X(u),X(v))$. Differentiation in $v$ at zero gives $X'(u)=\partial_2g(X(u),0)[T_p^\circ]$ at every nearby $u$. The right side is smooth in $X(u)$, so uniqueness for this initial value problem gives $X(u)=uT_p^\circ$ by comparison with the known exponential. Taking the trace after division by the exponential gives the asserted scalar and initial data.
\end{proof}

For a smooth associative law $f(u,v)$ with $2$-sided identity zero put $a(u)=\partial_2f(u,0)$, which is one at zero. Differentiating associativity gives $\partial_2 f(u,v)a(v)=a(f(u,v))$. Thus $h(u)=\int_0^u a(t)^{-1}\,dt$ satisfies $h(f(u,v))=h(u)+h(v)$ and $h'(0)=1$. Replace $u$ by $h(u)$ in the solution. This includes multiplication in coordinates centered at one.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
{\small
\begin{tabular}{|c|l|c|c|}\hline
\textcolor{glowblue}{Law} & \textcolor{glowblue}{$f(u,v)$} & \textcolor{glowblue}{$a(u)$} & \textcolor{glowblue}{$h(u)$}\\\hline
Addition & $u+v$ & $1$ & $u$\\\hline
Multiplication & $u+v+uv$ & $1+u$ & $\log(1+u)$\\\hline
Velocity addition & $(u+v)/(1+uv)$ & $1-u^2$ & $\frac12\log((1+u)/(1-u))$\\\hline
\end{tabular}}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 11.}} $3$ local parameters near zero. Velocity addition uses units with light speed one.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\smallskip
\noindent\textit{Auxiliary degrees of freedom.} Suppose each site is embedded by an isometry $J$ into a larger space. If the enlarged derivative preserves the product image of $J^{\otimes p}$ and restricts there to $\alpha I+\beta T_p$ with $\beta\ne0$, the enlarged cubic identity compresses to item $3$ of Theorem~\ref{overlaps} after division by $\beta^3$. Products of derivatives restrict to products and the other operators compress independently. Thus even this enlargement requires the common table. Compression without invariance would not justify the product step.

Here the additive cubic identity follows for any enlarged solution differentiable at zero by the same chart equation, which gives smoothness of the normalized solution. The calculation in Section~\ref{localbraid} carries over since $Z_L=Z_R$ again forces a scalar by Lemma~\ref{map}. For the $2$-parameter equation the argument works on a reducing product subspace, since one factor of every extra commutator reduces that subspace. Mere invariance need not justify this step.

\smallskip
\noindent\textit{An alternating Bell projection and an exact trace defect.} There is a different way to obtain a local relation at every length. Allow a second interaction on the neighboring bond. For an orthonormal basis $v_1,\ldots,v_n$ of $V$ put $E_i=v_i v_i^*$ and
$$C_v=\sum_i E_i\otimes E_i,\qquad A=T_p\otimes I,\qquad B=I^{\otimes(p-1)}\otimes C_v$$
on $p+1$ sites. A basis is unbiased to the quotient lines if $|\langle v_i,q_{jk}(H)\rangle|^2=1/n$ for all labels and all $H$ in the support. The coordinate basis always works by unimodularity.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Alternating partners]\label{alternate}
The identity $BAB=B/n$ holds if and only if the basis is unbiased to the quotient lines. In this case
$$A/n-ABA\ge0,\qquad \|A/n-ABA\|_1=Tr(T_p-T_p^2)$$
Thus both alternating Temperley-Lieb relations $BAB=B/n$ and $ABA=A/n$ hold precisely for an unbiased basis and a common table.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Put $D_i=I^{\otimes(p-1)}\otimes E_i$. Resolving the last site, the first identity is $D_iT_pD_i=D_i/n$ for every $i$. Under unbiasedness, compressing the last quotient in the cycle gives $1/n$. The remaining open chain sums to $nI$ since summing successively from the free end gives $I$ at each step and leaves one free label. The original normalization gives the required result.

Conversely freeze all but the last $2$ sites of $T_p$ at $e$. The compressed identity gives
$$\frac1n E_H\sum_{j,k}Tr(\bar Q_{jk}E_i)\,Q_{jk}=I/n$$
by Proposition~\ref{tensor}. Pair with $\bar E_i$ and use $\sum_{j,k}Q_{jk}=nI$. This gives $E_H\sum_{j,k}(Tr(Q_{jk}\bar E_i)-1/n)^2=0$. Continuity on the support and the exchange of labels $j,k$ give unbiasedness.

Now $nT_p^{1/2}D_iT_p^{1/2}$ is an orthogonal projection by the compression identity. Conjugating its complement by $T_p^{1/2}/\sqrt n$ gives positivity of the $i$-th block $T_p/n-T_pD_iT_p$. Summing the traces of these blocks proves the norm formula. Since $0\le T_p\le I$, it vanishes exactly for a projection. Apply Theorem~\ref{overlaps}.
\end{proof}

For any finite abelian labeling of the sites, the coordinate choice $C_v$ projects onto the span of the Bell vectors
$$b_{0,\chi}=n^{-1/2}\sum_{x\in G}\chi(x)e_x\otimes e_x$$
by character orthogonality. In the common Fourier labeling $T_2$ projects onto the span of $b_{a,1}=n^{-1/2}\sum_x e_x\otimes e_{x+a}$ for $a\in G$. Indeed the products of characters $\chi(x)\bar\chi(y)$ span all functions of the difference. Thus the $2$ complementary Bell label sets give the alternating case. For a general Hadamard law the first compression survives and the second fails by exactly the stated trace norm whenever there is no common table. By contrast a homogeneous pair projection $T_2$ cannot satisfy $T_{12}T_{23}T_{12}=\lambda T_{12}$ for any $\lambda$. Tracing and using its $2$ partial traces gives $\lambda=1/n$, whereas $e^{\otimes3}$ forces $\lambda=1$. The program \texttt{alternating.py} checks both distinctions.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small

\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 44.}} Bell labels $(a,\chi)$ on $\mathbb Z_4$. The $2$ supports meet at the violet cell $(0,1)$ alone. This is the support of $C_vT_2$. Columns index $a$.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\smallskip
\noindent\textit{Compatibility across stationary points.} The character tensors at a fixed order form a finite set. Indeed group laws on a labeled finite set are finite in number, and for each law the allowed phases and column permutations leave the tensor unchanged. Denote the resulting finite collection of traceless directions by $\mathcal F_p$. It is important to control the choice even across $2$ portions of an interval separated by a region where the derivative vanishes.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}[Mixed endpoints]\label{mixed}
For a continuous regular local braid suppose $u_j\to a$, $v_j\to b$ and $R(a,b)\doteq I$. If $S,U$ are fixed projective tangents at every $u_j,v_j$, respectively, then
$${\mathcal K}(S,U)\in\{C_L+E_R\}$$
where $C,E$ range over the local matrices on $V^{\otimes p}$.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
For $u=u_j,v=v_j$ and $j$ large put $Y=L(R(u,v))$. The error $\Phi(L(R(r,u)),Y)$ vanishes for $r$ close to $u$. Pass along the tangent sequence and divide by its scale as in Proposition~\ref{jet}. We obtain $\partial_1\Phi(0,Y)[S]=0$, also for $v'$ close to $v$ in place of $v$. By Lemma~\ref{map}, along a sequence with $L(R(v',v))=zU+o(|z|)$,
$$L(R(u,v'))=g(Y,L(R(v,v')))=Y-z\partial_2g(Y,0)[U]+o(|z|)$$
using the projective inverse property. Taking the difference of the $2$ identities for $\partial_1\Phi$, dividing by $z$ and passing to the limit gives $\partial_2\partial_1\Phi(0,Y)[S,\partial_2g(Y,0)[U]]=0$. Now let $j$ tend to infinity. Continuity gives $Y\to0$ and $\partial_2g(0,0)$ is the identity. Modulo the local sums the mixed derivative at zero is $\mathcal K(S,U)$ by \hyperlink{display5}{the error expansion}.
\end{proof}

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}[Distinguishing directions]\label{dist}
For $S,U\in\mathcal F_p$, the conclusion of Lemma~\ref{mixed} forces $S=U$.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Freeze to the $3$ active sites of Lemma~\ref{freeze}. Write $T,T'$ for the pair tensors of the $2$ character tables. Discard scalar shifts in commutators. The compressed difference
$$[T_{12},T'_{23}]-[T'_{12},T_{23}]$$
is a sum of $2$ local placements and has zero partial trace over either outer site since both pair marginals are $I$. A sum of $2$ such placements with both outer traces zero vanishes. Indeed projection onto traceless matrices in each outer factor fixes the difference and kills the local sum.

Let $\mathcal A,\mathcal B$ be the algebras diagonal in the $2$ respective normalized character bases. Take an arbitrary linear functional $\varphi$ on the first leg annihilating $\mathcal B$. The commutator equality implies that the slice $(\varphi\otimes\mathrm{id})(T)$ commutes with every first-leg slice of $T'$ obtained by evaluating its second leg. The latter span $\mathcal B$ since each character projection is paired bijectively with its conjugate. The commutant of a diagonal algebra is itself. Therefore $(\varphi\otimes\mathrm{id})(T)\in\mathcal B$.

To finish, choose $\varphi(X)={Tr}(Z^*X)$ on $X\in\mathcal A$, for $Z\in\mathcal A$ orthogonal to $\mathcal A\cap\mathcal B$. Such a $\varphi$ on $\mathcal A$ extends to annihilate $\mathcal B$ by defining it additively on $\mathcal A+\mathcal B$ and then extending linearly. Its slice is $\overline Z$, since $T=\sum_i P_i\otimes\overline{P_i}$ in the first character basis. Both diagonal algebras are stable under ordinary conjugation because the conjugate characters occur. We obtain $Z\in\mathcal B$, forcing $Z=0$. Hence $\mathcal A\subset\mathcal B$ and their dimensions give equality. Common minimal projections give the same character lines. Their normalized pointwise products, as in Theorem~\ref{A}, determine the same cyclic tensor. This proves the lemma.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
{\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{Column} & \textcolor{glowblue}{$[T_{12},T^\prime_{23}]$} & \textcolor{glowblue}{$[T^\prime_{12},T_{23}]$} & \textcolor{glowblue}{$\mathcal K(T,T^\prime)$}\\\hline
$101$ & $1/16$ & $-1/16$ & $1/8$\\\hline
$103$ & $-1/16$ & $1/16$ & $-1/8$\\\hline
$121$ & $-1/16$ & $1/16$ & $-1/8$\\\hline
$123$ & $1/16$ & $-1/16$ & $1/8$\\\hline
\end{tabular}}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 12.}} Row $000$ of the mixed test for $T=T_2(F_4)$ and $T^\prime=T_2(W_4)$ in site coordinates. Every local sum vanishes at these positions.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}[Propagation of diagonal values]\label{diag}
Fix a basis at one site and take its tensor powers. If $R(u,v)$ and $R(v,w)$ are invertible and diagonal in this product basis, then $R(u,w){\doteq} R(u,v)R(v,w)$.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Put $M=R(u,w)$. By the braid equation the matrices $M_L$ and $M_R$ have exactly the same support in that product basis, since all outer multipliers are invertible diagonal matrices. If $M$ has an off-diagonal entry, choose the earliest position at which the row and column words differ among all such entries. The earliest such position for $M_R$ exceeds that for $M_L$ by $s$, an impossibility. Thus $M$ is diagonal. Divide out the diagonal factors in the braid equation to get $N_L=N_R$ for $N=M(R(u,v)R(v,w))^{-1}$. Lemma~\ref{map}'s scalar kernel argument and nonvanishing finish the proof.
\end{proof}

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Absolutely continuous sections]\label{AC}
Suppose $R$ is a continuous regular local braid on an interval. Around every point suppose there is a subinterval on which $L(R(u,v))$ is absolutely continuous in $u$ for each fixed $v$ in that subinterval. At almost every $u$ assume the diagonal derivative
$$H(u)=\left.\frac{d}{dt}L(R(t,u))\right|_{t=u}=\beta_u T_p(\mu_u)^\circ$$
exists for some scalar and law. Then there are a single character table $F$, a locally absolutely continuous complex function $h$ and a continuous nowhere-zero scalar $c$ with $c(u,u)=1$ such that
$$R(u,v)=c(u,v)\exp\big((h(u)-h(v))T_p(\delta_F)\big)$$
on the entire interval, where $\delta_F$ is the point mass at $F$. For $C^1$ data, $h$ and $c$ can be taken $C^1$. Every nonzero derivative of the indicated type, including at exceptional points where it exists, determines the same character lines. Conversely all these representations satisfy the hypotheses.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Call a point active if the displayed derivative exists, is nonzero and has the indicated form. At every active point we can absorb $\beta_u\ne0$ in the choice of scale, so Theorem~\ref{overlaps} applies. The element $S$ of $\mathcal F_p$ so obtained is determined by its complex line since its eigenvalues on $e^{\otimes p}$ and on a product with exactly one leg in $W$ differ by one. Its active pair restriction determines the character lines. The derivative where defined is measurable by difference quotients, and we may set $H=0$ at failures of the hypothesis on a null set.

For a fixed nearby $v$ set $Z(u)=L(R(u,v))$. Since $Z(t)=g(L(R(t,u)),Z(u))$, differentiation at $t=u$ gives
$$Z'(u)=D_1(Z(u))[H(u)],\qquad D_1(X)=\partial_1g(0,X),\qquad Z(v)=0$$
almost everywhere. Near zero $D_1$ is invertible with locally bounded inverse as $D_1(0)=I$. Thus $H$ is locally integrable by absolute continuity of $Z$. On a segment with no active interior point $Z$ is locally constant for each fixed $v$ and $R(u,v)\doteq I$ for nearby points there. This extends to the segment endpoints by continuity, and to all its pairs by a finite subdivision and Lemma~\ref{diag}.

Now suppose $2$ distinct directions occur. Restrict to a compact segment containing points with these directions. For each occurring direction take the closure within the segment of its set of active points. Closures of different directions are disjoint by Lemmas~\ref{mixed} and \ref{dist} applied with $a=b$. Among the finitely many pairs of distinct closures choose $2$ with least distance, attained at $a<b$. No active point lies strictly between them, as that would shorten the distance between some $2$ distinct closures. The preceding propagation then gives $R(a,b){\doteq} I$. Apply Lemmas~\ref{mixed} and \ref{dist} once more, this time to the $2$ endpoints, a contradiction.

Thus $H(u)=b(u)S$ almost everywhere for a fixed $S=T_p(\delta_F)^\circ$, with any $F$ allowed when there are no active points. Apply a linear functional taking value one at $S$ to obtain the locally integrable $b$. Fix a base point $u_0$. On a short interval the solution with initial point $v$ is
$$Z(u)=(h(u)-h(v))S,\qquad h(u)=\int_{u_0}^u b(t)\,dt$$
since $g(tS,yS)=(t+y)S$ exactly for this commuting direction. Indeed, differentiating in $t$ at zero gives $D_1(yS)[S]=S$. For $2$ solutions with the same initial value and $u\ge v$, local Lipschitz continuity of $D_1$ gives
$$\|Z_1(u)-Z_2(u)\|\le C\int_v^u |b(t)|\,\|Z_1(t)-Z_2(t)\|\,dt$$
and the same estimate with reversed limits for $u\le v$. The integral Gronwall inequality proves uniqueness.

Subdivide any compact segment into finitely many such intervals and apply Lemma~\ref{diag} to telescope the exponents. The scalar is continuous by taking normalized trace after multiplication by the inverse exponential. Conversely the $2$ exponents add independently in each placement, and scalars cancel. The projective chart removes $c$ and gives the asserted derivative almost everywhere. For $C^1$ data $b$ is continuous, so $h,c$ are $C^1$, as claimed.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small

\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 45.}} A pause in the spectral parameter. The derivative vanishes on $[1,2]$. The same character projection governs both rising portions.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

A second consequence covers continuous families of bounded variation. Suppose every nonzero projective tangent at every point has the indicated cyclic form up to scalar. Suppose locally there is a continuous increasing function $V_0$ such that for all nearby $t,u,v$,
$$\|L(R(t,v))-L(R(u,v))\|\le |V_0(t)-V_0(u)|$$
On a compact segment extend each local control constantly beyond its closed interval and sum the finitely many controls over a cover by relative interiors. Reparametrize by $t$ plus that sum. The sections become locally Lipschitz. For fixed $v$ they are differentiable almost everywhere, which gives the diagonal derivative at those points by $L(R(t,u))=g(Z(t),-Z(u))$. Any nonzero derivative is an original projective tangent since its scaling sequence may use the new parameter. Thus the theorem applies on every compact segment. On an exhaustion the same character lines are forced by any nonscalar pair, since the $2$ eigenspaces are distinguished by $e^{\otimes p}$ in the image. If none exists the family is scalar. In the nonscalar case the ratio of the $2$ eigenvalues gives a nonvanishing continuous function of one argument relative to a fixed base point, with a continuous logarithm of locally bounded variation by the compact segment formulas. This yields the same representation with $h$ locally of bounded variation.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}[Several spectral coordinates]
On a connected smooth real manifold without boundary suppose $R$ is $C^1$, nonzero everywhere, normalized on the diagonal and satisfies the braid equation for every triple of points. Assume each directional derivative $(d_1R(a,a)[v])^\circ$ has the form in Theorem~\ref{AC}, allowing the law and coefficient to depend on $(a,v)$. Then for a single character projection $D=T_p(\delta_F)$ and nowhere-zero $C^1$ scalar functions $c,r$,
$$R(u,v)=c(u,v)\big(I-D+(r(u)/r(v))D\big),\qquad c(u,u)=1$$
Conversely all such families work.
\end{corollary}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Restrict both arguments to a single $C^1$ path. Theorem~\ref{AC} applies by the chain rule. If a nonzero directional derivative modulo scalars occurs, fix one such point and velocity. Any finite list of points can be visited by a path also realizing that velocity there. Indeed use a short coordinate segment with the prescribed velocity in its interior, slowing to zero at the ends. Join the other points by finitely many coordinate segments reparametrized with zero endpoint speeds, possible by connectedness and local path connectivity. Therefore the same character projection works for all finite lists, since the fixed derivative determines it. If all derivatives are scalar, every value is scalar by the same path argument.

For fixed $D$, the ratio $\rho(u,v)$ of the eigenvalue on its image to that on its kernel is $C^1$ and nowhere zero, using traces on the $2$ fixed subspaces. For any triple, the path formula gives $\rho(u,v)\rho(v,w)=\rho(u,w)$. Fix $o$ and take $r(u)=\rho(u,o)$ and $c$ the eigenvalue on the kernel. The converse follows by multiplication and differentiation. A global logarithm for $r$ can fail, for example with $r(z)=z$ on the unit circle.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize]
\draw[glowblue,line width=1pt] (0,0) circle[radius=1cm];
\fill[glowgold] (1,0) circle[radius=0.08cm];
\node[black] at (1.43,0) {$1$};
\fill[glowgold] (0,1) circle[radius=0.08cm];
\node[black] at (0,1.3) {$\mathrm i$};
\fill[glowgold] (-1,0) circle[radius=0.08cm];
\node[black] at (-1.43,0) {$-1$};
\fill[glowgold] (0,-1) circle[radius=0.08cm];
\node[black] at (0,-1.3) {$-\mathrm i$};
\draw[black!55] (3,-0.93) to (11.3,-0.93);
\draw[black!55] (3,-0.93) to (3,1.05);
\draw[glowblue,line width=1.1pt] (3,-0.93) to (11,1.05);
\draw[black!47,dashed] (3,-0.93) to (3,-0.93);
\fill[glowgold] (3,-0.93) circle[radius=0.08cm];
\node[black] at (3,-1.21) {$0$};
\draw[black!47,dashed] (5,-0.93) to (5,-0.435);
\fill[glowgold] (5,-0.435) circle[radius=0.08cm];
\node[black] at (5,-1.21) {$\pi/2$};
\draw[black!47,dashed] (7,-0.93) to (7,0.06);
\fill[glowgold] (7,0.06) circle[radius=0.08cm];
\node[black] at (7,-1.21) {$\pi$};
\draw[black!47,dashed] (9,-0.93) to (9,0.555);
\fill[glowgold] (9,0.555) circle[radius=0.08cm];
\node[black] at (9,-1.21) {$3\pi/2$};
\draw[black!47,dashed] (11,-0.93) to (11,1.05);
\fill[glowgold] (11,1.05) circle[radius=0.08cm];
\node[black] at (11,-1.21) {$2\pi$};
\node[black] at (11.66,-0.93) {$\theta$};
\node[glowblue] at (5.57,0.79) {$\arg r(e^{\mathrm i\theta})$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 46.}} For $r(z)=z$ a continuous argument along one turn increases by $2\pi$. The initial and final points coincide on the circle.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\smallskip
\noindent\textit{Basis changes and a noncommuting example.} For $p=2$ and arbitrary invertible single-site matrices $G(u)$ put
\hypertarget{display9}{}
$$\widetilde R(u,v)=(G(u)\otimes G(v))R(u,v) (G(v)^{-1}\otimes G(u)^{-1})$$
This is the braided form of the local basis transformation in \cite{CL}. Both paths in the braid equation take the parameter list $(w,v,u)$ to $(u,v,w)$ by adjacent swaps. At every intermediate step the adjacent gauge factors cancel, proving the identity. Restrict to distinct points of a subsequence in the tangent condition, choose $G(a)=I$ and $G(t_j)=\exp(z_jY)$ and set the remaining gauges to the identity. This adds $Y\otimes I-I\otimes Y$ to the tangent. The inverse removes it. In the existence direction $G(u)=\exp((u-a)Y)$ works for an ordinary derivative. Thus for $p=2$ and any $Y$, existence with projective tangent $T^\circ+Y\otimes I-I\otimes Y$ is equivalent to existence for $T^\circ$, hence to the common table condition by Theorem~\ref{overlaps}.

For a character transfer $T$, start with $R(u,v)=e^{(u-v)T}$ and apply \hyperlink{display9}{the gauge formula} with $G(u)=e^{u^2 K}$. The derivative at zero is unchanged. The new value at $(t,0)$ is
$$I+tT+t^2(T^2/2+K\otimes I-I\otimes K)+O(t^3)$$
The coefficient of $t^3$ in the commutator of its placements is $[T_{12}+T_{23},K_2]$, since the original placements commute. Choose $K$ to interchange the constant character and a chosen nonconstant character and to annihilate the remaining basis vectors. On $e^{\otimes3}$ this commutator is $-2K_2e^{\otimes3}$. Hence nearby placements need not commute even for an analytic family. This gauge-equivalent example explains why Theorem~\ref{AC} specifies directions at every point. It does not produce a new integrability class.

\section{Power traces and commutators}

For the quotient transfer $T$ we have characterized the vanishing of $[T_{12},T_{23}]$. To measure its size we go back to the power traces. We use $n=N$ and the unnormalized Hilbert-Schmidt norm $\|\cdot\|_2$.

Let $\nu$ be the measure on rank-one projections obtained by averaging over the matrix and the uniform anchor and summing over the other column. Its mass is $n$. By Propositions~\ref{mean} and~\ref{tensor} we have
$$\int P\,d\nu(P)=I,\qquad T(X)=\int Tr(PX)P\,d\nu(P),\qquad T=\int P\otimes\bar P\,d\nu(P)$$
where $P$ runs through the column quotient projections. We distinguish the last $2$ expressions to make the action on matrices and the action on tensor factors explicit.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}\label{commweight}
Let $F_i$ be a Hilbert-Schmidt orthonormal eigenbasis of self-adjoint matrices for $T$ on $M_n(\mathbb C)$, with eigenvalues $\lambda_i$. Put $w_{ij}=\|[\bar F_i,F_j]\|_2^2$. Then
$$T=\sum_i\lambda_i F_i\otimes\bar F_i,\qquad \sum_j\lambda_j w_{ij}=2(1-\lambda_i)$$
where the first equality is in tensor coordinates.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Such a basis exists by restricting the self-adjoint map to the real space of self-adjoint matrices. The coefficients $p_i(P)=Tr(PF_i)$ are real and satisfy
$$\int p_i(P)p_j(P)\,d\nu(P)=\langle T(F_i),F_j\rangle_F=\lambda_i\delta_{ij}$$
Expanding $P=\sum_i p_i(P)F_i$ in the tensor integral gives the first identity. Applying the same expansion to $[\bar F_i,P]$ gives
$$\sum_j\lambda_jw_{ij}=\int\|[\bar F_i,P]\|_2^2\,d\nu(P)$$
For $X=\bar F_i$ the integrand is $2Tr(PX^2)-2Tr(PX)^2$ since $P$ has rank one. The first trace integrates to $\|X\|_2^2=1$. The second term uses $\langle T(X),X\rangle_F=\lambda_i$ since $T$ is real in matrix units. This proves the second identity.
\end{proof}

The middle tensor factor is the only one on which the adjacent copies of $T$ can fail to commute.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Trace bound]\label{bound}
For any ensemble of complex Hadamard matrices we have the identity
$$2Tr(T^3-T^4)-\|[T_{12},T_{23}]\|_2^2=\frac12\sum_{i,j}\lambda_i\lambda_j(\lambda_i-\lambda_j)^2w_{ij}$$
in the notation of Lemma~\ref{commweight}. In particular
$$\|[T_{12},T_{23}]\|_2^2\le2Tr(T^3-T^4)$$
with equality precisely when matrices belonging to distinct positive eigenspaces of $T$ commute with each other.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
By the tensor expansion we have
$$[T_{12},T_{23}]=\sum_{i,j}\lambda_i\lambda_j F_i\otimes[\bar F_i,F_j]\otimes\bar F_j$$
Orthogonality on the outer factors gives $\|[T_{12},T_{23}]\|_2^2=\sum_{i,j}\lambda_i^2\lambda_j^2w_{ij}$. By Lemma~\ref{commweight} and $w_{ij}=w_{ji}$ we also have
$$2Tr(T^3-T^4)=\sum_{i,j}\lambda_i^3\lambda_j w_{ij}=\frac12\sum_{i,j}\lambda_i\lambda_j(\lambda_i^2+\lambda_j^2)w_{ij}$$
Subtracting proves the formula. All summands in the difference are $\ge0$ by positivity of $T$. Since conjugation preserves each eigenspace, vanishing of the sum is exactly the stated commutation condition.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small

\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 47.}} Contribution of one mode to $\delta$ (blue) and to the trace bound (gold). The maxima occur at $1/2$ and $3/4$.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}[A lower bound from the second trace]
Put $\varepsilon_0=\inf_{U,W}\|\mathcal D(T_p)-U_R+W_L\|$ for any length and shift. Then
$$\delta\le\sqrt{n(n^2-1)/2}\,\|[T_{12},T_{23}]\|_2\le n\sqrt{2n(n^2-1)\varepsilon_0}$$
In particular the alternating trace norm defect in Theorem~\ref{alternate} at $p=2$ also bounds the homogeneous commutator from below.
\end{corollary}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Lemma~\ref{commweight} gives $2\delta=\sum_{i,j}\lambda_i\lambda_jw_{ij}$. For any self-adjoint $Y$ the sum $\sum_j\|[Y,F_j]\|_2^2$ is independent of the orthonormal basis by Parseval. Matrix units in an eigenbasis give $2n Tr(Y^2)-2(Tr\,Y)^2$. Set $Y=\bar F_i$ and sum over $i$. Using $\sum_i|Tr\,F_i|^2=n$ gives $\sum_{i,j}w_{ij}=2n(n^2-1)$. Apply Cauchy-Schwarz and the commutator expansion in the proof of Theorem~\ref{bound}.

For the second bound freeze the sites as in Lemma~\ref{freeze}. If the discrepancy is at most $t$, then for some $2$-site matrices $U',W'$ we get
$$\|D-U'_{23}+W'_{12}\|\le t,\qquad D=[T_{12}+T_{23},[T_{12},T_{23}]]$$
Compress to $e$ at site one and at site $3$ separately. Since $D$ vanishes in these restrictions, we get $\|U'-L\otimes I\|\le t$ and $\|W'-I\otimes M\|\le t$, where $L$ is the first-leg compression of $W'$ and $M$ the last-leg compression of $U'$. The first estimate gives $\|M-L\|\le t$, whence $\|D\|\le4t$. Apply Theorem~\ref{B} with $\|T_{12}\|_1=n^2$ and take the infimum.
\end{proof}

The same trace bound controls the fluctuations of the current in Theorem~\ref{ring}. At infinite temperature every state of an orthonormal basis has weight $n^{-L}$. Write $\tau_L=n^{-L}Tr$ for this average.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}[Current fluctuations]\label{currentvariance}
The total current has mean zero at infinite temperature and its variance per site satisfies
$$\frac{\tau_L(J_L^2)}L=\frac{\|[T_{12},T_{23}]\|_2^2}{n^3}\le\frac{2Tr(T^3-T^4)}{n^3}$$
for every $L\ge5$. This variance vanishes precisely for a common Fourier table.
\end{corollary}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
The trace of a commutator vanishes. Both partial traces of $T$ are $I$ by Proposition~\ref{tensor}, since summing the projections over a quotient basis gives $I$. Thus tracing $j_i$ over either outer site of its triple gives zero. For instance, tracing over the first site replaces $T_{12}$ by the identity on the second site.

Given $2$ distinct triples on the ring, the first has an outer site outside the second, since $L\ge5$. Tracing over this site gives $\tau_L(j_i j_k)=0$ for $i\ne k$. Only the $L$ equal terms remain. Taking the normalized trace on their $3$ sites gives the identity, and Theorems~\ref{bound} and~\ref{A} finish the proof.
\end{proof}

This relates measurements in $2$ spin models. Coupled copies of the classical array give the power traces of orders $3$ and $4$ from energy moments of orders $24$ and $32$. Their difference bounds the current fluctuations of a quantum ring of any length $L\ge5$. The program \texttt{current.py} compares the local and total currents on $5$ sites.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small

\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 48.}} On a $5$-site ring the supports of $j_0$ and $j_k$ for $k=1,2,3,4$ leave a blue endpoint outside the gold triple. Tracing there (violet) gives zero.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

We determine when these measurements give the exact variance.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{definition}
A sector of the quotient transfer is the range of a minimal projection in the fixed algebra $\mathcal F=\operatorname{Fix}T$.
\end{definition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

For a single character table all sectors are lines in the Fourier basis. For a general ensemble they are the smallest common blocks for the column quotient projections.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}\label{sectors}
The supported projections $P$ each lie in one sector. Within a sector $W$ they generate $\operatorname{End}(W)$ as an algebra and span the range of $T$ on that block as a vector space. The transfer kills the blocks between distinct sectors.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
By Proposition~\ref{graph}, $\mathcal F$ is the intersection of the quotient diagonal algebras. Thus $\mathcal F$ is commutative and consists of all matrices commuting with the supported projections. Since these have rank one, each is supported in one sector.

Within $W$ the lines of the projections span $W$ and are connected by chains of nonorthogonal lines. Otherwise the orthogonal projection onto the span of one component would be a proper nonzero subprojection in $\mathcal F$. Products along such chains give nonzero multiples of the rank-one maps between the endpoint lines. These maps span $\operatorname{End}(W)$.

The integral formula for $T(X)$ kills the blocks between sectors and preserves each $\operatorname{End}(W)$. The kernel on $W$ is the orthogonal complement of the supported projections there, since $\langle T(X),X\rangle_F$ is the integral of $|Tr(PX)|^2$. Self-adjointness gives the range assertion.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small

\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 49.}} Sectors in Fourier coordinates at order $8$. For subgroup sizes $1,2,4,8$, characters first nontrivial on the same subgroup form one block.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

It is therefore enough to analyze equality one sector at a time.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}\label{classification}
The bound of Theorem~\ref{bound} is attained precisely when, on each sector $W$, the restriction of $T$ to $\operatorname{End}(W)$ has at most one distinct eigenvalue in $(0,1)$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
By Lemma~\ref{sectors} all eigenmatrices for positive eigenvalues are block diagonal. The fixed matrices are scalar on each sector. Suppose each block has at most one distinct eigenvalue in $(0,1)$. Take eigenmatrices for distinct positive eigenvalues. On any given block at least one of them is scalar, possibly zero. Hence they commute, and Theorem~\ref{bound} gives equality.

Conversely, suppose there are $2$ distinct such eigenvalues on $W$ and equality holds. Generate a unital algebra $\mathcal B$ with one of these eigenspaces and $\mathcal C$ with the other positive eigenspaces on $W$. They are closed under adjoints and commute by Theorem~\ref{bound}. Together they contain the range of $T$ on $W$ and hence generate $\operatorname{End}(W)$ by Lemma~\ref{sectors}. Neither consists only of scalars.

For nonzero projections $E\in\mathcal B$, $F\in\mathcal C$ we must have $EF\ne0$. Indeed if $EF=0$, then
$$EbcF=cEFb=0\qquad(b\in\mathcal B,\ c\in\mathcal C)$$
and their products span $\operatorname{End}(W)$, an impossibility. Thus every eigenvalue of any self-adjoint $b\in\mathcal B$ occurs jointly with every eigenvalue of any self-adjoint $c\in\mathcal C$, by taking spectral projections.

Now choose a supported $P$ on $W$. It belongs to the range and so has the form $P=b+c$ with $b,c$ self-adjoint in the respective algebras. If both have at least $2$ distinct eigenvalues, their sums have at least $3$, impossible for a projection. If $b$ is scalar, then $P\in\mathcal C$, so every nonzero spectral projection of a self-adjoint element of $\mathcal B$ contains the line of $P$ by the preceding argument. This forces $\mathcal B$ to be scalar, again impossible. The other case is symmetric.
\end{proof}

The argument applies to other measurements as well. Choose a random orthonormal basis of $\mathbb C^n$ with line projections $P_1,\ldots,P_n$ and put
$$\nu=E\left(\sum_j\delta_{P_j}\right),\qquad T=E\left(\sum_j P_j\otimes\bar P_j\right)$$
so $T$ averages the projections onto the corresponding diagonal algebras.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}
If the measure $\nu$ is invariant under entrywise conjugation of the projections, the trace bound of Theorem~\ref{bound} and the equality criterion of Theorem~\ref{classification} hold for $T$. This includes every family of real orthonormal bases.
\end{corollary}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
We have $\int P\,d\nu(P)=I$ by completeness of each basis. The invariance gives $\bar T=T$ in matrix unit coordinates. These are the properties used in Lemma~\ref{commweight} and Theorem~\ref{bound}. The first quadratic form in the proof of Proposition~\ref{graph} identifies the fixed algebra with the intersection of the diagonal algebras on the support. Thus Lemma~\ref{sectors} and the proof of Theorem~\ref{classification} apply without change.
\end{proof}

For the quotient bases the required invariance follows by exchanging $\lambda$ and $\mu$ in Proposition~\ref{tensor}, since $\bar Q_{\lambda\mu}=Q_{\mu\lambda}$. The symmetry concerns the measure on lines and need not hold for the law of the whole basis.

Already a single complex basis can violate the bound. For $z=e^{\mathrm{i}\pi/4}$ take the eigenbasis of the self-adjoint unitary
$$F=\begin{pmatrix}0&\bar z\\
z&0\end{pmatrix}$$
Its line projections are $(I\pm F)/2$, so $T=(I\otimes I+F\otimes\bar F)/2$ satisfies $T^2=T$. But $\bar FF=-F\bar F$, and hence
$$[T_{12},T_{23}]=\frac14F\otimes[\bar F,F]\otimes\bar F,\qquad \|[T_{12},T_{23}]\|_2^2=2$$
whereas $2Tr(T^3-T^4)=0$.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.2pt]
\draw[black!33] (0,0) circle (.8);
\draw[black!30,thin] (-0.95,0) to (0.95,0);
\draw[black!30,thin] (0,-0.85) to (0,0.85);
\draw[glowgold,thick] (0,0) to (0.8,0);
\fill[glowgold] (0.8,0) circle (0.056);
\draw[glowblue,thick] (0,0) to (0.8,0);
\fill[glowblue] (0.8,0) circle (0.056);
\node[right] at (1.12,0.32) {$z=1$};
\node[right] at (1.12,-0.33) {$0$};
\draw[black!33] (4.2,0) circle (.8);
\draw[black!30,thin] (3.25,0) to (5.15,0);
\draw[black!30,thin] (4.2,-0.85) to (4.2,0.85);
\draw[glowgold,thick] (4.2,0) to (4.9391,-0.3061);
\fill[glowgold] (4.9391,-0.3061) circle (0.056);
\draw[glowblue,thick] (4.2,0) to (4.9391,0.3061);
\fill[glowblue] (4.9391,0.3061) circle (0.056);
\node[right] at (5.32,0.32) {$z=e^{\mathrm i\pi/8}$};
\node[right] at (5.32,-0.33) {$1$};
\draw[black!33] (8.4,0) circle (.8);
\draw[black!30,thin] (7.45,0) to (9.35,0);
\draw[black!30,thin] (8.4,-0.85) to (8.4,0.85);
\draw[glowgold,thick] (8.4,0) to (8.9657,-0.5657);
\fill[glowgold] (8.9657,-0.5657) circle (0.056);
\draw[glowblue,thick] (8.4,0) to (8.9657,0.5657);
\fill[glowblue] (8.9657,0.5657) circle (0.056);
\node[right] at (9.52,0.32) {$z=e^{\mathrm i\pi/4}$};
\node[right] at (9.52,-0.33) {$2$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 50.}} The phases $z,\bar z$ on the unit circle. The squared commutator norm is $|z^2-\bar z^2|^2/2$, although the trace bound is always zero.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\section{Equality, examples and limitations}

For the Fourier and Walsh families we can test the trace bound directly on eigenmatrices. In the notation of Theorem~\ref{bound} write
$$\Delta(T)=2Tr(T^3-T^4)-\|[T_{12},T_{23}]\|_2^2$$
so $\Delta(T)\ge0$.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}\label{traceexamples}
Every layered Fourier transfer has $\Delta(T)=0$. This also holds for the ordinary Walsh family, with
$$\|[T_{12},T_{23}]\|_2^2=2(1-1/m)^3$$
For the switched Walsh family we have $\Delta(T)>0$ for every $m\ge4$.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
The fixed matrices commute with the supported projections, hence with the range of $T$. For the layered transfer it remains to compare distinct eigenvalues in $(0,1)$. On a color $D+K_{k-1}$ the eigenmatrices in the proof of Theorem~\ref{a} have entries
$$F_{xc}=\chi(x)\psi(x-c-D)\qquad(x-c\in D+K_{k-1})$$
and vanish outside this coset of differences. Here $\chi$ is a character of $X$ and $\psi$ a character of $K_{k-1}$. For the eigenvalue $|K_j|/N$ the first nontrivial restriction of $\psi$ is to $K_j$, and $\chi|_{K_j}=1$. Applying $F$ to a character $\gamma$ gives
$$F\gamma=\begin{cases}
|K_{k-1}|\overline{\gamma(D)}\,\chi\gamma & \gamma|_{K_{k-1}}=\psi\\
0 & \text{otherwise}
\end{cases}$$
In the first case $\gamma$ and $\chi\gamma$ both have first nontrivial restriction at level $j$. Thus matrices belonging to distinct intermediate eigenvalues act on orthogonal Fourier subspaces. Apply Theorem~\ref{bound}.

For the ordinary Walsh family the only intermediate eigenvalue is $1/m$ by Proposition~\ref{ordinary}. Since $Tr(T)=m^2$ and the fixed space has dimension $2m-1$, its multiplicity is $m(m-1)^2$. Substituting in the equality gives the formula.

For the switch choose $\delta\notin\{0,h\}$ and write $a(i)=a_\delta(i)$ as in Lemma~\ref{cross}. The side-antisymmetric matrices of Lemma~\ref{labels} have the form
$$(F_u)_{ib,lc}=u(a(i))(\mathbf 1_{l=i+\delta}-\mathbf 1_{l=i+\delta+h})$$
Take the positive leading eigenfunction $u$ on the occupied labels, with $u(1)=u(-1)$, and the contrast $v(x)=x$. Their eigenvalues are $\rho(M)$ and $2/m^2$ and are distinct, including at $m=4$ where they are $7/8,1/8$.

Translation by $h$ preserves $a(i)$ and translation by $\delta$ reverses its sign. Thus $F_u$ is real symmetric and $F_v$ real skew-symmetric. Direct multiplication gives
$$F_uF_v=-F_vF_u,\qquad (F_uF_v)_{sb,sb}=-2m u(1)$$
for any $b\in G$. In particular $F_u$ and $\mathrm{i}F_v$ are self-adjoint eigenmatrices with nonzero commutator. Theorem~\ref{bound} gives strict inequality.
\end{proof}

For $16$ sites the program \texttt{check\_XIII.py} gives the exact comparison
$$\begin{array}{|l|c|c|c|}\hline
\text{Family}&\|[T_{12},T_{23}]\|_2^2&2Tr(T^3-T^4)&\Delta(T)\\
\hline
\text{Ordinary Walsh}&27/32&27/32&0\\
\text{Layered on the switched chain}&185/256&185/256&0\\
\text{Switched Walsh}&379/512&529/512&75/256\\
\hline
\end{array}$$
The last $2$ transfers have the same fixed algebra. By Corollary~\ref{currentvariance}, their current variances per site are $185/(256\cdot16^3)$ and $379/(512\cdot16^3)$. Thus the switched family has larger current fluctuations even though the same spin correlations survive repeated reconstruction.

The common Fourier criterion concerns a prescribed derivative. In a spin Hamiltonian we may also change the energy scale and the origin of energy.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}
Let $S=\alpha I+\beta T$ with $\alpha,\beta\in\mathbb R$ and $\beta\ne0$. Then $S$ is a local derivative of a regular additive solution exactly when $T$ is. The same equivalence holds for commutation of adjacent copies and for the cubic condition.
\end{proposition}

\begin{proof}
The change of solutions and its inverse are
$$R_S(u)=e^{\alpha u}R_T(\beta u),\qquad R_T(u)=e^{-\alpha u/\beta}R_S(u/\beta)$$
The exponential factors have the same product on the $2$ sides. Moreover $[S_{12},S_{23}]=\beta^2[A,B]$ and $D(S)=\beta^3D(T)$, so the cubic witness is multiplied by $\beta^3$.
\end{proof}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

This invariance does not extend to idempotence or the constant braid equation. In Proposition~\ref{distinction}, $P\otimes I$ is a projection satisfying the braid equation, whereas $I+P\otimes I$ has neither property.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|}\hline
\textcolor{glowblue}{$\beta$} & \textcolor{glowblue}{Bond $S$} & \textcolor{glowblue}{Local current} & \textcolor{glowblue}{Cubic term} & \textcolor{glowblue}{Current variance}\\\hline
$-1$ & $\alpha I-T$ & $j_i$ & $-D(T)$ & $V$\\
$2$ & $\alpha I+2T$ & $4j_i$ & $8D(T)$ & $16V$\\
\hline\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 13.}} Changing the energy scale. Here $V=\tau_L(J_L^2)/L$ is the variance per site for the original interaction at infinite temperature.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}
If a quotient transfer satisfies $\dim\operatorname{Fix}T<n$, it cannot be the derivative of a regular additive solution. This applies to every layered chain with $b\ge2$ and to both Walsh families.
\end{corollary}

\begin{proof}
By Theorem~\ref{A} such a derivative would be a projection. Its fixed dimension would then be $Tr(T)=n$ by Proposition~\ref{mean}. The strict inequality follows for the stated families from Proposition~\ref{dimcolor} and Theorems~\ref{a} and~\ref{b}.
\end{proof}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

Even a mixture of $2$ character tables can fail the criterion.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}\label{mixture}
Let $F$ be the Fourier table of $\mathbb Z_4$ and $W$ the Walsh table of $\mathbb Z_2^2$ in binary order. For $0<t<1$ the transfer
$$T=tT_2(F)+(1-t)T_2(W)$$
does not satisfy the equivalent conditions of Theorem~\ref{A}, although each endpoint does.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Using the constant columns as anchors gives the quotient vectors
$$u=\frac12(1,\mathrm{i},-1,-\mathrm{i}),\qquad v=\frac12(1,1,-1,-1)$$
from $F$ and $W$, respectively. Since $|\langle u,v\rangle|=1/\sqrt2$, their rank-one projections do not commute. Both tables belong to the support, so Lemma~\ref{slicespan} excludes commutation. Each endpoint passes by Proposition~\ref{plain}.
\end{proof}

The program \texttt{check\_XIII.py} verifies the case $t=1/2$ with integer arithmetic. We can follow the current over the whole interval. The $2$ endpoint projections are the averages on the classes of cyclic difference and binary sum, respectively. Their ranges share $3$ dimensions. Indeed, the diagonal and the pairs of cyclic difference $2$ form common classes. Each of the $2$ remaining cyclic classes meets each of the $2$ remaining binary classes in $2$ pairs. The contrasts of the latter classes are therefore orthogonal to the cyclic ones. Thus the positive eigenvalues of $T$ are $1,1,1,t,1-t$.

Put $q=t(1-t)$. Since the pure commutators vanish, the commutator is $q$ times the sum of the $2$ mixed commutators. For an explicit count, index a row by $(i,j,k)$. In the product of the cyclic projection on sites $1,2$ and the binary projection on sites $2,3$ the entry in column $(u,v,w)$ is $1/16$ if
$$v=(j+u-i)\mathbin{\oplus}k\mathbin{\oplus}w$$
and zero otherwise, where $+,-$ are cyclic and $\oplus$ is binary addition. Interchanging the $2$ group laws gives the other product. Subtract the transposes, as in \texttt{pictures.py}. Running through the $4$ values of each index gives zero rows for $i,k$ of the same parity. Each of the other $32$ rows has $4$ entries $1/8$ and $4$ entries $-1/8$. Hence
$$\|[T_{12},T_{23}]\|_2^2=4q^2,\qquad 2Tr(T^3-T^4)=2q(1-2q)$$
so the difference is $2q(1-2t)^2$. Among the mixtures with both weights positive only the equal mixture attains the bound of Theorem~\ref{bound}.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small

\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 51.}} The $64$ by $64$ matrix has $128$ entries of each sign, blue for $+1$ and gold for $-1$. The solid curve is $64$ times the current variance per site. It meets the dashed bound at equal weights and at the pure tables.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

In particular the exclusions from the fixed dimensions above persist for one projective tangent at any length and shift, by Theorem~\ref{overlaps} and Lemma~\ref{freeze}. Commutation of the original Hadamard matrices in \cite{CommNine} is different from commutation on the overlapping tensor legs. The complete tensor and its site ordering enter the criterion. Theorems~\ref{overlaps} and~\ref{AC} treat $2$ spectral variables. Singular normalizations, general auxiliary spaces without a reducing subspace and other Hamiltonians with the same fixed space remain outside these results. The spectrum alone gives no such classification of lattice spin models.

\smallskip
\noindent\textit{The common table at small defect.} Return to the pair transfer $T$ of a law on tables of order $n$ and its defect $\delta=Tr(T-T^2)$. For an abelian character table $F$ with a fixed site labeling put
$$d(H,F)=\frac1n\min_{a,b,\pi}\|H-\operatorname{diag}(a)F_\pi\operatorname{diag}(b)\|_2$$
using unnormalized Hilbert-Schmidt norm, row and column phases $a,b$ and a permutation $\pi$ of the columns. We estimate the mean squared distance to a single such table. Stability of approximate group representations is studied for example in \cite{GH}. Here we must first recover the multiplication law. The program \texttt{rounding.py} tests the finite steps on deformations.

Write $D_j(H)=\sum_i Q_{ij}\otimes\overline{Q_{ij}}$ for the anchor projection and $c(D,E)=n-Tr(DE)=\|D-E\|_2^2/2$ for the cost of comparing $2$ such projections. For a table $H_*$ and anchor $\alpha$ put $D_j=D_j(H_*)$,
$$S=\frac1n\sum_j c(D_j,D_\alpha),\qquad R_0=E_{H,b}\,c(D_b(H),D_\alpha)$$
where $H$ has the original law and $b$ is uniform. Choose $H_*,\alpha$ with $S+R_0\le2\delta$. Indeed averaging over an independent anchored draw gives $E(R_0)=\delta$ and
$$E(S)=n-E\|T_2(H_*)\|_2^2\le n-\|T\|_2^2=\delta$$
by convexity. We shall keep the total error in addition to controlling the worst quotient.

Write $\|u\|_{\rm av}^2=n^{-1}\sum_x |u(x)|^2$ for functions on the sites. For columns $h_i$ of $H_*$ write $u_{ij}=h_i/h_j$ and $v_i=u_{i\alpha}$. For each $i,j$ choose $r(i,j)$ maximizing $a_{ik}^{(j)}=|n^{-1}\sum_x u_{ij}(x)\overline{v_k(x)}|^2$ over $k$. For fixed $j$ this matrix is doubly stochastic, and
$$\sum_i(1-a_{i,r(i,j)}^{(j)}) \le\sum_i(1-\sum_k(a_{ik}^{(j)})^2)=c(D_j,D_\alpha)$$
Dephase every $v_i$ at the same site $x_0$ by putting $f_i=v_i/v_i(x_0)$. For a uniform $x_0$, the expectation of $e_{ij}^2=\|f_i/f_j-f_{r(i,j)}\|_{\rm av}^2$ is $2(1-a_{i,r(i,j)}^{(j)})$, by expanding the square. Fix $x_0$ with $\sum_{i,j}e_{ij}^2\le 2nS\le 4n\delta$.

Assume $\delta<1/2048$ and put $\rho=8\sqrt\delta$. Every quotient $f_i/f_j$ lies within $\rho$ of some $f_k$ in $\|\cdot\|_{\rm av}$. For $i=j$ this follows from $f_\alpha=1$. For $i\ne j$ retain those intermediate indices $m$ with $e_{im}<1/\sqrt2$. More than $3n/4$ remain since at most $16n\delta$ are discarded. On this set $r_m=r(i,m)$ is injective. Indeed the functions $f_i/f_m$ for distinct $m$ are at distance $\sqrt2$, ruling out the same approximation. Put $s_m=r(j,m)$. Since the rows $i,j$ of the error array are disjoint and the pairs $(r_m,s_m)$ are distinct,
$$\sum_{m\ {\rm retained}}(e_{im}^2+e_{jm}^2+e_{r_m,s_m}^2)\le16n\delta$$
Choose a retained $m$ minimizing the summand. Comparison first with $f_{r_m}/f_{s_m}$ and then with $f_{r(r_m,s_m)}$ gives squared error at most $3$ times the minimum summand, hence at most $3(16n\delta)/(3n/4)=64\delta$. Here multiplication by unimodular functions and inversion on them are isometries.

Approximate $1/f_j$ first, then divide $f_i$ by that approximation. Thus $f_i f_j$ lies within $2\rho$ of one function, unique since $8\rho<\sqrt2$. Denote its index by $i*j$. This operation is commutative with identity $\alpha$. The $2$ associations of $3$ factors give functions within $8\rho$ of each other by comparison with the pointwise product. Hence associativity holds. Cancellation follows by comparing products with a common factor, with error at most $4\rho$. The cancellative translations on this finite set are bijective, so the indices form an abelian group.

The recovered division table gives mean squared multiplication error at most $2S/n$. Indeed each $f_i/f_j$ lies within $2\rho$ of $f_{i*j^{-1}}$, by multiplying the latter by $f_j$. The latter index is therefore the unique closest one. Even when $r(i,j)$ differs, the error of this choice is bounded by $e_{ij}$. Multiplication and division errors have the same total by the bijective change of variables $k=i*j^{-1}$ with $j$ fixed.

\smallskip
\noindent\textit{Recovering rows and matching the law.} For each site $x$ put $g_x(i)=f_i(x)$ and $d_x^2=E_{i,j}|g_x(i)g_x(j)-g_x(i*j)|^2$, for independent uniform indices. We have $E_x d_x^2\le 2S/n$. With normalized Fourier coefficients, character orthogonality gives
$$1-d_x^2/2 =\operatorname{Re}E_{i,j}g_x(i)g_x(j)\overline{g_x(i*j)} =\sum_\chi|\widehat g_x(\chi)|^2\operatorname{Re}\widehat g_x(\chi)$$

The matrix of squared Fourier coefficients is doubly stochastic because the normalized rows and normalized characters are orthonormal bases. Any doubly stochastic matrix is a convex combination of permutations. Indeed each subset of rows has at least as many neighboring columns in the positive support, by the sums. A maximal-size matching must cover every row. Otherwise start from an unmatched row and explore alternating paths. A free column would augment the matching, while in its absence all reachable columns are matched to reachable rows distinct from the initial one, contradicting the neighbor count. Subtract the minimum selected entry times the permutation, renormalize if necessary, and iterate with strictly smaller support.

Assign each row its character by a permutation in this decomposition. The average cost of all permutations with these weights, for the squared normalized Euclidean distance averaged over rows, is exactly $E_x d_x^2$ by the displayed formula. Hence one fixed site labeling gives a dual character table $F$ at squared normalized distance at most $2S/n$ from $H_*$ up to phases.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small

\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 52.}} A doubly stochastic matrix, scaled by $4$. The $2$ assignments have probabilities $3/4$ and $1/4$, respectively.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

For any other anchored draw $D_b(H)$ use the squared overlaps $a_{ik}$ between its basis and that of $D_\alpha$ in the same assignment argument. With phases aligned, the cost for one column is $2-2\sqrt{a_{ik}}\le 2(1-a_{ik})$. Thus one permutation gives squared normalized distance at most
$$\frac2n\sum_{i,k}a_{ik}(1-a_{ik})=\frac2n c(D_b(H),D_\alpha)$$
between the anchored tables. Anchoring multiplies rows by phases. Composing alignments by these isometries and squaring the triangle inequality gives
$$E\,d(H,F)^2\le\frac4n(S+R_0)\le\frac{8\delta}{n}$$
when $\delta<1/2048$. For larger $\delta$ use the bound $2$ from an overall phase, giving $4096\delta$ in all cases. For an atom of mass $w>0$ any of the mean bounds divided by $w$ applies to its squared distance. In particular the linear estimate for small $\delta$ in Section~\ref{fouriercrit} gives a bound $128(m^2-1)\varepsilon_p/n$ when $\delta<1/2048$.

\smallskip
\noindent\textit{A lower bound for every law.} For any law and any fixed character table $F$ let $D_F$ be its common anchor projection, independent of the anchor. For fixed $H$ choose minimizing phases and column permutation of $F$ to obtain $F'$, which still has projection $D_F$. Put $E_{xi}=H_{xi}\overline{F'_{xi}}$ and $c_{ij}=\langle q_{ij}(F'),q_{ij}(H)\rangle$. Then
$$\frac1{n^2}\sum_{i,j}c_{ij} =\frac1n\sum_x\left|\frac1n\sum_i E_{xi}\right|^2 \ge \left(\frac1{n^2}\sum_{x,i}\operatorname{Re}E_{xi}\right)^2 =\left(1-\frac{d(H,F)^2}2\right)^2$$
The trace of the product of $2$ anchor projections is the sum of all fourth powers of overlaps. Retain just corresponding lines and average in the anchor $j$. For the projection $D_j(H)$ at anchor $j$ this gives
$$\frac1n E_{j}{Tr}(D_j(H)D_F) \ge \frac1{n^2}\sum_{i,j}|c_{ij}|^4 \ge \left(1-\frac{d(H,F)^2}2\right)^8$$
by convexity. The bounds $0\le d(H,F)^2\le2$ follow by allowing at least an overall phase. Average over $H$ and apply convexity once more. The upper bound follows by Cauchy-Schwarz since ${Tr}\, T^2=n-\delta$ and ${Tr}\, D_F^2=n$. We obtain
\hypertarget{display10}{}
$$\left(1-\tfrac12E\,d(H,F)^2\right)^8 \le {Tr}(TD_F)/n\le\sqrt{1-\delta/n}$$

By concavity, $(1-\delta/n)^{1/16}\le1-\delta/(16n)$, so the $2$ bounds together give
$$\frac{\delta}{8n}\le\min_F E\,d(H,F)^2\le\frac{8\delta}{n}$$
for $\delta<1/2048$. The lower bound holds without restriction on $\delta$ and the general upper bound is $\min(2,4096\delta)$.

\smallskip
\noindent\textit{Sharpness at a character table.} How much of a small change of the junctions can we read from the trace defect? Fix the order $n$ and a labeled character table $F$. For a single matrix put $r=d(H,F)$ and $T_H=T_2(H)$. We claim that
$$Tr(T_H-T_H^2)=8nr^2+O_n(r^4)$$
as $r$ tends to zero. The normalization of the distance is important here.

Multiplying rows and columns by phases and permuting columns leaves $T_H$ unchanged. After a minimizing alignment write $H_{xi}=F_{xi}e^{\mathrm i\theta_{xi}}$ with $|\theta_{xi}|=O_n(r)$. Varying one row or column phase at a time gives
$$\sum_i\sin\theta_{xi}=0,\qquad \sum_x\sin\theta_{xi}=0$$
so every row and column sum of $\theta$ is $O_n(r^3)$. Moreover $\sum_{xi}\theta_{xi}^2=n^2r^2+O_n(r^4)$.

On the support of $D_F$ we have $x-c=y-z$. For these entries put $u_i=\theta_{xi}-\theta_{ci}-\theta_{yi}+\theta_{zi}$. By Proposition~\ref{entry},
$$n(T_H)_{xc,yz}=\left|\frac1n\sum_i e^{\mathrm i u_i}\right|^2
=1-\frac1n\sum_i u_i^2+O_n(r^4)$$
since the squared modulus is the average of $\cos(u_i-u_j)$ and the mean of the $u_i$ is $O_n(r^3)$. Off this support the unperturbed character sum vanishes, so the squared overlap is $O_n(r^2)$. In particular $\|T_H-D_F\|_2=O_n(r^2)$.

There are $n^3$ choices of $x,c,y$, with $z=y-x+c$. Any $2$ of the $4$ positions run uniformly over all ordered pairs. Thus for fixed $i$ the sum of any cross product in $u_i^2$ is, up to its sign and coefficient, $n(\sum_x\theta_{xi})^2$. The $4$ squares give
$$n-Tr(T_HD_F)=\frac{4n^2}{n^3}\sum_{xi}\theta_{xi}^2+O_n(r^4)
=4nr^2+O_n(r^4)$$
because the nonzero entries of $D_F$ are $1/n$. For the transfer $T=E\,T_H$ of a law we have the exact identity
$$\delta=2\big(n-Tr(TD_F)\big)-\|T-D_F\|_2^2$$
since $D_F$ is a projection and both traces are $n$. Averaging the preceding estimates and using $\|E(T_H-D_F)\|_2^2\le E\|T_H-D_F\|_2^2$ gives
$$\delta=8n E\,d(H,F)^2+O_n\big(E\,d(H,F)^4\big)$$
for laws supported near the same labeled $F$. The error is of smaller order than the main term when the maximum distance on the support tends to zero. For a single table choose a closest $F$. The upper bound just proved gives $r^2\le 8\delta/n$ for small $\delta$, and there are only finitely many labeled character tables at fixed order. We conclude that
$$\min_F d(H,F)^2=\frac{\delta}{8n}+O_n(\delta^2)$$
as $\delta$ tends to zero.

\smallskip
\noindent\textit{Four sites.} To see that the constant is attained in the limit, use binary pairs and put
$$F_{ab,uv}=(-1)^{au+bv},\qquad H_{ab,uv}=F_{ab,uv}\exp\big(\mathrm i t(-1)^{a+v}\big)$$
for $0\le t\le 1/16$. Rows with different first bits are orthogonal by summation over $u$. For equal first bits the phases cancel. The entrywise quotient is
$$(\cos t)\mathbf 1\mathbf 1^t+\mathrm i(\sin t)\xi\eta^t,\qquad \xi_{ab}=(-1)^a,\quad \eta_{uv}=(-1)^v$$
where $\xi,\eta$ are orthogonal to the constant vector. The operator norm of this quotient is $4\cos t$, attained on the constant vector. Thus even with row and column phases the largest real overlap with $F$ in the given column order is $16\cos t$.

For any other character table in any column order, either phases identify it with $F$ or some $2$ by $2$ cross ratio differs. Indeed the ratios involving the first row and column determine the table after dephasing. Distinct fourth roots are at distance at least $\sqrt2$. Telescoping the $4$ factors bounds the change in a ratio by twice the Hilbert-Schmidt distance. Hence the other orbits are at normalized distance at least $\sqrt2/8$ from $F$, greater than $2t$. The triangle inequality now gives
$$\min_{F'}d(H,F')^2=2-2\cos t$$
since $\sqrt{2-2\cos t}\le t$.

In $4T_H$ summation over $u$ requires even parity of the first bits of $x,c,y,z$. Only the patterns $(a,1-a,1-a,a)$ leave a phase. Summing over $v$ gives $\cos^2(4t)$ for even parity of the second bits and $\sin^2(4t)$ for odd parity, each on $16$ entries. The other $6$ allowed patterns each give $8$ entries equal to one and $8$ zeros. Thus
$$\delta=4-\big(3+\cos^4(4t)+\sin^4(4t)\big)=\frac12\sin^2(8t)$$
and $4\min_{F'}d(H,F')^2/\delta$ tends to $1/8$ as $t$ decreases to zero. The program \texttt{rounding.py} checks the defect directly from the row quotients.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small

\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 53.}} The Walsh array on $4$ sites. Blue and gold mark the junctions turned through $t$ and $-t$. The ratio on the right approaches the dashed line at $1/8$. The value at zero is given by continuity.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\smallskip
\noindent\textit{Separation from a common table.} We next compare the commuting families with every possible labeling of a character table. The overlap estimate reduces this question to the second moment of the transfer.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}[Separation for commuting families]
Use $m$ again for the Walsh side, $n=m^2$. For the ordinary and switched laws of Section~\ref{walshsection}, uniformly over comparison tables $F$,
$$\lim_{m\to\infty}E\,d(H,F)^2=2,\qquad \frac{Tr(T^2)}{n}=\frac3m+O(m^{-3/2})$$
The first limit also holds for the layered Fourier law on the switched chain.
\end{corollary}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
For the ordinary law Proposition~\ref{ordinary} gives
$$\delta=\frac{(m-1)^3}{m},\qquad \frac{Tr(T^2)}{n}=1-(1-1/m)^3$$
For $2$ tables $H,H'$ with the same anchor $j$ the preceding fourth-power overlap estimate applies before averaging over $H$, without phase optimization. In detail the same computation with $F'$ replaced by $H'$ yields
$$E_j Tr(D_j(H)D_j(H'))/n\ge (1-\|H-H'\|_2^2/(2n^2))^8$$
by squaring the real part of the mean entrywise ratio. Couple the $2$ Walsh laws by identical phases. Only $4$ blocks of size $m$ by $m$ can change, so $\|H-H'\|_2^2/n^2\le16/m^2$. By Jensen's inequality for the squared Hilbert-Schmidt norm,
$$n^{-1}\|\mathcal T_{\rm sw}-\mathcal T_{\rm ord}\|_2^2\le2(1-(1-8/m^2)^8)\le128/m^2$$
The triangle inequality for the normalized Hilbert-Schmidt norms, followed by squaring, gives the second assertion. For the layered law on the switched chain there are $m+1$ fixed dimensions and all other eigenvalues are at most $2/m$. Thus $Tr(T^2)/n\le(m+1)/n+2/m$. In each case \hyperlink{display10}{the overlap estimate} and the upper bound $2$ complete the proof.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small

\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 54.}} The ordinary Walsh law on $m^2$ sites. Each step doubles $m$. The $2$ quantities sum to one, and $Tr(T^2)/n$ falls below $1/10$ at $m=32$.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

Thus both a gap tending to zero and a gap tending to one are compatible with asymptotically maximal mean separation from any single character table. We next show why dimension matters in the comparison with a cubic residual.

\smallskip
\noindent\textit{Permuting the sites.} The effect of permutations can be computed before averaging over the anchor. Let $n\ge3$ and fix one anchor of a complex Hadamard matrix of order $n$. Write its normalized quotient basis as $(e,q_1,\ldots,q_{n-1})$, with $e=\mathbf1/\sqrt n$. Multiply each basis vector by a phase to make its first entry positive. Put
$$P=ee^*,\qquad \Pi=I-P,\qquad c=\sum_{j=1}^{n-1}|q_j^tq_j|^2$$
where the transpose involves no conjugation. Average the diagonal reconstruction in this basis over the $n!$ permutations of the sites. Denote the resulting operator by $T_0$. An additional uniform average over the anchor gives the pair transfer of the law of row permutations by Proposition~\ref{mean}.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Permuting one quotient basis]\label{permute}
On the self-adjoint matrices annihilating $e$, the average $T_0$ fixes $\Pi$ and vanishes on the space of dimension $n-1$ given by
$$\mathcal K=\{\Pi\operatorname{diag}(v)\Pi:v\in\mathbb R^n,\ \textstyle\sum_i v_i=0\}$$
The complement of $\mathbb R\Pi+\mathcal K$ consists of the matrices with zero diagonal. On its real symmetric and imaginary skew-symmetric parts the respective eigenvalues are
$$\lambda_+=\frac{n-3+c}{n(n-3)},\qquad\lambda_-=\frac{n-1-c}{(n-1)(n-2)}$$
with dimensions $n(n-3)/2$ and $(n-1)(n-2)/2$. Omit the first part for $n=3$. The kernel on this space of self-adjoint matrices annihilating $e$ equals $\mathcal K$ precisely when the original matrix is not equivalent to a real Hadamard matrix.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Every permuted basis fixes $\Pi$ under diagonal reconstruction. The matrix $\Pi\operatorname{diag}(v)\Pi$ with $\sum_i v_i=0$ has diagonal $(1-2/n)v$. Its readings vanish since $e$ is in its kernel and each other basis vector is flat and orthogonal to $e$. This proves the dimension and kernel assertions for the subspace $\mathcal K$. Pairing a self-adjoint matrix annihilating $e$ with $\Pi\operatorname{diag}(v)\Pi$ reads the scalar product of its diagonal with $v$. Allowing constant $v$ as well gives the assertion about the complement. The real symmetric matrices on $e^\perp$ have dimension $n(n-1)/2$, from which we remove $n$ dimensions. The imaginary part is skew-symmetric on $e^\perp$, giving the other dimension.

Being self-adjoint, $T_0$ preserves the complement. For $M$ in this complement and $i\ne j$, the entry $(T_0M)_{ij}$ is unchanged if we average $M$ over all permutations fixing $i,j$. This average is determined by $M_{ij},M_{ji}$. Indeed the entries from $i$ to the remaining sites all become $-M_{ij}/(n-2)$ by the row sum, and likewise for the other rows and columns through $i,j$. The remaining off-diagonal entries are all equal and fixed by the total sum. Thus on each of our $2$ parts the output entry depends linearly on just one real number. Swapping $i,j$ conjugates the output entry. The input pair stays unchanged in the symmetric case and changes sign in the skew case. The output is therefore real and purely imaginary, respectively. Permutation invariance makes the multiplier independent of $i,j$.

It remains to compute the traces. For $q=q_j$ the projector $R=qq^*$ satisfies $\langle R,\bar R\rangle=|q^t q|^2$. The real part of $R$ has constant diagonal, and subtracting $\Pi/(n-1)$ makes the diagonal zero. Thus the squared norms of the $2$ projections of $R$ are
$$\frac{1+|q^tq|^2}{2}-\frac1{n-1},\qquad \frac{1-|q^tq|^2}{2}$$
respectively. Since diagonal reconstruction on this space is the sum of the orthogonal projections onto the lines spanned by the $q_jq_j^*$, summing over $j$ gives the traces. Division by the dimensions proves the formulas. For $n=3$ the first trace vanishes, forcing $c=0$.

Finally $c=n-1$ exactly when every $q_j$ is real up to phase, by equality in the triangle inequality. The positive first entries then make the whole basis real. Passing to the quotient basis only changes row and column phases and normalization. Conversely a matrix equivalent to a real one has real column quotients up to phase. The formulas now give the kernel criterion.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small

\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 55.}} $3$ modes of the permuted cyclic table at order $4$, with their eigenvalues. Multiply the last matrix by $\mathrm i$. Blank entries are zero.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

After complexification the same decomposition holds on $\operatorname{End}(W)$ for $W=e^\perp$. On the other sectors the average fixes $P$ and kills both mixed spaces. For a character table $F_G$ each anchor gives the same $c$, namely the number of nonzero characters $j$ with $2j=0$. Thus $c=n-1$ for Walsh tables and $c=0$ in odd order.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|}\hline
\textcolor{glowblue}{Group} & \textcolor{glowblue}{$\mathbb Z_2^2$} & \textcolor{glowblue}{$\mathbb Z_4$} & \textcolor{glowblue}{$\mathbb Z_5$} & \textcolor{glowblue}{$\mathbb Z_8$}\\\hline
$c$ & $3$ & $1$ & $0$ & $1$\\
$\lambda_+$ & $1$ & $1/2$ & $1/5$ & $3/20$\\
$\lambda_-$ & $0$ & $1/3$ & $1/3$ & $1/7$\\
\hline\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 14.}} After permuting the sites, symmetric and skew modes can decay at different rates. The Walsh basis misses the entire skew part.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\smallskip
\noindent\textit{A permuted real character table.} Let $n=2^k\ge4$ and choose a uniform row permutation of the Walsh table. Write $P_\Omega$ for the projection onto the line of $\Omega_W$. Each anchored basis consists of $e$ and $m=n-1$ balanced sign vectors. In the average each nonconstant column is $x=\sigma/\sqrt n$ with $\sigma$ uniform among sign lists of sum zero. Thus
$$T=P\otimes P+m\,E\,|x\otimes x\rangle\langle x\otimes x| =P\otimes P+P_\Omega+\lambda P_{\mathcal U}, \qquad \lambda=\frac{2(n-2)}{n(n-3)}$$
where $\mathcal U$ consists of vectorized complex symmetric matrices with zero diagonal and zero row sums, and $P_{\mathcal U}$ is its orthogonal projection.

The second equality is Theorem~\ref{permute} at $c=n-1$. For a direct moment proof first observe $xx^t-\Pi/m\in\mathcal U$. The line of $\Omega_W$ is fixed by $T$ and perpendicular to $\mathcal U$. For distinct indices, exchangeability gives
$$c=E\,\sigma_i\sigma_j=-1/(n-1),\qquad d=E\,\sigma_i\sigma_j\sigma_l\sigma_h=3/((n-1)(n-3))$$
Multiply the zero sum by a single sign or by $3$ distinct signs and take expectations to obtain $1+(n-1)c=0$ and $3c+(n-3)d=0$. For $Z\in\mathcal U$ the diagonal of $E xx^t Zxx^t$ vanishes since $E xx^t=\Pi/m$ and ${Tr}\, Z=0$. In the $(a,b)$ entry with $a\ne b$, split the ordered pairs of indices of $Z$ according to whether both, one or none lie in $\{a,b\}$. Their respective sums are $2Z_{ab}$, $-4Z_{ab}$ and $2Z_{ab}$ by the zero row sums and symmetry. The weighted sum for $m E xx^t Zxx^t$ is
$$m n^{-2}(2-4c+2d) Z_{ab}=\lambda Z_{ab}$$
All remaining vectors are orthogonal to the ranges in the displayed average. This proves the spectral formula. Since ${Tr}\, T=n$, we have $\delta=(n-2)(1-\lambda)$, giving the asserted distance limit by \hyperlink{display10}{the overlap estimate}. More explicitly, $T$ is bounded above by $\lambda I+(1-\lambda)(P\otimes P+P_\Omega)$. Thus ${Tr}(TD_F)\le 2+(n-2)\lambda$, whence
$$E\,d(H,F)^2\ge 2-2\left(\frac{2+(n-2)\lambda}{n}\right)^{1/8}$$

On $W^{\otimes3}$ the product $(P_\Omega)_{12}(P_\Omega)_{23}$ has norm $1/m$. Indeed projecting $w_a\otimes\Omega_W$ onto the first entangled line gives $\Omega_W\otimes w_a/m$. On other sectors the $2$ copies of $P\otimes P+P_\Omega$ commute. The commutator of the adjacent copies of this latter projection therefore has norm at most $2/m$. Perturbing each copy by at most $\lambda$ changes the commutator by at most $4\lambda$ since the original and the perturbed matrices are contractions. Finally $\|{\mathcal D}(T)\|\le4\|[T_{12},T_{23}]\|$. This proves that the raw cubic residual can tend to zero despite asymptotically maximal mean separation.

The raw residual concerns the stated matrix norm with the normalization in the cyclic formula. For $n=2^k\ge8$, the transfer has gap $1-\lambda\to1$ since the only eigenvalue strictly between zero and one is $\lambda$. Thus even a gap uniformly bounded away from zero cannot provide a dimension-independent modulus for the raw cubic residual. Dividing that residual by $\|T\|^3$ does not help either, since $\|T\|=1$. The optimal dimension dependence between $\varepsilon$ and $\delta$ remains undetermined. The tangent criterion concerns the placements of the transfer itself. It uses the same family on all $3$ edges, with a fixed overlap and normalization by the identity on the diagonal.

\smallskip
\noindent\textit{A smaller residual at every odd order.} Passing to complex columns changes the $2$ leading eigenvalues off the fixed lines. Their near equality gives a stronger obstruction even with $4$ independent corrections.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Permuting a table of odd order]
Let $n=m+1\ge5$ be odd and permute the rows of any abelian character table uniformly. With $p=2$ and shift one, as $n$ tends to infinity,
$$\delta=n-O(1),\quad \min_F E d(H,F)^2\to 2, \qquad \varepsilon(T)\asymp\|{\mathcal D}(T)\|\asymp n^{-3/2}$$
Thus $n^a\varepsilon\to0$ cannot force $\delta/n\to0$ if $a<3/2$. The same holds for the raw norm. The estimate for $\delta^2$ in Section~\ref{fouriercrit} gives sufficiency at power $2$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Work on $W\otimes W$. Besides $P_\Omega$, use the projection $L$ onto the span of the vectorized $\Pi\operatorname{diag}(v)\Pi$ for $\sum v_i=0$, and $K$ onto the alternating tensors. The span has dimension $m$, since the diagonal of such a compression is $(1-2/n)v$. The residual symmetric space is the zero-diagonal space $\mathcal U$ above. Here Theorem~\ref{permute} at $c=0$ gives scalar action on these spaces. One can also see this directly. Every permutation-invariant endomorphism on these $2$ legs is scalar on each of these $4$ spaces, without mixing. Indeed extend by zero to the full space. Its $4$-index entries depend only on the equality pattern. By inclusion-exclusion they are combinations of tensors imposing equality within the blocks of a partition. Compressing kills every singleton. The $3$ pair partitions and the single $4$-block partition leave dimension at most $4$, and the $4$ real symmetric projections already give $4$ independent elements.

Flatness kills $L$. The trace on each swap parity is $m/2$ since for each nonconstant normalized column $x$ the swap expectation of $x\otimes\bar x$ is $|x^t x|^2=0$, by odd order and orthogonality. Removing the fixed line from the symmetric part gives
$$T|_{W\otimes W}=P_\Omega+\frac{I-P_\Omega-L-K}{m+1}+\frac{K}{m-1}$$
This proves the trace assertion and the distance limit by \hyperlink{display10}{the overlap estimate}.

Write $P_1=(P_\Omega)_{12},P_2=(P_\Omega)_{23}$ and $L_i$ for the analogous placements. We have $P_iP_jP_i=m^{-2}P_i$ and $P_iL_jP_i=m^{-1}P_i$ for $i\ne j$. The second equality follows by tracing over the shared leg. The partial trace of $L$ is scalar on $W$ by permutation invariance and is $I_W$ by its trace. Scalarity follows from the $2$ equality patterns on $2$ indices. In particular $\|P_i L_j\|=m^{-1/2}$.

On $W^{\otimes3}$ put $a=1/(m+1)$. After dropping scalar operators each placement is $(1-a)P_i-a L_i+O(m^{-2})$ in operator norm. Put $C_{ij}=[P_i,[P_i,L_j]]$. Expansion gives
$$D=a(1-a)^2(C_{21}-C_{12})+O(m^{-2})$$
Indeed the pure projection term is twice the difference of the $2$ sandwiches and costs $O(m^{-2})$. Terms with one $L_i$ and both $P_i,P_j$ either vanish by $L_iP_i=0$ or contain $P_iP_j$ or $P_jP_i$, of norm $1/m$. The terms with at least $2$ small factors cost $O(m^{-2})$. Now $\|C_{ij}\|\le 2/\sqrt m+2/m$. Also
$$\|C_{12}P_1\|=\|(I-P_1)L_2P_1\|=\sqrt{m^{-1}-m^{-2}},\qquad \|C_{21}P_1\|\le 3/m$$
by $L_1P_1=0$ and the preceding contractions. This proves both raw estimates since $D$ vanishes on the other sectors.

Finally average any candidate correction over simultaneous permutations, which preserve $D$. Compress each site to $W$ or the line of $e$. On each sector take the transpose-symmetric part in real bases, a contraction even for complex matrices. All drift commutators disappear. Indeed the compressed factors are symmetric by the $4$-pattern calculation or scalar on a single $W$, and the transfer reduces every sector. The surviving local terms on $W^{\otimes3}$ cancel on subtracting their versions on $eWW$ and $WWe$ and adding that on $eWe$, tensoring identities in the vacated positions. The same signed sum preserves $D$ on $W^{\otimes3}$. The triangle inequality gives $\|D\|\le4\varepsilon(T)$.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|}\hline
\textcolor{glowblue}{Sector} & \textcolor{glowblue}{$WWW$} & \textcolor{glowblue}{$eWW$} & \textcolor{glowblue}{$WWe$} & \textcolor{glowblue}{$eWe$}\\\hline
Coefficient & $+1$ & $-1$ & $-1$ & $+1$\\
Outer sites in $W$ & both & right & left & neither\\
\hline\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 15.}} The signed sum cancels every term acting on just $2$ consecutive sites. The cubic term survives on $WWW$.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

The program \texttt{check1.py} tests the odd-order contractions. The script \texttt{rigidity\_gap.py} computes the permutation-averaged Walsh transfer spectrum at orders $4$, $8$ and $16$.

\smallskip
\noindent\textit{Deleting one Walsh site.} Can we replace small $\delta$ by small $\delta/n$ in the approximation by a common table? There is a difficulty even for a single matrix. We can make the transfer close to a projection, with its adjacent copies almost commuting, while keeping the table far from every character table of the same size. The missing site changes the possible group laws.

Put $N=2^r$, $n=N-1$ with $r\ge3$ and $X=\mathbb F_2^r-\{0\}$. Delete the first row and column of the Walsh table to obtain its core $C$. With $J$ denoting the all-ones matrix, use the $2$ phases
$$C_{xi}=(-1)^{x\cdot i},\qquad H=\frac{\sqrt n\,C+\mathrm{i}J}{\sqrt N},\qquad x,i\in X$$
as in the construction of Sz\"oll\H{o}si \cite{coreWalsh}. Indeed $C\mathbf1=-\mathbf1$ and $CC^t=NI-J$, so $HH^*=nI$ and every entry of $H$ has modulus one.

We write $T=T_2(H)$ and take shift one. For $s\in\mathbb F_2^r$ set
$$B_s=\{(x,c)\in X^2\mid x+c=s\},\qquad R=\sum_s \frac{\mathbf1_{B_s}\mathbf1_{B_s}^t}{|B_s|}$$
so $R$ averages on the fibers of addition in the original group. There are $n$ pairs in $B_0$ and $n-1$ in each of the other $n$ fibers. In particular $R$ is a projection of rank $n+1$.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small

\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 56.}} The binary sum $x+c$ after and before removing site $0$. Removing it takes one pair from the diagonal and $2$ pairs from each other fiber.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}[Transfer of the Walsh core]\label{puncture}
For each row of $T$ in a fiber $B_s$ with $s\ne0$ the sum of its entries outside this fiber is
$$\rho_n=\frac{5n-7}{n(n+1)},\qquad \|T-R\|\le2\rho_n$$
and the trace defect is
$$\delta=\frac{(n-3)(n-1)(9n^3+19n^2-6n+8)}{n(n+1)^4}=9+O(1/n)$$
In particular $\delta/n$ tends to zero.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
On $B_0$ the $2$ matrices agree, with no entries connecting this fiber to another. Fix $x\ne c$ and set
$$z_{yd}=\frac1n\sum_{i\in X}H_{xi}\overline{H_{ci}}\overline{H_{yi}}H_{di}$$
so $T_{xc,yd}=|z_{yd}|^2/n$ by Proposition~\ref{entry}. We count the values of $N^2|z_{yd}|^2$. For $(y,d)=(x,c)$ it is $N^2$. Any other coincidence between one of $x,d$ and one of $c,y$ gives zero by orthogonality. When $(y,d)=(c,x)$ we have $z_{yd}=(n-3)/N$ by expanding the $2$ squares.

For the other terms, extend the sum to all $i\in\mathbb F_2^r$ and subtract the contribution $1$ of $i=0$ before dividing by $n$. Only products of characters whose indices sum to zero survive the extended sum. If $x,c,y,d$ are distinct, the term containing no character gives $-1/N$ after the subtraction. A zero sum of all $4$ indices adds $n/N$, while a zero sum of $3$ of them adds $\pm\mathrm{i}\sqrt n/N$. These events are disjoint. There are $n-3$ choices with total zero, since $y$ can be any element of $X$ except $x,c,x+c$ and then $d=x+c+y$. Each choice of the triple also gives $n-3$ possibilities. If just one of $x=d$ and $c=y$ holds and the other $2$ labels are distinct from these and each other, the repeated pair adds another $-1/N$. There are now $2$ equal triple contributions if the $3$ distinct indices sum to zero, and none otherwise.

Thus the entries with positive weight are given by
$$\begin{array}{|c|c|c|}\hline
\text{Indices}&nN^2 T_{xc,yd}&\text{Count}\\
 \hline
(y,d)=(x,c)&N^2&1\\
(y,d)=(c,x)&(n-3)^2&1\\
4\text{ distinct, total zero}&(n-1)^2&n-3\\
 \hline
4\text{ distinct, a triple sums to zero}&N&4(n-3)\\
4\text{ distinct, all other cases}&1&(n-3)(n-7)\\
3\text{ distinct, their sum zero}&4N&2\\
3\text{ distinct, their sum different from zero}&4&2(n-3)\\
 \hline
\end{array}$$
where the first $3$ rows give precisely the original fiber. Their total mass is $1-\rho_n$ and each entry is at most $1/(n-1)$. Since $T$ is stochastic, the absolute row sums of $T-R$ are at most $2\rho_n$. Symmetry gives the norm estimate. Finally $Tr(T^2)$ equals one from $B_0$ plus $n(n-1)$ times the sum of the squares of the entries in the chosen row. Substitution gives the stated defect. The program \texttt{puncture.py} checks the counts directly from the core.
\end{proof}

The extra dimension of $R$ is visible in the long powers of the transfer. With $\|\cdot\|_{S_p}$ denoting the unnormalized Schatten norm, including the operator norm at $p=\infty$, we obtain the following estimates.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[Powers and residuals]\label{corepowers}
For every $1<p\le\infty$ we have
$$\|T-T^2\|_{S_p}=O(n^{-1+1/p}),\qquad \|[T_{12},T_{23}]\|+\|\mathcal D(T)\|=O(1/n)$$
whereas $\|T-D_F\|\to1$ uniformly in the character table $F$ of order $n$. For fixed $k\ge2$ and $t>0$ we have
$$Tr(T^k)=n+1-5k+O_k(1/n),\qquad \lim_{r\to\infty}\frac1n Tr(T^{[ tn]})=e^{-5t}$$
with $n=2^r-1$.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
By Lemma~\ref{puncture} every eigenvalue of $T$ is within $2\rho_n$ of $0$ or $1$. Thus $\|T-T^2\|\le2\rho_n$, while $\|T-T^2\|_1=\delta$ is bounded. The Schatten estimate follows by summing powers of the eigenvalues of $T-T^2$. Since $D_F$ has rank $n$, a unit vector in $\operatorname{ran}R\cap\ker D_F$ gives $\|T-D_F\|\ge1-2\rho_n$. The upper bound is one since both matrices are positive contractions.

On all $N$ sites the projections $A,B$ averaging over sums in the first and last pairs of a triple commute. Indeed each is an average of translations on the full product group. Let $Q$ be the coordinate projection onto $X^3$. On this subspace $QAQ$ acts in each first-pair fiber as $R_{12}$ multiplied by $|B_s|/N$. Hence
$$\|QAQ-R_{12}\|\le2/N,\qquad \|(I-Q)AQ\|^2=\|QAQ-(QAQ)^2\|\le2/N$$
and the corresponding bounds hold for $B$. Inserting $I=Q+(I-Q)$ into $Q[A,B]Q=0$ bounds the commutator of the compressions by $4/N$. Replacing them by the corresponding copies of $T$ costs $O(1/n)$ by the triangle inequality. Commuting once more with $T_{12}+T_{23}$ proves the estimate for $\mathcal D(T)$.

On the $n$ nonzero fibers the compression $RTR$ is a stochastic matrix in the normalized indicator basis. The simultaneous action of an invertible binary map on the sites preserves $T$, since it only permutes the columns of the original core when applied to the rows. It is doubly transitive on the nonzero sums. The diagonal entries are $1-\rho_n$, so all off-diagonal entries are $\rho_n/(n-1)$. The constant direction on these fibers and the indicator of $B_0$ are fixed by $T$. Orthogonal to them, $RTR$ on the remaining $n-1$ fiber directions is scalar with value
$$b_n=1-\frac n{n-1}\rho_n=1-\frac5n+O(n^{-2})$$
On the orthogonal complement of the $2$ fixed directions the $n-1$ large eigenvalues of $T$ differ from $b_n$ by $O(n^{-2})$. In fact for an eigenvector $u+v$ of eigenvalue $\lambda>1/2$, with $Ru=u$ and $Rv=0$, the second block equation gives $\|v\|=O(1/n)\|u\|$ by Lemma~\ref{puncture}. The first one now gives $|\lambda-b_n|\|u\|\le2\rho_n\|v\|$. The count follows from the same lemma and the rank of $R$ for large $n$.

The remaining eigenvalues sum to $O(1)$ by $Tr\,T=n$ and are each $O(1/n)$. For powers $k\ge2$ their total contribution is $O(1/n)$. The $2$ trace formulas follow by raising the large eigenvalues to the indicated powers.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small

\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 57.}} A contrast between $2$ nonzero fibers after $k$ steps of $RTR$. The points $(k/n,b_n^k)$ approach the dashed curve.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\smallskip
\noindent\textit{Distance from every character table.} The comparison with a table of order $n$ involves $2$ groups of coprime orders. The following short argument uses the dense graph method of Balog, Szemer\'edi and Gowers \cite{BSG} and the sumset estimate of Petridis \cite{Petridis}. We include the estimates since uniformity in all labelings is important.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}\label{coresums}
Let $G$ be an abelian group of odd order $n$. If $A\subset\mathbb F_2^r\times G$ has size $n$ and both coordinate projections are injective on $A$, its additive energy satisfies
$$E_+(A)=\#\{(x,y,z,w)\in A^4\mid x+y=z+w\}=O(n^{3-1/21})$$
with an absolute constant.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Write $E_+(A)=2a n^3$ and let $S$ consist of the sums having at least $an$ ordered representations. Then $|S|\le n/a$. Join $2$ copies of $A$ by the rule $x+y\in S$. The other sums contribute at most $an^3$ to the energy. Since each sum has at most $n$ representations, the graph has at least $an^2$ edges.

Call an ordered pair on the left bad if it has fewer than $\beta n$ common neighbors, with $\beta=a^2/128$. For the neighborhood $L$ of a uniform right vertex, let $b(L)$ count the bad pairs in $L^2$. We have $E|L|\ge an$ and $E(b(L))\le\beta n^2$. Thus we can choose $L$ with
$$|L|-\frac{64}{an}b(L)\ge an/2$$
so $b(L)\le |L|^2/32$. Discard points having at least $|L|/4$ bad partners in $L$. The remaining set $U$ has size at least $an/4$. For $x,x'\in U$ there are at least $|L|/2$ choices of $z\in L$ making good pairs with both. This gives at least $(|L|/2)(\beta n)^2$ walks $x,y,z,y',x'$ through common neighbors. Their $4$ edge sums lie in $S$, determine the walk given $x$ and have alternating sum $x-x'$. Choosing one representation of each difference gives
$$|U-U|\le\frac{2|S|^4}{|L|(\beta n)^2}=O(a^{-9}n)$$
since walks for different differences give disjoint lists of sums.

Choose nonempty $Y\subset -U$ minimizing $K=|Y+U|/|Y|$, so $K=O(a^{-10})$. For any finite $D$ we have
$$|Y+U+D|\le K|Y+D|$$
by adding the translates $Y+d$ one at a time. Indeed if $Z+d$ is the part already covered, the part covered on the left contains $Z+U+d$. The increase there is at most $K|Y|-|Z+U|\le K(|Y|-|Z|)$ by minimality, as claimed.

Taking $D=U$ bounds $|Y+U+U|$ by $K^2|Y|$. But the sums $y+2u$ for $y\in Y,u\in U$ are all distinct. Their binary coordinate determines $y$ and doubling is injective on the odd group, so the other coordinate then determines $u$. Thus $an/4\le |U|\le K^2$, giving $a^{21}n=O(1)$.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{$y$} & \textcolor{glowblue}{$u=(1,0)$} & \textcolor{glowblue}{$u=(2,1)$} & \textcolor{glowblue}{$u=(3,2)$}\\\hline
$(1,0)$ & $(1,0)$ & $(1,2)$ & $(1,1)$\\
$(2,2)$ & $(2,2)$ & $(2,1)$ & $(2,0)$\\
$(3,1)$ & $(3,1)$ & $(3,0)$ & $(3,2)$\\
\hline\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 16.}} The $9$ distinct sums $y+2u$ in $\mathbb F_2^2\times\mathbb Z_3$ with $Y=-U$. The binary coordinate identifies $y$ and the second coordinate then identifies $u$.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

We apply this estimate to the graph of the column labeling. Row phases can be arbitrary because the estimate uses absolute values of Fourier sums at the row labels.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Separation after deleting one site]
For the Walsh core deformation $H$ of order $n=2^r-1$ and every abelian character table $F$ of this order,
$$2-O(n^{-1/84})\le d(H,F)^2\le2$$
uniformly in the labeling. In particular even for a single table there is no upper bound on this squared distance to the nearest character table tending to zero with $\delta/n$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Write $F_{xi}=\chi_i(g_x)$ where $g_x$ lists an abelian group $G$ of order $n$ and $\chi_i$ lists its characters in any order. For column phases $b_i$ put
$$f(x,g)=\sum_{i\in X}b_i(-1)^{x\cdot i}\chi_i(g),\qquad A=\{(i,\chi_i)\mid i\in X\}$$
on the full product $\mathbb F_2^r\times G$ and its dual respectively. Expanding the fourth power and using orthogonality leaves only equal pair sums in $A$, each with a weight of modulus one. Thus by Lemma~\ref{coresums} applied to the character group,
$$\sum_{x,g}|f(x,g)|^4\le Nn E_+(A)=O(n^{5-1/21})$$
For any row phases $a_x$, H\"older's inequality now gives
$$\frac1{n^2}\left|\sum_{x,i\in X}C_{xi} a_x F_{xi}b_i\right| \le\frac{n^{3/4}}{n^2}\left(\sum_{x\in X}|f(x,g_x)|^4\right)^{1/4}=O(n^{-1/84})$$
Since $\|H-C\|_2/n=O(n^{-1/2})$ and $C$ is real, we may replace $C$ by $\bar H$ in this estimate. Expanding the squared distance proves the lower bound. An overall phase gives the upper bound.
\end{proof}

For the uniform row permutations of odd order the minimum mean squared distance approaches $2$ while the normalized defect tends to one. For the single matrix above the minimum squared distance approaches $2$ while that defect tends to zero. The distinction between absolute and normalized trace defect therefore persists under the restriction to deterministic matrices.

There is a simple interpretation of this last experiment. Draw $2$ quotient bases independently, with vectors $q_i$ and $q'_j$. Prepare a uniformly chosen mode $q_i$ of the first basis and measure in the second. The probability of result $j$ is $p_{ij}=|\langle q_i,q'_j\rangle|^2$. If we prepare the same mode again and repeat the same measurement, the probability of agreement, averaged over both bases and the input mode, is
$$\frac1n E\sum_{i,j}p_{ij}^2=\frac1n Tr(T^2)=1-\frac{\delta}{n}$$
by multiplying the $2$ independent diagonal projections in Definition~\ref{anchor} and taking the trace on the matrix space. For the modified Walsh core the probability tends to one. Nevertheless, on the scale of $n$ steps the normalized power trace decays as $e^{-5t}$ by Proposition~\ref{corepowers}. Even near-perfect agreement in this experiment leaves open the question of which group law, if any, produced the couplings.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|l|c|c|c|c|c|c|}\hline
\textcolor{glowblue}{Sites $n$} & \textcolor{glowblue}{$7$} & \textcolor{glowblue}{$15$} & \textcolor{glowblue}{$31$} & \textcolor{glowblue}{$63$} & \textcolor{glowblue}{$127$} & \textcolor{glowblue}{$255$}\\\hline
Walsh core & $0.524$ & $0.606$ & $0.761$ & $0.870$ & $0.932$ & $0.966$\\
Permuted cyclic table & $0.412$ & $0.196$ & $0.096$ & $0.047$ & $0.024$ & $0.012$\\
\hline\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 17.}} Probability of agreement in $2$ readings, rounded to $3$ decimals. Both families become far from every fixed character table.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\section{Computational checks}

The programs are available on the authors' GitHub pages. Use Python $3.12$ with assertions enabled. From the directory containing the programs, install the packages with \texttt{python3 -m pip install -r requirements.txt} and run \texttt{python3 -B run.py}. The checks use NumPy and SciPy. The script compares $11$ CPU outputs byte for byte with the logs \texttt{check\_X.log}, \texttt{check\_XIII.log}, \texttt{higher.log}, \texttt{rounding.log}, \texttt{jets.log}, \texttt{alternating.log}, \texttt{puncture.log}, \texttt{response.log}, \texttt{heat.log}, \texttt{current.log} and \texttt{pictures.log}. Run \texttt{python3 -B check1.py} and \texttt{python3 -B rigidity\_gap.py} separately for the permutation tests.

The program \texttt{response.py} checks Theorem~\ref{thermal} for $4$ wires in each layer. It sums all $256$ Walsh sign configurations for the $24$ ordered choices of distinct rows. For rotators it integrates the column phases through degree $4$ and fixes the first row phase. Each remaining exponent lies between $-4$ and $4$, so summing on $5^3$ choices of fifth roots is exact. It checks $84$ ordered choices on the cyclic Fourier table and on its deformation obtained by replacing $\mathrm i$ by $(3+4\mathrm i)/5$ and $-\mathrm i$ by its negative. Each includes $60$ choices with repetitions.

The program \texttt{heat.py} computes the $41$ multiplicities at $\Omega=-80,-76,\ldots,80$ for each of the $3$ arrays and the corresponding sums weighted by each product of $4$ spins in Theorem~\ref{contrast}. It also groups the sign vectors by their $15$ absolute field profiles on each layer and checks that all $190$ pair sums vanish in each group. It checks the total $2^{40}$, the second moment $400$ and the coefficients of order $4$, and extracts the $2$ integer polynomials in the proof. The thermal curves use floating-point evaluation at $\beta=j/20$, $0\le j\le160$. To obtain the $2$ histograms of $\Omega$ in the Introduction, multiply each multiplicity by $e^{\beta\Omega/\sqrt{20}}$ and divide by the sum of the resulting weights.

The integer checks in \texttt{pictures.py} cover the $21$-point design, the $3$ ground states at order $20$ and all completions of the triple $0,1,3$. For the mixture of Proposition~\ref{mixture} the program compares all $4096$ entries of the mixed products with the formula and checks the current and its bound for $t=j/8$, $0\le j\le8$.

The program \texttt{current.py} builds the Hamiltonian and currents of Theorem~\ref{ring} on $5$ sites with $4$ states each. It takes the cyclic Fourier transfer, its equal mixture with the Walsh transfer and its equal mixture with the transfer obtained by interchanging rows $1,2$ of the cyclic table, starting at $0$. The $15$ continuity equations, $3$ derivatives of the total current and $30$ mixed traces are checked directly. The variances per site are $0,1/256,7/1024$. The test on the product of a triple eigenvector and constant vectors uses a tolerance of $10^{-12}$ in norm.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|l|c|c|c|}\hline
\textcolor{glowblue}{Interaction} & \textcolor{glowblue}{$\|[T_{12},T_{23}]\|_2^2$} & \textcolor{glowblue}{$2Tr(T^3-T^4)$} & \textcolor{glowblue}{$\tau_5(J_5^2)/5$}\\\hline
Cyclic & $0$ & $0$ & $0$\\
Cyclic and Walsh & $1/4$ & $1/4$ & $1/256$\\
Cyclic and permuted cyclic & $7/16$ & $31/64$ & $7/1024$\\
\hline\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 18.}} Current fluctuations on a ring of $5$ sites with $4$ states per site. The trace bound is strict for the last mixture.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

The program \texttt{puncture.py} forms the row quotients of the Walsh core deformation in Lemma~\ref{puncture} using pairs of integers for the coefficients of $1$ and $\mathrm{i}\sqrt n$ after clearing denominators. It checks the entry counts, mass outside each fiber and trace defect at orders $7,15,31,63,127$. It tests all rows at the first $3$ orders, including the compression to the nonzero fibers in Proposition~\ref{corepowers}, and one row from each of the $2$ orbits at the last $2$ orders. The defects at orders $7$ and $15$ are $747/224$ and $30247/5120$, respectively.

The program \texttt{check1.py} tests the odd-order contractions at $n=5,7,9,11,13$ and computes the cubic norm for the first $3$ orders. The script \texttt{rigidity\_gap.py} diagonalizes the permutation-averaged Walsh transfer at orders $4,8,16$ and compares the spectra with the formula to absolute tolerance $10^{-11}$.

The program \texttt{check\_XIII.py} counts the side-preserving automorphisms in Proposition~\ref{counts} by permuting the corners, preserving the multiset of square neighborhoods and multiplying by the factorials of the multiplicities of identical neighborhoods. At $(2,2),(2,3),(3,3)$ it finds $576,384,72$, respectively. For the Walsh matrix of order $4$, direct summation over the $4^6$ corner labelings at $(2,3)$ gives
$$S_{\Gamma_{2,3}}(H)=1048576=4^9\cdot4$$
in agreement with Lemma~\ref{contraction}. Each square index is summed independently for fixed corners.

At order $20$ the same program constructs the $3$ matrices of Definition~\ref{paley} and checks the products in Proposition~\ref{twenty}. To obtain a second proof of Theorem~\ref{glow20} we compare the laws of the multisets directly. For each integer from $0$ to $2^{19}-1$ take its $19$ bits $\varepsilon_j$, put $b_0=1$, $b_j=1-2\varepsilon_j$ for $j>0$, and increment the count at
$$L_H(b)=\sum_{i=0}^{19}21^{|(Hb)_i|/2}$$
The digits in base $21$ are exactly the multiplicities, since there are $20$ coordinates. Fixing $b_0$ is legitimate by global sign reversal. The $3$ count functions coincide, with $15$ occupied values each. The multiset law is unchanged by row and column permutations and sign changes. Thus Hall's classification \cite{Hal} makes the computation exhaustive up to equivalence.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small

\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 58.}} Base $21$ digits of $L_H(b)$ at $\sum_i |(Hb)_i|=20$ and $80$. The horizontal coordinate is the absolute half-field.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

The same program checks the table by the $4$ binomial counts and computes the maximal excess and permanent in Corollary~\ref{permanent}. For each of $P,Q,R$ it obtains $80$ and $-219414528$, respectively, by direct summation. The odd products $\prod_j b_j\prod_i y_i$ all have residue $1$ modulo $4$.

The program \texttt{check\_X.py} groups the Laurent exponents in the averaged transfer of Proposition~\ref{entry}. At $m=4$ the ordinary and switched computations give
$$(\dim\operatorname{Fix}\mathcal T,g)=(7,3/4),\qquad (5,1/8)$$
respectively. On these examples the phase levels $3,4,5$ reproduce the continuous spectrum, while level $2$ changes the gap. The program also compares the full numerical spectra in Theorem~\ref{a} for cyclic chains with subgroup orders
$$(1,2,4,8),\quad (1,3,6,12),\quad (1,4,8,16),\quad (1,2,4,8,16)$$
Each chain gives gap $1/2$. The program checks the eigenvalues before rounding and prints the gaps to $10$ decimal places. The inverse problem tests in the same file are independent of these calculations.

The program \texttt{check\_XIII.py} also constructs the $2$ transfers in Proposition~\ref{mixture} and their equal mixture using Gaussian integers. After clearing denominators it tests the vanishing of
$$[A,B],\qquad ABA-BAB,\qquad [A+B,[A,B]],\qquad T^2-T$$
by summing squares of integer entries. All $4$ sums vanish for each pure table and are strictly positive for the mixture. The program also checks invariance under a change of column phases.

For Proposition~\ref{traceexamples} at $N=16$ the program collects equal Laurent monomials in the row overlaps. Summing the squares of their integer coefficients gives $16^3T$ exactly. The script forms the adjacent copies of this integer matrix and restores the denominators after taking the traces and squared commutator norms. These checks illustrate the general identities. The direct proof of Theorem~\ref{glow20} uses neither the enumeration nor the classification.

The program \texttt{higher.py} checks the cyclic trace, tensor formula and active restrictions for lengths $2,3,4$ at order $4$, on $2$ character tables, their mixture and a deformation. The program \texttt{rounding.py} checks the division and product reconstruction on $15$ deformed Walsh tables of orders $4,8,16$. It performs the tests at full precision and prints the defect and the maximum squared product error to $6$ significant digits. It also computes the transfer directly from the row quotients at the $81$ points of the four-site curve and checks the formula for the trace defect.

The program \texttt{alternating.py} constructs the matrix $A$ of Definition~\ref{higher} independently. It checks the coordinate compressions on every leg, block positivity and the trace identity of Theorem~\ref{alternate} at order $4$ for $p=2,3,4$. It tests both products at $p=2$. With weights $0.3$ and $0.7$ on Walsh and cyclic tables the length-$4$ trace defect is $11.76$. The program \texttt{rounding.py} also checks both assignment bounds using linear sum minimization.

The program \texttt{jets.py} computes the quadratic and cubic terms in free words and tests the trace witness, mixed endpoints and gauge example numerically. It enumerates balanced signs independently at small orders.

For the $2$ defects we give $6$ decimals. The cyclic Fourier table has weight $0.3$ and a row permutation has weight $0.7$. The script fixes the seed and draw order.
$$\begin{array}{|c|rr|}\hline
n& {Tr}(T-T^2)&\|{\mathcal D}(T)\|\\
 \hline
4 & 0.735000 & 0.166876\\
 5 & 1.075200 & 0.130068\\
 6 & 0.746667 & 0.154481\\
 7 & 1.577143 & 0.120572\\
 \hline
\end{array}$$
The last column uses no corrections. The script tests partial traces against the entire correction space and samples complex perturbations. For propagation it checks nullity one at site dimension $2$, lengths $2,3,4$ and all shifts. The Walsh test enumerates $6,70,12870$ balanced sign lists at orders $4,8,16$, respectively. Solving the row-sum equations in symmetric edge coordinates gives an independent basis of $\mathcal U$ and checks the normalization of Theorem~\ref{permute}. The distance limit uses no numerical minimization of $d(H,F)$.

\medskip
\noindent\begin{minipage}{\linewidth}
\noindent TB: Researcher, Cergy. \href{https://github.com/teobanica}{github.com/teobanica}, \href{mailto:teo.banica@gmail.com}{teo.banica@gmail.com}\\
SPM: Researcher, Medellin. \href{https://github.com/sapinedamo}{github.com/sapinedamo}, \href{mailto:sapinedamoscience@gmail.com}{sapinedamoscience@gmail.com}
\end{minipage}
\end{document}